\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype,xcolor,hyperref,enumitem,booktabs,array,esint,xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,patterns,calc}
\definecolor{inkblue}{RGB}{37,78,112}
\definecolor{inkred}{RGB}{161,67,50}
\tikzset{flow/.style={draw=inkblue,rounded corners=2pt,align=center,inner sep=5pt,font=\small},link/.style={-{Latex[length=2mm]},thick,draw=inkblue}}
\hypersetup{hidelinks,bookmarksnumbered=true,bookmarksopenlevel=1,pdftitle={The Mean-Field Limit of High-Dimensional Random Euclidean Combinatorial Optimization},pdfauthor={Matteo D'Achille, Michael Goldman, Francesco Grotto, Francesco Mattesini, Dario Trevisan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\OT}{\operatorname{OT}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Cstar}{C_*}
\newcommand{\poly}{\mathsf P}
\newcommand{\gammaEuler}{\gamma_{\rm E}}

\title{The Mean-Field Limit of High-Dimensional Random Euclidean Combinatorial Optimization}
\author{\begin{minipage}{0.96\textwidth}\centering
Matteo D'Achille\textsuperscript{1}\qquad
Michael Goldman\textsuperscript{2}\qquad
Francesco Grotto\textsuperscript{3}\\[0.25em]
Francesco Mattesini\textsuperscript{4}\qquad
Dario Trevisan\textsuperscript{3}\\[0.85em]
{\small\textsuperscript{1}Institut \'Elie Cartan de Lorraine, Universit\'e de Lorraine, France}\\[0.15em]
{\small\textsuperscript{2}Univ Paris Est Cr\'eteil, CNRS, Univ Gustave Eiffel, LAMA UMR 8050, F-94010 Cr\'eteil, France}\\[0.15em]
{\small\textsuperscript{3}Dipartimento di Matematica, Universit\`a di Pisa, Italy}\\[0.15em]
{\small\textsuperscript{4}School of Computation, Information and Technology, Technische Universit\"at M\"unchen,}\\[-0.1em]
{\small and Munich Center for Machine Learning, Germany}
\end{minipage}}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We study the high-dimensional asymptotics of random Euclidean combinatorial optimization problems, including matching, degree-constrained graphs, the traveling salesperson problem (TSP) and minimum spanning trees. We establish a rigorous connection between these geometric problems and their mean-field counterparts, in which the dependence between edge weights induced by the underlying geometry is removed.

For uniformly distributed points in dimension $d$ and edge costs proportional to the $p$-th power of the Euclidean distance, we prove convergence of the normalized thermodynamic costs to their mean-field analogues as $d\to\infty$ with $p/d$ fixed. This holds for $0<p/d<1$ in the case of exact degree constraints and TSP, and for every positive ratio in the case of minimum-degree constraints, where we also establish universality with respect to the underlying norm.

For fixed $p$, we show that the geometric and mean-field costs agree through second order in $1/d$ for homogeneous degree constraints and TSP. In particular, the connectivity constraint in the TSP does not contribute at this order. The expansion coefficients are characterized in terms of a logarithmic cavity equation, providing a rigorous geometric counterpart to earlier predictions from the random-link model. For minimum spanning trees, we establish agreement to every algebraic order.

The main ingredients of our approach are local optimality certificates derived from the mean-field cavity equations and a transport construction that allows us to complete locally defined graphs into globally admissible configurations.
\end{abstract}



\clearpage
{\setcounter{tocdepth}{1}\tableofcontents}
\clearpage

\section{Introduction}\label{sec:intro}

\subsection{The problem}
The random-link approximation has long provided a way to predict the cost of random geometric optimization in high dimension. In its simplest form one replaces the distances between random points by independent weights with the same small-distance distribution. The resulting models led to the replica and cavity calculations of M\'ezard and Parisi~\cite{MezardParisiReplica,MezardParisi}, and to the random-link tour calculations of Krauth and M\'ezard~\cite{KrauthMezard}. The approach is effective in part because short edges incident to a vertex have nearly independent neighborhoods. But a geometric optimum is a spanning graph, not a local statistic: even when every fixed neighborhood is nearly a tree, global correlations and the connectivity constraint may still affect its cost.

Our purpose is to control the error of this approximation for actual geometric optima. In addition to identifying the limits for powers proportional to the dimension, we establish agreement through the quadratic term for homogeneous degree constraints and tours. This is a question about geometric transfer, rather than the calculation of the random-link constants alone.

There is a natural coordinate in which to compare the models. Suppose that $N$ points are uniformly distributed on a torus of volume $N$, so their mean density is one. A ball of radius $a$ has volume $\omega_d a^d$ (before it wraps around the torus). Write
\begin{equation}\label{eq:cost}
 U(x,y)=\omega_d\operatorname{dist}(x,y)^d,\qquad
 \text{edge cost}=U(x,y)^r,\qquad r=p/d.
\end{equation}
Near a typical vertex, the labels $U$ of nearby edges are of order one. If $r$ is fixed, their costs retain a nontrivial distribution as dimension increases. If the physical power $p$ is fixed, then $r=p/d\to0$ and all edges with bounded positive volume labels have costs close to one. These are two different asymptotic questions. We study both, always letting the sample size tend to infinity before the dimension.

\subsection{Two historical predictions}\label{sec:history}
For ordinary Euclidean length, Beardwood, Halton and Hammersley~\cite{BHH} established the fixed-dimensional tour constant on the cube, and Rhee~\cite{Rhee} proved that this constant divided by $\sqrt d$ tends to $(2\pi e)^{-1/2}$ as $d\to\infty$; see also~\cite{BaloghClemenDumitrescu}. The leading asymptotic is therefore classical. Percus and Martin~\cite{PercusMartin} studied its dimensional dependence, and Cerf, Boutet de Monvel, Bohigas, Martin and Percus~\cite[eqs.~(2), (26), (30)]{Cerf} predicted the first correction $2-2\gammaEuler-\log 2$ (with $\gammaEuler$ Euler's constant) by means of a logarithmically rescaled random-link model. Their prediction leaves an $O(d^{-2})$ remainder. In our volume coordinates the result of Theorem~\ref{thm:quadtour} is
\[
 B_{d,\mathrm{TSP}}^\pm(1/d)=1+\frac{0.15242149\ldots}{d}
       +\frac{0.90655022\ldots}{d^2}+o(d^{-2}).
\]
Here $B^\pm$ denotes the two expectation accumulation values defined in~\eqref{eq:B}. Both the linear and quadratic terms also describe the geometric cycle cover: the expected cost of joining its components into a tour is negligible at quadratic order.

To compare with the historical length normalization, put
\[
 S_d=\sqrt{\frac{d}{2\pi e}}(\pi d)^{1/(2d)}.
\]
Stirling's formula gives $\omega_d^{-1/d}/S_d=1+1/(6d^2)+O(d^{-4})$. Thus both ordinary-length accumulation values on the torus, $\omega_d^{-1/d}B_{d,\mathrm{TSP}}^\pm(1/d)$, when divided by $S_d$, have quadratic coefficient $a_{2,2}+1/6=1.07321688\ldots$, not $a_{2,2}=0.90655022\ldots$. The distinction is relevant only from the quadratic term onward. We state our theorems with the exact volume factor and on tori; for classical cube--torus comparisons see Jaillet~\cite{Jaillet}.

For matching there is an equally instructive precedent. Boutet de Monvel and Martin~\cite{BM}, and Houdayer, Boutet de Monvel and Martin~\cite[eq.~(7)]{HBM}, computed the quadratic random-link expansion formally. Their ordinary-length, per-vertex expression uses the nearest-neighbor scale $D_1(d)=\Gamma(1+1/d)\omega_d^{-1/d}$ and is
\[
 \frac{D_1(d)}2\left(1+\frac{1-\gammaEuler}{d}
 +\frac{\pi^2/12+\gammaEuler^2/2-\gammaEuler}{d^2}+O(d^{-3})\right).
\]
Multiplying by $2\omega_d^{1/d}$ converts this expression to our per-pair convention. The resulting linear and quadratic coefficients are $1-2\gammaEuler$ and $\pi^2/6+2\gammaEuler^2-2\gammaEuler$, exactly $a_{1,1}$ and $a_{2,1}$ in Theorem~\ref{thm:quadratic}. The correlation expansion of M\'ezard and Parisi~\cite{MezardParisiEuclidean} and the later diagrammatic analysis~\cite{LucibelloParisiSicuro} are relevant to the discrepancy between the models. Houdayer et al.~\cite[Sections~3.2--4]{HBM} argue that short loops yield exponentially small corrections but that accumulated long-loop correlations can contribute at order $d^{-2}$. Their numerical study suggests a difference at that order. Combining Theorems~\ref{thm:quadratic} and~\ref{thm:mfexp} gives, for the one-cloud matching cost in our per-vertex normalization,
\[
 B_{d,1\text{-factor}}^\pm(1/d)-F_1(1/d)=o(d^{-2}).
\]
In particular there is no nonzero limiting discrepancy at that order. The same geometric transfer holds for every fixed homogeneous degree, and for a polynomial range of ratios rather than only $p=1$.

\subsection{From local geometry to global feasibility}\label{sec:strategy}
There are two distinct tasks in a geometric comparison. First, one must understand the best choices near a typical vertex. At a fixed volume cutoff, the neighborhood of that vertex resembles a Poisson tree: edges between different branches are exponentially unlikely in the dimension. The independent-edge cavity equations therefore give natural candidates for local optimality. A cancellation identity converts those equations into a lower bound valid even on finite graphs with cycles.

The second task is to turn locally good choices into a feasible spanning graph. A partial matching leaves unmatched vertices; a partial cycle cover leaves paths as well as cycles. Local convergence alone does not control the cost of repairing them. In particular, a metric shortcut from two edges of length $a$ to one of length at most $2a$ may introduce the factor $2^p=2^{rd}$ in the power cost. Such a loss is unacceptable at fixed ratio.

Our approach is to set aside an independent reserve of points. We optimize locally on the bulk of the sample and then attach missing incidences to reserve vertices, using assignments with the correct geometric cost. The defects are selected from the bulk, so they are not independent uniform points. The assignment estimate in Section~\ref{sec:assign} is specifically designed for these dependent targets. It builds on the ordinary two-cloud comparison of the companion paper~\cite{BipartiteCompanion}, which already identifies the fixed-ratio bipartite limit on Euclidean tori. Xu's expectation identity~\cite{Xu} allows us to condition on the target cloud, provided the uniform source sample is independent. The additional work here is to control transport when the targets are a graph-local selection of the bulk, with a retention probability that may vanish and a decision depth that may grow with the dimension. The transport construction in Section~\ref{sec:transport} handles precisely this dependence.

For a cloud of intensity $t$, the typical volume scale is $1/t$. Thus matching $tN$ defects to a reserve of comparable size costs order $t^{1-r}N$. This is the basic reason that a sparse reserve works when $r<1$. Minimum-degree covers have a simpler repair because adding edges never violates their constraints. Spanning trees admit a separate argument via threshold components. Tours require an additional construction that merges paths without forming premature cycles.

\subsection{Beyond the leading term}\label{sec:beyond}
At $r\to0$, exact-degree graphs have the same number of edges. The constant term in the cost is therefore fixed, and the leading optimization problem has weights $\log U$. This observation changes both the local and the global arguments. We average a window of stationary logarithmic cavity messages: the aim is not to predict an individual infinite-tree message more accurately, but to make the outgoing and incoming decisions nearly consistent. A quadratic ranking-regret estimate makes this possible. In the completion step we charge $U^r-1$, rather than $U^r$, for each added edge. In this way the reserve can be used without paying a second time for the fixed edge-count baseline. The tour construction at this precision must also handle long paths whose orientation is not a local operation. Independent orientation coins and a fresh assignment recover independent outer endpoint marginals.

\subsection{Relation to earlier work}\label{sec:earlier}
The probabilistic theory of random-link optimization uses local weak convergence, recursive distributional equations, and exploration games. Its foundations include Aldous's assignment theorem~\cite{Aldous}, the objective method~\cite{AldousSteele}, and unimodular network theory~\cite{AldousLyons,AldousBandyopadhyay}. W\"astlund established mean-field results for matching and tours~\cite{WastlundTSP,WastlundCOP,Wastlund}; the pseudo-dimension-one case and the matching recursion at other exponents have been studied further in~\cite{ParisiWastlund,Salez,Larsson}. For edge covers see Hessler--W\"astlund~\cite{HW} and Khandwawala--Sundaresan~\cite{KS}. General-degree recursions, weighted subgraphs, and message passing also have a substantial literature, discussed in Sections~\ref{sec:capped} and~\ref{sec:quadratic}. We give a self-contained bounded local argument, since the finite-graph certificate and the explicit consistency estimates are needed later.

For geometric optimization, classical fixed-dimensional theory includes~\cite{BHH,Steele,RedmondYukich,MP}. Talagrand~\cite{Talagrand} studied matching in many dimensions, while Goldman--Trevisan~\cite{GT} used transport and thinning for defect completion at fixed dimension.

\emph{Relation to the companion paper.} The companion paper~\cite{BipartiteCompanion} treats bipartite matching between two independent uniform clouds. It proves Xu's identity in full generality, introduces the capacity-one cavity prices calibrated to exponential appetites, and establishes the two-cloud comparison with the mean-field constant $\mathcal C(r)$: uniformly over norms for small ratios, and on Euclidean tori for every fixed ratio, together with the all-orders expansion of $\mathcal C$ at zero. We use these results as background and do not reprove them; only the periodic current estimate is reproduced (Appendix~\ref{app:flux}), because we apply its proof to other fields. The contributions specific to this paper concern one cloud: the finite-graph certificate for general degree constraints, the transport comparison for dependent graph-local thinnings with vanishing retention and growing depth (Theorems~\ref{thm:thin} and~\ref{thm:uniformthin}), the averaged logarithmic certificates, the reserve completions for exact factors and tours, and the component-count argument for spanning trees. Proposition~\ref{prop:bridge} identifies the capacity-one constant $\Cstar$ used here with $\mathcal C$.

Spanning trees are a useful contrasting case. Avram--Bertsimas~\cite{AB} express their cost through threshold-component counts. Penrose~\cite{PenroseCP,PenroseMST} establishes the high-dimensional branching-process cluster law, the volume-scale edge distribution and a dimension-uniform percolation tail estimate; these results already give qualitative convergence of all fixed positive volume moments of the infinite-volume edge intensity. Bertsimas and van Ryzin~\cite{BvR} give the ordinary-length leading asymptotic. We use a finite-sample tail argument based on assignment and obtain a quantitative stopped-exploration and Mellin comparison. Related high-dimensional percolation estimates appear in~\cite{MeesterPenroseSarkar,DicksonHeydenreich}. The qualitative limit and the limiting component series are classical.

\subsection{Models and main results}
Let $\Omega_V=(\R/T\mathbb Z)^d$, $T=V^{1/d}$, equipped with the quotient Euclidean distance. In the \emph{geometric model} we take $N$ iid uniform vertices on $\Omega_N$ and use the costs~\eqref{eq:cost}. In the \emph{independent-edge model} we take the complete graph on $N$ vertices and give its unordered pairs independent labels $u_{ij}=NZ_{ij}$, where the seeds $Z_{ij}\sim\mathrm{Unif}[0,1]$ are independent. Its edge cost is $w_{ij}=u_{ij}^r$. These models agree in their one-edge label distribution near zero: $\PP(U(x_i,x_j)\le u)=u/N$ in the nonwrapping range.

For a family $\mathcal H_N$ of simple spanning subgraphs, write $M^{\mathcal H}_{N,d}(r)$ for the minimum geometric cost and $M^{\mathcal H,\mathrm{ind}}_N(r)$ for its independent-edge counterpart. Division by $N$ gives cost per vertex. Equivalently, on the unit torus one multiplies the raw total $p$-cost by $(N\omega_d)^r/N$. These are counting conventions: an exact $k$-factor has $kN/2$ edges, so its cost per edge is $2/k$ times its cost per vertex; in particular a perfect matching has per-pair cost twice its per-vertex cost, and a tour has one edge per vertex. The companion paper~\cite{BipartiteCompanion} instead matches two independent clouds of $n$ points each in volume $n$, so that each cloud has unit intensity, and normalizes per matched pair; in the present notation its Euclidean torus value is $n^{-1}\E\min_\sigma\sum_iU(X_i,Y_{\sigma(i)})^r$. Its limiting constant $\mathcal C(r)=\beta_{\rm bip}(1/r)$, the cost per pair of the random bipartite assignment problem in pseudo-dimension $1/r$, coincides with $2F_1(r)$ below (Proposition~\ref{prop:bridge}).

We use the notation
\begin{equation}\label{eq:B}
 B_{d,\mathcal H}^-(r)=\liminf_{N\to\infty}N^{-1}\E M^{\mathcal H}_{N,d}(r),\qquad
 B_{d,\mathcal H}^+(r)=\limsup_{N\to\infty}N^{-1}\E M^{\mathcal H}_{N,d}(r).
\end{equation}
The inner limits range over feasible sample sizes. For a $k$-factor, every vertex has degree $k$, so $kN$ is even and $N>k$. The cases $k=1$ and $k=2$ are monocolor perfect matching and simple cycle cover, respectively. A minimum-degree-$k$ cover has degrees at least $k$, with no upper constraint; the case $k=1$ is an edge cover. A tour is a single simple Hamiltonian cycle, on $N\ge3$ vertices. A spanning tree has no degree constraint. All graphs and costs are undirected.

The limiting degree costs can be expressed using a single bounded recursive law. The bound is a penalty parameter: it permits missing incidences at a controlled price, so that the local problem is feasible before all global constraints are imposed. Put $q=1/r$, $A=\lambda/2$, and let $(U_i)_{i\ge1}$ be the points of a rate-one Poisson process on $(0,\infty)$. For exact degree, take $a=-A$; for minimum degree, take $a=0$. Let $X$ be the solution of
\begin{equation}\label{eq:rde}
 X\ \stackrel{\rm law}=\ \min\{A,\max(a,\ord_k(U_i^r-X_i:i\ge1))\},
\end{equation}
where the $X_i$ are iid copies independent of the labels. Here $\ord_k$ denotes the $k$th smallest value (or $+\infty$ if the list is too short). One may think of $X_i$ as a price for using the edge towards neighbor $i$: subtract this price, then take the $k$th smallest reduced cost, subject to the two caps. Section~\ref{sec:capped} derives the finite-penalty interpretation and proves uniqueness on $[a,A]$. Let $P$ have a Poisson distribution of mean $\E(A+X)_+^q$ and let $X'$ be an independent copy of $X$. Set
\begin{equation}\label{eq:localvalue}
 D_{\lambda,k}^{(a)}(r)=\frac{q}{2(q+1)}\E(X+X')_+^{q+1}
       +\frac{\lambda}{2}\E(k-P)_+,
\end{equation}
where $x_+=\max(x,0)$. We denote the increasing penalty limits for exact and minimum degrees, respectively, by
\[
 F_k(r)=\lim_{\lambda\to\infty}D_{\lambda,k}^{(-A)}(r),\qquad
 G_k(r)=\lim_{\lambda\to\infty}D_{\lambda,k}^{(0)}(r).
\]
Both limits will be finite for each fixed $r>0$. The use of $-A$ in the first superscript means that its lower endpoint changes with $\lambda$.

\begin{theorem}[Factors and tours]\label{thm:factor}
For every fixed integer $k\ge1$ and $0<r<1$,
\begin{equation}\label{eq:factor}
 \lim_{d\to\infty}B_{d,k\text{-factor}}^\pm(r)=F_k(r)
 =\lim_{N\to\infty}N^{-1}\E M_N^{k\text{-factor},\mathrm{ind}}(r).
\end{equation}
The same assertion holds for Hamiltonian tours, with the value $F_2(r)$. Moreover, writing $T_{N,d}$ for the tour cost and $Q_{N,d}$ for the optimal $2$-factor cost (at exponent $r$),
\begin{equation}\label{eq:gap}
 \lim_{d\to\infty}\limsup_{N\to\infty}N^{-1}\E(T_{N,d}-Q_{N,d})=0.
\end{equation}
\end{theorem}
\begin{theorem}[Minimum-degree covers]\label{thm:cover}
For each fixed $k\ge1$ and every fixed $r>0$,
\begin{equation}\label{eq:cover}
 \lim_{d\to\infty}B_{d,\deg\ge k}^\pm(r)=G_k(r)
 =\lim_{N\to\infty}N^{-1}\E M_N^{\deg\ge k,\mathrm{ind}}(r).
\end{equation}
The geometric assertion also holds for arbitrary sequences of norms, using the corresponding norm-ball volume in~\eqref{eq:cost} and quotient norm distance.
\end{theorem}
\begin{theorem}[Minimum spanning trees]\label{thm:mst}
For every fixed $r>0$,
\begin{equation}\label{eq:mst}
 \lim_{d\to\infty}B_{d,\mathrm{MST}}^\pm(r)
 =\lim_{N\to\infty}N^{-1}\E M_N^{\mathrm{MST},\mathrm{ind}}(r)
 =r\sum_{j=1}^\infty\frac{\Gamma(j+r-1)}{j!\,j^{r+1}}.
\end{equation}
At $r=1$ the value is $\zeta(3)$. For $0<r<1$ the geometric assertion also holds for arbitrary sequences of norms (Theorem~\ref{thm:mstquant}).
\end{theorem}
\medskip
The next two theorems concern a different limit: the ratio now vanishes with dimension. Write $\psi=(\log\Gamma)'$ and $\psi_1=\psi'$ for the digamma and trigamma functions. The formulas include ordinary Euclidean length ($p=1$) as well as any fixed positive power.

\begin{theorem}[Second-order geometric degree expansion]\label{thm:quadratic}
Fix an integer $k\ge1$. On Euclidean tori, for every fixed $p>0$, with $r=p/d$, both expected accumulation values for homogeneous exact $k$-factors and minimum-degree-$k$ covers satisfy
\begin{equation}\label{eq:quadratic}
 B_{d,k\text{-factor}}^\pm(r),\ B_{d,\deg\ge k}^\pm(r)
 \quad\text{each equal}\quad \frac{k}{2}(1+a_{1,k}r+a_{2,k}r^2)+o(r^2),
\end{equation}
where
\[
 a_{1,k}=2\psi(k+1)-1-\log k,\qquad
 a_{2,k}=\frac{a_{1,k}^2+1}{2}+\psi_1(k+1).
\]
More generally this holds along any positive sequence $r=r_d$ with $c d^{-\beta}\le r_d\le C d^{-\alpha}$ for fixed $0<\alpha\le\beta<2$ and $0<c\le C<\infty$. The sample-size accumulation limits are taken first. The exact-degree parity condition is unchanged; covers have no parity restriction. The corresponding statement for tours with $k=2$ is stated in Theorem~\ref{thm:quadtour}.
\end{theorem}
\begin{theorem}[Second-order geometric tours]\label{thm:quadtour}
On Euclidean tori, for every fixed $p>0$, $r=p/d$, and more generally along the entire polynomial-ratio range of Theorem~\ref{thm:quadratic},
\begin{equation}\label{eq:quadtour}
 B_{d,\mathrm{TSP}}^\pm(r)=1+a_{1,2}r+a_{2,2}r^2+o(r^2).
\end{equation}
Here $a_{1,2}=2-2\gammaEuler-\log 2$ and $a_{2,2}=(a_{1,2}^2+1)/2+\psi_1(3)$. In the same range, writing $T_{N,d}$ and $Q_{N,d}$ for the optimal tour and simple $2$-factor costs at ratio $r_d$,
\begin{equation}\label{eq:quadgap}
 \lim_{d\to\infty}r_d^{-2}\limsup_{N\to\infty}N^{-1}\E(T_{N,d}-Q_{N,d})=0.
\end{equation}
\end{theorem}
The factor $k/2$ in~\eqref{eq:quadratic} is simply the prescribed number of edges per vertex. Thus $a_{1,k}$ and $a_{2,k}$ are normalized per required edge. For $k=1$ the linear coefficient is $1-2\gammaEuler$, whereas for $k=2$ it is $2-2\gammaEuler-\log 2$. The quadratic coefficient is positive in both cases. In Section~\ref{sec:avgprimaldual}, these formulas will be interpreted as the first moment and half the second moment of the log label of an optimal incident edge.

In the fixed-ratio conclusions, the notation $B^\pm$ means that the two outer limits exist separately and equal the indicated value. In the expansion theorems both sample-size accumulation values satisfy the stated asymptotic formula. In Theorems~\ref{thm:factor}--\ref{thm:mst} the ratio and the optimization family are fixed before the dimension grows. The two expansion theorems instead use the stated polynomial envelope. Sections~\ref{sec:smallratio}--\ref{sec:quadtour} prove the expansions and give additional vanishing-ratio results. Throughout, the sample-size limit precedes the dimension limit.

\begin{table}[htbp]\centering\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{p{.28\linewidth}p{.15\linewidth}p{.18\linewidth}p{.27\linewidth}}
\toprule
Problem & Fixed ratio & Geometry & Small-ratio accuracy \\\midrule
Exact $k$-factors & $0<r<1$ & Euclidean & Quadratic (fixed $k$) \\
Hamiltonian tours & $0<r<1$ & Euclidean & Quadratic \\
Minimum-degree covers & $r>0$ & All norms & Quadratic (Euclidean) \\
Minimum spanning trees & $r>0$ & All norms for $r<1$; Euclidean for $r\ge1$ & All finite orders (fixed $p$, all norms) \\
Auxiliary assignment & $r>0$ (upper) & Euclidean & All finite orders (fixed $p$) \\
\bottomrule
\end{tabular}
\caption{Scope of the geometric results. The quadratic range is the polynomial envelope of Theorem~\ref{thm:quadratic}; all finite orders here refer to fixed positive physical power. Costs are per vertex, except for auxiliary assignment (per pair, unit intensity on each side). The all-finite-orders expansions of the mean-field degree curves $F_k,G_k$ (Theorem~\ref{thm:mfexp}) are not geometric statements and are not listed.}\label{tab:scope}

\end{table}

The first-order degree results allow all positive vanishing ratios on Euclidean tori (Theorem~\ref{thm:firstorder}). The MST has an actual inner expectation limit in the ranges of Theorem~\ref{thm:mstquant}. Fixed-ratio degree results also allow bounded iid demands, with a parity condition for exact degrees; quadratic degree expansions here concern homogeneous demands.

The restriction $r<1$ for exact degrees and tours comes from the sparse-reserve estimate; the completion mechanisms for covers and spanning trees do not need it.

\subsection{Organization of the proof}
The paper is organized so that the discrete constructions can be read before the analytic estimates on which they rely. For a first reading, it is useful to distinguish the following routes (Figure~\ref{fig:map}).

\emph{Fixed ratios.} The local tree limit and the finite-graph certificate are in Section~\ref{sec:local}. Section~\ref{sec:assign} states the assignment theorem in the form needed for completion, including the independence hypotheses. The cover proof (Section~\ref{sec:cover}) does not need it. Exact factors use the layered reserve in Section~\ref{sec:completion}; tours use the bridge hierarchy in Section~\ref{sec:tsp}. For the MST, Section~\ref{sec:mst} instead uses a balanced-color argument.

\emph{Small ratios.} Section~\ref{sec:smallratio} gives the first-order argument and the all-orders MST estimate. The two main steps of the quadratic degree proof are in Section~\ref{sec:quadratic}: a quantitative logarithmic certificate and a matching partial-factor construction. Section~\ref{sec:quadtour} then deals with connectivity. These geometric proofs are independent of the smooth mean-field branch of Appendix~\ref{app:clip}.

\emph{Transport and technical estimates.} The three-stage continuous construction is in Section~\ref{sec:transport}, and the growing moments and current estimates are in Appendices~\ref{app:moments}--\ref{app:flux}. Appendix~\ref{app:uniform} tracks their constants when the local rules depend on dimension. Appendix~\ref{app:tourtransport} proves the two simpler bounds used for quadratic connectivity. The separate mean-field analysis (Appendix~\ref{app:clip}) is needed for the all-finite-orders mean-field and auxiliary bipartite expansions only. The optional sharp two-copy asymptotics are in Appendix~\ref{app:sharphinge}.

\begin{figure}[!htbp]\centering
\begin{tikzpicture}[x=1cm,y=.92cm,font=\small]
 \node[flow,text width=3.45cm] (l) at (0,0) {Local tree limit\\Capped certificate};
 \node[flow,text width=3.45cm] (c) at (4.6,0) {Local tree limit\\Component counts};
 \node[flow,text width=3.45cm] (p) at (9.2,0) {Local tree limit\\Capped certificate};
 \node[flow,text width=3.45cm,minimum height=1.65cm] (lr) at (0,-2.15) {Low-deficit graph\\Nearest neighbors};
 \node[flow,text width=3.45cm,minimum height=1.65cm] (cr) at (4.6,-2.15) {iid assignment\\Higher exponent\\Balanced colors};
 \node[flow,text width=3.45cm,minimum height=1.65cm] (pr) at (9.2,-2.15) {Deficit attachments\\iid assignment};
 \node[flow,text width=3.45cm] (v) at (0,-4.15) {Degree covers\\$r>0$};
 \node[flow,text width=3.45cm] (m) at (4.6,-4.15) {Spanning trees\\$r>0$};
 \node[flow,text width=3.45cm] (f) at (9.2,-4.15) {Factors and tours\\$0<r<1$};
 \draw[link] (l)--(lr);\draw[link] (lr)--(v);
 \draw[link] (c)--(cr);\draw[link] (cr)--(m);
 \draw[link] (p)--(pr);\draw[link] (pr)--(f);
 \node[font=\footnotesize,align=center] at (0,-5.18) {No transport};
 \node[font=\footnotesize,align=center] at (4.6,-5.18) {Unthinned transport};
 \node[font=\footnotesize,align=center] at (9.2,-5.18) {Thinning transport};
\end{tikzpicture}
\caption{Three proof routes using the same local geometry. The minimum-degree cover comparison is independent of transport. The spanning-tree route uses only ordinary assignment (trivial thinning) at a higher moment order. Factors and tours additionally require assignment to dependent deficit sets. Tours then use the independent-bridge hierarchy to impose connectivity.}\label{fig:map}
\end{figure}

\section{Local geometry and diluted optimization}\label{sec:local}
The local limit has two uses. It supplies a candidate optimization rule on a tree, and it allows us to evaluate finite-depth rules on geometric graphs. A deterministic inequality will connect those local rules to the global optimum. Throughout this section the cutoff and the depth are fixed before the dimension grows; growing-depth variants will be introduced only when needed.

\subsection{Why the short-edge graph becomes a tree}
In the PWIT (Poisson-weighted infinite tree), every vertex has a countable independent list of children with rate-one Poisson volume labels. The subtree through a child, before inserting its parent edge, is another independent PWIT. Restricting to labels at most $L$ gives a Poisson$(L)$ offspring tree. At base intensity $b$ the offspring rate is $b\dd u$; a dilation by $b^{1/d}$ gives rate one and multiplies costs by $b^r$.

We need a quantitative version of the short-edge approximation that allows several observation centers. Its proof uses only a volume estimate, not the shape of the ball. Let $B$ be the symmetric ball of volume $L$ in a norm on $\R^d$, and $f=\ind_B/L$. Sharp Young's inequality~\cite{Young} gives
\begin{equation}\label{eq:young}
 \|f*f\|_3\le (\sqrt3/2)^d L^{-2/3}.
\end{equation}
Convolution by a probability density is contractive in $L^3$. H\"older with $\|\ind_B\|_{3/2}=L^{2/3}$ therefore shows that a sum of any $j\ge2$ independent uniform $B$ increments lies in any translate of $B$ with probability at most $\chi^d$, $\chi=\sqrt3/2<1$. Signed increments have the same law by symmetry. For two tree centers joined by $j\ge1$ such increments, their expected ball-overlap volume is at most $L\chi^d$: integrate the additional independent uniform increment in one of the balls and apply the preceding bound with $j+1$ increments.

\begin{definition}[Graph-local rule]\label{def:local}
A rule of depth $H$ and cutoff $L_0$ is a measurable function of a rooted weighted graph neighborhood of at most $H$ hops using volume labels $u\le L_0$ and iid vertex marks. The rule is invariant under relabeling and spatial translations. It may use the complete neighbor lists required to determine that neighborhood, by increasing $H$ by a fixed amount. The rule may be discontinuous in the edge weights. Unless explicitly stated otherwise, $H,L_0$ are fixed before increasing dimension. Theorem~\ref{thm:uniformthin} allows specified dimension-dependent cutoffs and depths. A graph-local thinning retains a vertex according to a zero-one rule of this kind.
\end{definition}
\begin{lemma}[Finite explorations]\label{lem:explore}
Let the base Poisson intensity range in a compact subinterval of $(0,\infty)$ and $L\ge\max(1,L_0)$. A fixed-depth exploration of the graph of labels $u\le L$ from a base Palm root, or from an unplanted observation center, can be coupled to the corresponding Poisson offspring tree, matching labels and marks exactly except on an event of probability at most $\poly_H(1+L)\chi^d$. The same bound holds when one or two independently uniform artificial probes in the ball of a Palm root are queried along with the real neighborhoods required for a fixed-depth retention rule of each candidate. The probes are observation centers, not vertices of the retention graph. The polynomial depends on fixed depth and intensity bounds, not on $d,L$. The estimate holds on sufficiently large tori at each fixed $d$.
\end{lemma}
\begin{proof}
Fix the query depth by the finite set of neighborhoods required: starting from a root and at most two prescribed observation centers one needs the cutoff neighbor lists of every candidate and all real vertices within the rule's depth $H$, including boundary adjacency queries. Use breadth-first order, breaking ties by the generated list order. Query each center's ball once, with a fresh Poisson list on its full ball in the ideal exploration, independent uniform displacements and iid marks. Artificial links from a Palm root to its probes are prescribed in addition to the real offspring. At a real child its parent is already known; at an artificial probe the planted root is a known competitor. Explore each queried ball and sufficient real descendants to determine the fixed-hop rule at its candidates, including any boundary adjacencies; depth $H+4$, or a larger fixed depth if needed, suffices. For sufficiently large tori these bounded-hop configurations lift without wrapping. To couple to the actual Poisson process, at each step use the fresh ideal list only in the as-yet unqueried region, and use all previously revealed real points in the overlap. This is the conditional Poisson law on fresh regions, including the Palm insertion when prescribed. For each fixed pair of probe positions, the marginal actual process has the Palm Poisson law, independent of those positions. No artificial link is part of the actual graph; it is recorded only to count distances between ideal query centers. Stop the coupling at its first discrepancy and continue the actual exploration with its proper conditional law. The possible discrepancies are a fresh birth in an already queried region, a known real point with an unintended adjacency to a queried center, or an extra edge needed by a boundary query. Legitimate parent edges and the known root--probe relation do not count as discrepancies; artificial centers never enter the real process.

Before stopping, all discrepancies are bounded by the unrestricted ideal exploration. Conditional on the abstract tree and counts, every unintended adjacency involves a path of at least two independent uniform increments and hence has probability at most $\chi^d$. A suppressed birth is bounded either by the overlap estimate or by the path from an earlier queried center to the fresh birth, also of length at least two. The second moment of the number of vertices to the chosen depth is polynomial in $1+L$: iterate the first and second moment recurrences for Poisson offspring. Summing the pairwise bounds proves the claimed error. Remove all artificial links and centers before applying a real graph rule, and restrict to its actual cutoff $L_0$. On agreement the relevant weighted neighborhoods coincide, so no regularity of the rule in its weights is necessary. For a normalized dilation, invert the label scaling in both graphs before testing the rule.
\end{proof}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \fill[inkblue] (0,0) circle(3pt) node[below]{real root};
 \foreach \x/\y in {-1/1,-1.5/.2,-1/-.8}{\draw[inkblue,thick] (0,0)--(\x,\y);\fill[inkblue] (\x,\y) circle(2pt);}
 \foreach \y in {1.25,-1.25}{
  \draw[dashed,inkred] (0,0)--(2,\y);\draw[inkred,thick] (2,\y) circle(3pt);\node[inkred,above] at (2,\y+.08){probe};
  \foreach \x/\dy in {3/.45,3.2/0,3/-.45}{\draw[dashed,inkred] (2,\y)--(\x,\y+\dy);\fill[inkblue] (\x,\y+\dy) circle(2.4pt);\draw[inkblue] (\x,\y+\dy)--++(.6,.15);\draw[inkblue] (\x,\y+\dy)--++(.6,-.15);}}
 \draw[inkred,thick,densely dotted] (3.2,1.25) to[bend left=22] (3.2,-1.25);
 \node[align=left] at (5.8,0){extra adjacency\\(coupling failure)};
 \node[align=center] at (1.1,-2.1){Erase dashed observation links\\before testing retention.};
\end{tikzpicture}
\caption{Two artificial probes about a planted real root. In the ideal tree, deleting the artificial vertices separates the real components that determine retention. An extra adjacency across branches is counted in the coupling error.}\label{fig:probes}
\end{figure}

For fixed $d$ the binomial neighborhood on volume-$N$ tori tends to the corresponding Palm Poisson neighborhood, since the finite-hop exploration lies in a fixed bounded metric ball; conditional on its count the locations are iid uniform. The geometric coupling then gives the PWIT after $d\to\infty$. In the independent-edge model, the cutoff graph has independent edge probability $L/N$ and independent uniform labels on $[0,L]$ conditional on presence. Breadth-first exploration of any fixed depth has bounded second moment of size and an $o_N(1)$ probability of label collision or extra edge. These observations apply to all bounded measurable local tests. For tests dominated by a polynomial of the cutoff root degree, moment bounds on its binomial or Poisson degree give the corresponding uniform integrability.

\subsection{Capped cavity messages: two types of degree constraint}\label{sec:capped}
The diluted matching and tour recursions have precedents in the exploration-game literature~\cite{WastlundCOP,Wastlund,ParisiWastlund}. The $k$th order-statistic recursion and uniqueness at pseudo-dimension one are studied in~\cite{KhandwawalaRDE}; see also the general-factor cut-off approach in the preprint~\cite{KleptsynTriestino}. Recipient exclusion is standard in weighted $b$-matching belief propagation~\cite{BayatiBorgsChayesZecchina}. The following bounded argument treats exact and minimum degrees in parallel, allows bounded iid capacities, and supplies the directed field for our finite-graph certificate.
We first relax the degree constraint. Missing incidences are allowed, but each costs $A=\lambda/2$. This gives a finite-range optimization problem: an edge of cost above $\lambda$ can never compensate for the two penalties it might save. For exact degrees, minimize
\begin{equation}\label{eq:diluted}
 \mathscr D_\lambda(H)=\sum_{e\in H}w_e+\frac{\lambda}{2}\sum_v(K_v-\deg_H(v))
\end{equation}
over simple graphs of degrees at most $K_v$. For minimum degrees, minimize the same expression with $(K_v-\deg_H(v))_+$ and no upper degree restriction. Here $K_v=k$ for the main results; we allow independent positive bounded integer capacities with law $\pi$ in the local proof. An edge of weight greater than $\lambda$ can be deleted without increasing the objective, since its deletion increases the penalty by at most $\lambda$. Thus the cutoff graph is sufficient. The directed message to a neighbor excludes that neighbor from the list of reduced costs, but does not reduce the sender's capacity. On the PWIT, the natural bounded update is~\eqref{eq:rde} with $k$ replaced by $K\sim\pi$. The lower cap is $a=-A$ for exact degrees and $a=0$ for minimum degrees. The latter reflects that an extra edge can always be accepted when it lowers the reduced objective.

For $j\ge1$, define $S_j(x)=e^{-x}\sum_{i=0}^{j-1}x^i/i!$ and $S_\pi=\sum_j\pi_jS_j$. If $\mu$ is a probability law on $[a,A]$ and $\mathscr T\mu$ is the updated law, put $\mathcal H_\mu(t)=\int(t+x)_+^q\mu(\dd x)$. The reduced scores $U_i^r-X_i$ form a Poisson process whose mean count below $t$ is $\mathcal H_\mu(t)$, since $U_i^r-X_i<t$ means $U_i<(t+X_i)_+^q$. The updated message is at least $t$ exactly when fewer than $K$ scores lie below $t$. Consequently for $a<t\le A$ the inclusive survival is $F_{\mathscr T\mu}(t)=S_\pi(\mathcal H_\mu(t))$. At $A$ this is the cap atom. At the lower endpoint $a$ the same formula denotes the strict survival $\PP(X>a)$ (there is no lower atom for exact degree, where $\mathcal H(-A)=0$). This distinction matters for minimum-degree covers.
\begin{proposition}[Uniqueness of the bounded recursion]\label{prop:unique}
For every $q>0$ and $\lambda>0$, for either lower cap and every fixed bounded positive capacity law, the recursive equation has a unique law on $[a,A]$. Extremal finite-depth messages with boundary values $a$ and $A$ converge to the same directed messages almost surely on the tree.
\end{proposition}
\begin{proof}
The update is antitone in each incoming message. Write $\mathscr T_{\rm tree}$ for the pointwise update of all directed messages on the cutoff tree, excluding the recipient. Start with $L_0\equiv a$, $U_0\equiv A$ and define
\[
 L_{h+1}=\mathscr T_{\rm tree}(U_h),\qquad U_{h+1}=\mathscr T_{\rm tree}(L_h).
\]
By antitonicity, $L_h\le L_{h+1}\le U_{h+1}\le U_h$. Their limits obey the crossed recursions because each update involves finitely many eligible edges. Edges above $\lambda$ cannot have reduced cost below $A$. Write $X_-\le_{\rm st}X_+$ for the two laws, with $X_-\sim\mathscr T X_+$ and $X_+\sim\mathscr T X_-$.

Both have an atom at $A$ of mass at least $S_\pi(\lambda^q)>0$. Each $\mathcal H$ is strictly increasing on $[a,A]$ by this atom. The distribution functions have continuous strictly increasing parts on $(a,A)$ and possibly atoms at the endpoints; their generalized inverse quantiles $Q_-,Q_+$ are continuous on $[0,1]$, with common endpoints $a,A$. This remains true with lower and upper terminal plateaus because the distribution has full support between the caps.

Let $\delta=\max_u(Q_+(u)-Q_-(u))$. If $\delta>0$, in the common-quantile coupling $X_+\le X_-+\delta$, and there is strict inequality on the common upper-cap plateau. For $a\le t\le A-\delta$ the contribution of this plateau is strictly increased by the shift (since $t+A\ge0$), and so
\begin{equation}\label{eq:quantile}
 \mathcal H_{X_+}(t)<\mathcal H_{X_-}(t+\delta),\qquad
 S_\pi(\mathcal H_{X_+}(t))>S_\pi(\mathcal H_{X_-}(t+\delta)).
\end{equation}

The strict decrease of $S_\pi$ holds on $[0,\infty)$. Choose an interior maximizing quantile $u$ with $x=Q_-(u)$, $y=Q_+(u)=x+\delta$. We have $x<A$, $y>a$. If $x>a$, $S_\pi(\mathcal H_{X_+}(x))=1-u$ by continuity of the interior distribution; if $x=a$, the strict survival at $a$ is at most $1-u$. For $y<A$ the right side is $1-u$, and for $y=A$ the inclusive survival there is at least $1-u$. This contradicts~\eqref{eq:quantile}. Hence $\delta=0$, and the ordered limits have equal laws, so agree almost surely on the same tree. Independent leaf messages from any bounded fixed point are sandwiched by the extremal recursions, proving distributional uniqueness. The argument applies simultaneously to all directed messages of the countable cutoff forest.
\end{proof}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=4.5cm,y=1.25cm,font=\small]
\begin{scope}
 \draw[->] (0,-1.1)--(0,1.35) node[above]{$Q$};\draw[->] (0,-1)--(1.04,-1) node[right]{$u$};
 \draw[dotted] (0,1)--(1,1);\node[left] at (0,1){$A$};\node[left] at (0,-1){$-A$};
 \draw[inkblue,thick] (0,-1)..controls (.25,-.6) and (.48,.8)..(.69,1)--(1,1);
 \draw[inkred,thick,dashed] (0,-1)..controls (.30,-.95) and (.64,.52)..(.85,1)--(1,1);
 \draw[<->] (.42,-.19)--(.42,.36) node[midway,right]{$\delta$};
 \node[above] at (.86,1.04){common cap};\node[below] at (.5,-1.18){Exact degree};
\end{scope}
\begin{scope}[xshift=6cm]
 \draw[->] (0,-1.1)--(0,1.35) node[above]{$Q$};\draw[->] (0,-1)--(1.04,-1) node[right]{$u$};
 \draw[dotted] (0,1)--(1,1);\node[left] at (0,1){$A$};\node[left] at (0,-1){$0$};
 \draw[inkblue,thick] (0,-1)--(.18,-1)..controls (.35,-.8) and (.49,.75)..(.69,1)--(1,1);
 \draw[inkred,thick,dashed] (0,-1)--(.38,-1)..controls (.50,-.8) and (.64,.45)..(.85,1)--(1,1);
 \draw[<->] (.53,-.42)--(.53,.49) node[midway,right]{$\delta$};
 \node[above] at (.25,-.94){lower atom};\node[above] at (.86,1.04){common cap};
 \node[below] at (.5,-1.18){Minimum degree};
\end{scope}
\end{tikzpicture}
\caption{Two possible quantile configurations. Solid and dashed curves denote $Q_+$ and $Q_-$, respectively. The common upper plateau gives strictness in the shift comparison; the lower plateau for a cover requires the strict survival convention at zero. The curves are schematic.}\label{fig:quantiles}
\end{figure}

\subsection{A certificate on arbitrary finite graphs}\label{sec:certificate}
For one required incidence, the outgoing message is the smallest eligible alternative to the excluded edge, clipped at the penalty. A comparison of the two messages at an edge gives the decision to retain it. For several required incidences, the same comparison uses an excluded-neighbor order statistic. The following elementary observation separates this selection criterion from the optimality certificate.
\begin{lemma}[Excluded-neighbor scores]\label{lem:scores}
Let $s_1<\cdots<s_m$ be real scores with $s_i\ge -A$, and let $k\ge1$. Put $\phi(s)=\min(A,\max(a,s))$, $\phi(+\infty)=A$, and $x_i=\phi(\ord_k(s_j:j\ne i))$. In the exact-degree case $a=-A$, the set $\{i:s_i<x_i\}$ consists of the first $k$ scores below $A$ (or all scores below $A$ when fewer exist). For the minimum-degree case $a=0$, it consists of all negative scores and the first $k$ scores below $A$. Assuming no score ties at the thresholds, the same sets minimize
\[
 \sum_{i\in J}(s_i+x_i)+2A\Delta(J),
\]
where $\Delta(J)=k-|J|$ and $|J|\le k$ in the exact case, and $\Delta(J)=(k-|J|)_+$ with arbitrary $J$ in the cover case.
\end{lemma}
\begin{proof}
If $m>k$, then $x_i=\phi(s_{k+1})$ in the first block $i\le k$ and $x_i=\phi(s_k)$ in the second block $i>k$. If $m\le k$, all $x_i=A$ and only the first block exists. In the first block the selection test is equivalent to $s_i<A$; outside it the test fails for $a=-A$, since $s_i>s_k\ge -A$, and for $a=0$ it succeeds exactly when $s_i<0$. These claims follow directly by clipping the excluded order statistic.

For the minimization, the transformed values $s_i+x_i$ are ordered within each block. Across the blocks they are also ordered, because $\phi(s_{k+1})-\phi(s_k)\le s_{k+1}-s_k$. Below $k$ chosen edges, adding one of these values saves $2A$ in penalty, and the values in the first block are less than $2A$ precisely when $s_i<A$. Above $k$ edges the cover has zero marginal penalty; the values in the second block are negative precisely when the original scores are negative, because either $s_k<0$ and $\phi(s_k)=0$, or all later scores are nonnegative. This proves both minima, including the possibility of fewer than $k$ eligible scores.
\end{proof}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.45cm,y=0.8cm,font=\small]
 \node[anchor=east] at (0,0) {Reduced score $s_i$};
 \node[anchor=east] at (0,-1.15) {Excluded message $x_i$};
 \node[anchor=east] at (0,-2.3) {Sum $s_i+x_i$};
 \foreach \i/\s/\x/\t in {1/1/4/5,2/2/4/6,3/4/2/6,4/6/2/8}{
   \ifnum\i<3
    \node[draw=inkblue,fill=inkblue!8,rounded corners=2pt,minimum width=1.05cm,minimum height=.56cm] at (\i,0) {$\s$};
   \else
    \node[draw=black!45,rounded corners=2pt,minimum width=1.05cm,minimum height=.56cm] at (\i,0) {$\s$};
   \fi
   \node at (\i,-1.15) {$\x$};\node at (\i,-2.3) {$\t$};
   \node[font=\footnotesize] at (\i,.55) {$i=\i$};
 }
 \draw[inkblue,thick] (.6,.43)--(2.4,.43);
 \draw[densely dashed,black!55] (2.5,.7)--(2.5,-2.65);
 \draw[inkred,thick] (1.7,-2.68)--(3.3,-2.68);
 \node[anchor=north,font=\footnotesize,text=inkred] at (2.5,-2.72) {Boundary tie};
 \node[anchor=south,font=\footnotesize,text=inkblue] at (1.5,.76) {first two scores};
\end{tikzpicture}
\caption{The excluded-neighbor update, in a simple exact-degree example with $k=2$, $A=5$ and $a=-A$. Excluding either of the first two neighbors makes the second remaining score equal to $4$; excluding either later neighbor makes it equal to $2$. The transformed sums remain ordered, with a possible tie at the boundary. The canonical selection is still the first two reduced scores. This is the algebra behind Lemma~\ref{lem:scores}.}\label{fig:excluded-example}
\end{figure}

On the limiting tree apply the lemma to $s_i=w_i-X_{i\to o}$ and $k=K_o$. Its first assertion yields the symmetric edge criterion
\begin{equation}\label{eq:edge}
 w_{ij}<X_{i\to j}+X_{j\to i}.
\end{equation}
The marked Poisson scores have no ties with one another or the thresholds $0,A$ almost surely. Under an inserted edge, its label is integrated against Lebesgue measure and is independent of the two deleted half-trees, so equality in this criterion has zero intensity. Mutual selection is therefore consistent. The exact case has degree at most $K_o$ and the cover has a possibly larger, finite cutoff degree.

The lower bound rests on a deterministic inequality that does not require the finite graph to be a tree, nor the messages to solve any recursion.
\begin{proposition}[Finite-graph cancellation certificate]\label{prop:certificate}
For arbitrary directed numbers $m_{v\to i}\in[a,A]$ on the cutoff graph define
\begin{equation}\label{eq:cert}
 \ell_v=\min_J\left\{\sum_{i\in J}(w_{vi}-m_{i\to v}+m_{v\to i})+\lambda\,\Delta_v(J)\right\},
\end{equation}
where the minimum is over incident neighbor sets with $|J|\le K_v$ and $\Delta_v=K_v-|J|$ in the exact case; in the cover case it is over all incident neighbor sets and $\Delta_v=(K_v-|J|)_+$. Then every admissible partial graph of the cutoff graph satisfies
\begin{equation}\label{eq:certbound}
 2\mathscr D_\lambda(H)\ge\sum_v\ell_v.
\end{equation}
Consequently~\eqref{eq:certbound} holds for every admissible graph on the full graph as well: deleting its edges of weight greater than $\lambda$ cannot increase the diluted objective (in either case the missing-incidence penalty increases by at most $\lambda$ per deletion). For the canonical messages on the cutoff Poisson tree, the expected root certificate equals twice the corresponding value in~\eqref{eq:localvalue}.
\end{proposition}
\begin{proof}
For any admissible partial graph, insert its incident sets into the local minima. The reason for the signs in~\eqref{eq:cert} is that they cancel across each selected edge. In the sum over vertices, the contributions at the two ends of an edge $vi$ are
\[
 \underbrace{w_{vi}-m_{i\to v}+m_{v\to i}}_{\text{at }v}
 +\underbrace{w_{vi}-m_{v\to i}+m_{i\to v}}_{\text{at }i}=2w_{vi}.
\]
Thus summing the local bounds proves~\eqref{eq:certbound}, without an assumption about the messages or the cycles of the graph.

At the tree optimum Lemma~\ref{lem:scores} shows that the symmetric selection attains the local minimum in~\eqref{eq:cert}. The root deficit is $(K-P)_+$, where $P$ counts scores below $A$; the root capacity is independent of the incoming score process.

By the Poisson insertion formula, for an edge of label $u$ the two deleted half-trees are independent copies and exchanging their endpoints preserves the selection event. Consequently the expected incoming and outgoing message sums over selected root edges agree. They are integrable since messages are bounded and the root cutoff degree has all moments. The incident selected weight has expectation
\[
 \int_0^\infty q w^q\PP(X+X'>w)\dd w
 =\frac{q}{q+1}\E(X+X')_+^{q+1}.
\]
The expected vertex certificate is therefore twice the local value in~\eqref{eq:localvalue}, or the analogous mixed-capacity value with $K$ independent of $P$.
\end{proof}
\begin{proposition}[Diluted limits and finite-depth rules]\label{prop:diluted}
At fixed $\lambda,r>0$, both iterated geometric expectation accumulation values of the diluted optimum per vertex equal the corresponding value~\eqref{eq:localvalue}; the independent-edge expected limit is the same. For both constraints there are fixed-depth feasible local rules whose limiting cost and mean degree deficit approach those of the canonical cutoff-tree rule. These statements also hold for bounded iid positive capacities, without parity restriction, and on tori with arbitrary norm distances and the matching volume normalization.
\end{proposition}
\begin{proof}
Use $h$ iterations of the directed recursion initialized at the upper cap, excluding the recipient at every step. Choose the root's incident set by the relevant reduced-score rule, resolving finite-graph ties by iid continuous priorities, and retain only mutual choices. The resulting graph is admissible for the diluted problem even when the cutoff graph has cycles. For the lower bound evaluate~\eqref{eq:cert} with the same finite-depth directed values.

On the PWIT these local costs, deficits and certificates converge by Proposition~\ref{prop:unique}, because the cutoff list is finite and the limiting threshold comparisons have no ties. For the exact case, the costs and certificate are bounded by constants depending only on $\lambda,k_{\max}$, where $k_{\max}=\max\operatorname{supp}\pi$. For the cover case the incident cost is bounded by $\lambda$ times the root cutoff degree, and $|\ell_v|\le\lambda(k_{\max}+\deg_{\rm cut}(v))$. Their second moments are uniformly bounded in the binomial and Poisson models at fixed cutoff.

Thus local convergence from Lemma~\ref{lem:explore} and its binomial/independent-edge versions transfers the expected tests, even if they are unbounded in the cover case. The finite-graph inequality~\eqref{eq:certbound} gives the lower bound and the mutual rule the upper bound. Let depth increase only after the iterated geometric limit (or the independent-edge limit). The mean certificate identity proves the assertion. The same convergence applies separately to the local rule's incident cost and degree deficit.
\end{proof}
The finite diluted optima increase with the penalty. Proposition~\ref{prop:diluted} implies the same monotonicity for each limiting value $D$. In particular the limits defining $F_k,G_k$ exist in $[0,\infty]$. We will establish their finiteness before removing the penalty.

In capacity one the overlap with weighted matching theory is particularly direct. On the cutoff graph, the diluted exact-degree cost is
\[
 \frac{\lambda N}{2}-\max_M\sum_{e\in M}(\lambda-w_e),
\]
where the maximum is over matchings. On the tree the change of variables $Z=A-X$ gives $Z=\max(0,\sup_i(\lambda-w_i-Z_i))$. Thus the qualitative fixed-cutoff capacity-one limit belongs to the setting of maximum-weight matchings on locally convergent graphs~\cite{GamarnikNowickiSwirszcz,EnriquezLiuMenardPerchet}; the atomless bounded weights and the cutoff-degree moment bounds are those in the preceding exploration. The general weighted-subgraph framework of Salez~\cite{SalezSubgraphs} is another close antecedent. We retain the elementary proof above to handle both degree conventions and to keep the deterministic cancellation inequality available for the quantitative logarithmic argument. None of these qualitative fixed-cutoff statements alone controls exact completion.

\section{The assignment comparison as a completion tool}\label{sec:assign}
Suppose the local rule has already produced a partial graph. Its vertices of positive deficit are determined by the geometry of the bulk sample; even conditioning on their number does not make them iid. To fill a particular layer of deficits we need an assignment between this dependent cloud and a fresh uniform cloud of equal size. The following theorem is formulated for the continuous version of that assignment, because the exact expectation identity below converts it to the discrete problem. The ordinary bipartite problem, treated in~\cite{BipartiteCompanion}, corresponds to retaining every point. Theorem~\ref{thm:uniformthin} is the form needed when retention and the rule itself depend on dimension. We postpone the proof to Section~\ref{sec:transport}, so that the reader can first see how the discrete constructions use it.

Let $\mathcal P$ be a Poisson process of intensity $b>0$ on $\Omega_V$ with iid marks, and let $\mathcal S$ be a graph-local thinning (Definition~\ref{def:local}). Assume its retention probability on the corresponding Poisson tree at intensity $b$ is positive. Write $t_d$ for its actual retained intensity, well-defined independently of $V$ for sufficiently large tori at fixed $d$. It tends to $t>0$ by Lemma~\ref{lem:explore}. Independently assign each base point an exponential appetite of mean one, and call the retained points $Y_i$ with appetites $E_i$. The rule is not allowed to use the appetites. Let $\theta=V^{-1}\sum_i E_i$. Denote by $\OT_c$ the total transport cost between finite measures of equal mass, with cost $c(x,y)=U(x,y)^r$.
\begin{theorem}[Graph-local semidiscrete comparison]\label{thm:thin}
Define for fixed $r>0$
\begin{equation}\label{eq:Cstar}
 \Cstar(r)=\sup_{\lambda>0}2D_{\lambda,1}^{(-A)}(r).
\end{equation}
Then $0<\Cstar(r)\le\Gamma(1+r)\Gamma(2+r)$ (this bound is proved directly in~\eqref{eq:gamma}, independently of any geometric estimate), and for each fixed thinning as above there are $c,C>0$ such that, for sufficiently large $d$,
\begin{equation}\label{eq:thin}
 \limsup_{V\to\infty} V^{-1}\E\OT_c\left(\theta\dd x,\sum_i E_i\delta_{Y_i}\right)
 \le t_d^{1-r}\{\Cstar(r)+Ce^{-cd}\}.
\end{equation}
The theorem is Euclidean, and allows every fixed $r>0$. Constants may depend on the rule, $b$ and $r$; the next theorem gives a separate uniform result on every bounded ratio interval. The trivial thinning is allowed.
\end{theorem}

\begin{theorem}[Uniform comparison for polynomially rare thinnings]\label{thm:uniformthin}
Fix base intensity $b>0$, $p_0>0$, an upper ratio $\bar r>0$, and finite constants $\alpha_*,\beta_*\ge0$. Allow the graph-local rule to depend on $d$, with original-coordinate volume cutoff at most $d^{\beta_*}$ and decision and insertion-influence depths at most $H_d$, including boundary adjacency queries. Assume
\[
 (H_d+1)\log d=o(d),\qquad \delta_d\ge d^{-\alpha_*},
\]
where $\delta_d$ is its actual base-Palm retention probability. Put $t_d=b\delta_d$. For all sufficiently large $d$, uniformly for $p_0\le p\le\bar r d$, $r=p/d$, one has
\[
 \limsup_{V\to\infty}V^{-1}\E\OT_{U^r}\left(\theta\dd x,\sum_i E_i\delta_{Y_i}\right)
 \le t_d^{1-r}\{C_*(r)+Ce^{-cd}\}.
\]
The constants $C,c>0$ are independent of $p$ and of the thinning functions under the common bounds; the starting dimension may depend on the specified depth sequence. The rule cannot use the independent exponential appetites. The theorem is Euclidean and includes $p<1$. All choices at a given $d$ are fixed before the volume limit.
\end{theorem}
Appendix~\ref{app:uniform} proves this strengthening by tracking the growth in the preceding comparison and using the elementary saturation bound of Lemma~\ref{lem:uniformsaturation}. By Proposition~\ref{prop:bridge}, $\Cstar(r)=\mathcal C(r)$ is the bipartite random-link constant of~\cite{BipartiteCompanion}. For the trivial thinning with $b=1$, Theorem~\ref{thm:thin} is thus an upper bound of the same type as the Euclidean fixed-ratio theorem of~\cite{BipartiteCompanion}; the new content of Theorems~\ref{thm:thin} and~\ref{thm:uniformthin} is the dependence of the target cloud on the bulk, through the thinning, and the uniformity in the rule and the ratio.

\subsection{Why exponential appetites arise}
The exact averaging identity of Xu~\cite[Theorem 2]{Xu} states that, for fixed targets $y_1,\ldots,y_m$ and iid sources $X_1,\ldots,X_m$ of probability law $\mu$ on a compact space with continuous cost,
\begin{equation}\label{eq:Xu}
 \E\min_{\sigma\in S_m}\sum_i c(X_i,y_{\sigma(i)})
 =m\E_W\OT_c\left(\mu,\sum_i W_i\delta_{y_i}\right),
 \quad W\sim\operatorname{Dir}(1,\ldots,1).
\end{equation}
The identity holds more generally for signed integrable costs on an arbitrary probability space; a self-contained proof in that generality, following Xu's finite transportation argument, is given in~\cite[Theorem~3.1 and Appendix~A]{BipartiteCompanion}, together with the Gamma--Dirichlet form below~\cite[Corollary~3.2(i)]{BipartiteCompanion}.
 For independent $E_i\sim\operatorname{Exp}(1)$, $S=\sum_i E_i$ is independent of $(E_i/S)_i\sim\operatorname{Dir}(1,\ldots,1)$, with $\E S=m$. By homogeneity, on a volume-$V$ torus and for uniform sources, the right side equals
\begin{equation}\label{eq:xugamma}
 \E_E\OT_c\left((S/V)\dd x,\sum_i E_i\delta_{y_i}\right).
\end{equation}
Both sides are zero for $m=0$. Since the identity holds for every fixed target configuration, it may be applied conditionally on a dependent target set $\mathcal S$ of size $m$. The only independence required is that the sources be iid uniform under that conditioning; the target positions are arbitrary. Therefore~\eqref{eq:thin} bounds the expected cost of attaching the graph-local thinning to an independent group of the same (random) size. If we use it only on an event determined by the base, its conditional cost times that event's indicator is bounded by the unrestricted nonnegative expectation. We will repeatedly use this fact without conditioning the reserve locations on any geometric event.

\subsection{Ordinary iid groups}
For fixed $d,p=rd$, let $b_m$ denote the expected cost per pair for assignment between two iid uniform $m$-samples on the unit torus with raw cost $\operatorname{dist}^p$. Set $b_0=0$ and let $P_d(V)$ be the left side of~\eqref{eq:thin} before the limsup for the unit-intensity unthinned process. Conditional on its count $N_V\sim\Pois(V)$, the targets are iid uniform, so~\eqref{eq:xugamma} and scaling give exactly
\begin{equation}\label{eq:poisson}
 P_d(V)=\omega_d^r V^{r-1}\E[N_V b_{N_V}].
\end{equation}
The sequence $(b_m)_{m\ge1}$ is nonincreasing. To see this, average the padded optimal permutation matrices of all row/column-deleted $m$-square submatrices of a deterministic $(m+1)$-square cost matrix. Every row and column of the average sums to $m/(m+1)$. Multiply by $(m+1)/m$ and use the Birkhoff theorem. Taking expectations gives $b_{m+1}\le b_m$. For $V=(1-\tau)m$, $0<\tau<1$, retain just the terms $N_V\le m$ in~\eqref{eq:poisson}; they give at least $\omega_d^r V^{r-1}b_m\E[N_V\ind_{\{N_V\le m\}}]$. The last expectation equals $V(1-o(1))$. Take $m\to\infty$ and then $\tau\downarrow0$. Theorem~\ref{thm:thin} yields
\begin{equation}\label{eq:binom}
 \limsup_{m\to\infty}\omega_d^r m^r b_m\le \bar C_d(r):=\Cstar(r)+C_r e^{-c_r d}
\end{equation}
for sufficiently large $d$. At each such fixed $d$, $K_d(r):=\sup_{m\ge1}\omega_d^r m^r b_m<\infty$. In particular, for two independent uniform groups of size $m$ on $\Omega_N$, the expected assignment cost per original vertex is
\begin{equation}\label{eq:group}
 \frac1N\E\operatorname{assignment}_c=(m/N)^{1-r}\,\omega_d^r m^r b_m.
\end{equation}
This formula remains true conditional on an initial sigma-field if the groups have iid uniform laws and their size is fixed by that sigma-field. It makes the density exponent $1-r$ explicit: dilating a density-$t$ group to density one changes volume labels by a factor $t$, while the number of assignment edges per original volume is $t$. The product is $t\cdot t^{-r}$. The upper bound~\eqref{eq:binom} is the assignment input used in the monocolor proofs. A uniform two-color consequence is recorded below as a check of the stronger comparison.

\section{From partial solutions to exact degree constraints}\label{sec:completion}
The diluted value is already identified. The task is now to remove the penalty by turning a partial graph into one satisfying every degree constraint. We begin with covers, for which a direct addition of edges suffices. For exact degrees we will need to reserve vertices of known residual degree, so that both ends of each added edge can be accounted for.

\subsection{Minimum-degree covers: monotone repair}\label{sec:cover}
Here the feasibility constraint is preserved by adding edges, and this removes the need for a sparse reserve. Let $U_{(k)}(v)$ denote the $k$th smallest volume label incident to $v$ in the full geometric or independent-edge graph. At fixed dimension followed by $N\to\infty$, it converges in law and in every fixed positive moment to a Gamma$(k,1)$ variable. To verify the moment assertion, for a volume label $u$ within the nonwrapping range of the ball the count of other vertices is $\operatorname{Bin}(N-1,u/N)$. Its lower-tail probability of fewer than $k$ vertices is bounded by $C_k(1+u^{k-1})e^{-c u}$ when $N$ is large and $u$ is below a fixed small multiple of $N$. Beyond this range the probability is exponentially small in $N$ at fixed $d$; the maximum label is $C_dN$. In the independent-edge case the same binomial calculation holds on $[0,N]$. Integrating these tails gives convergence of moments and
\begin{equation}\label{eq:nearestmoment}
 \lim_{N\to\infty}\E U_{(k)}(v)^s=\frac{\Gamma(k+s)}{\Gamma(k)},\qquad s>0.
\end{equation}
This argument applies to each fixed norm as well. The bound after the inner limit is independent of dimension and norm. In particular joining every vertex to its $k$ nearest neighbors gives a feasible minimum-degree cover, with total cost at most the sum of those $Nk$ directed edge costs. Proposition~\ref{prop:diluted} implies
\[
 G_k(r)\le k\,\Gamma(k+r)/\Gamma(k)<\infty.
\]
For any fixed $\lambda$ the canonical mean missing degree is at most $2G_k(r)/\lambda$. Choose $\lambda$ large, then the local recursion depth large. The resulting mutual partial rule has cost per vertex at most $G_k(r)+\eta$ in the limit, and its probability of deficiency at a root can be made arbitrarily small. For a finite graph, at each deficient vertex take the union of the graph with the $k$ edges from that vertex to its $k$ nearest neighbors. The new graph is simple and has degree at least $k$. The additional cost per vertex is bounded in expectation by
\[
 k\E[\ind_{\{\deg(v)<k\}} U_{(k)}(v)^r]
 \le k\PP(\deg(v)<k)^{1/2}\bigl(\E U_{(k)}(v)^{2r}\bigr)^{1/2}.
\]
The two limits and~\eqref{eq:nearestmoment} make this arbitrarily small for each fixed $r>0$. The exact optimum is at least the diluted optimum for every $\lambda$. Letting the local deficit and $\eta$ tend to zero proves Theorem~\ref{thm:cover}, including the independent-edge version. There is no restriction on $r$ from this repair. \begin{corollary}[Random minimum-degree demands]\label{cor:mixedcover}
Theorem~\ref{thm:cover} holds with iid bounded positive integer demands of any law $\pi$, with the analogous mixed-capacity limit $G_\pi(r)$. No parity assumption is needed.
\end{corollary}
\begin{proof}
Use the mixed-capacity diluted rule and add the $k_{\max}$ nearest edges at deficient vertices. The same moment bound with $k_{\max}$ controls the cost and gives finiteness of the mixed penalty limit. Adding edges never creates a violation at another vertex.
\end{proof}
\paragraph{A classical normalization check.}
For $k=r=1$ and lower cap zero, the message survival for $0<t\le A$ is $b_A e^{-t}$, where $b_A=\exp(-\E X)$ and $\E X=b_A(1-e^{-A})$. Thus $b_A\to b$, the positive solution of $b=e^{-b}$. The cap deficit term $A b_A e^{-A}$ tends to zero, while $\E X\to b$ and $\E X^2\to2b$. Equation~\eqref{eq:localvalue} yields $G_1(1)=b+b^2/2$, the classical edge-cover normalization per vertex (cf.~\cite{HW,KS}).

\subsection{Finiteness and local rules for exact degrees}
For exact degrees the previous repair would generally exceed some prescribed degrees. We will use the assignment estimate instead. For homogeneous degree $k$, take a sample of size divisible by $k+1$, divide it into $k+1$ equal independent groups and match each pair of distinct groups once. Each vertex receives exactly $k$ different neighbors. For every fixed $r>0$ the ordinary assignment bound~\eqref{eq:binom} and local diluted limit show that
\begin{equation}\label{eq:Ffinite}
 F_k(r)\le\frac{k(k+1)^r}{2}\Cstar(r)<\infty.
\end{equation}
Indeed the cost per vertex is bounded in the iterated limit by the displayed quantity, and the same graph is feasible for every diluted penalty. The use of a subsequence of divisible sample sizes is legitimate because Proposition~\ref{prop:diluted} already identifies both diluted accumulation values. For iid positive capacities with law $\pi$ supported on $\{1,\ldots,k_{\max}\}$, apply the construction within each class $j$, leaving at most $j$ vertices there uncovered and paying their diluted penalty. At fixed $d$, counts far below their means have exponentially small probability, so the diameter bound is harmless. On typical counts use~\eqref{eq:binom} uniformly for all group sizes exceeding a diverging threshold. It follows that the corresponding exact-degree penalty limit $F_\pi(r)$ is bounded by
\[
 \frac{\Cstar(r)}2\sum_{j:\pi_j>0}j(j+1)^r\pi_j^{1-r}.
\]
For the independent-edge proof when $0<r<1$, finiteness can instead be obtained without any geometric estimate. In the same group construction a greedy assignment of size $m$ costs in expectation at most $\Gamma(1+r)N^r\sum_{j=1}^m j^{-r}\le C_r N^r m^{1-r}$, by taking the smallest of the independent entries in each new row among the unused columns. A fixed number of group pairs gives a bounded cost per vertex, also after partitioning by capacity classes and charging the bounded remainders at fixed penalty. The independent-edge part of Proposition~\ref{prop:diluted} then gives finiteness of the same penalty limit directly. Thus neither the independent-edge factor nor tour theorem requires the geometric comparison.

In either case the canonical mean missing degree at penalty $\lambda$ is at most $2F/\lambda$. Given $\eta>0$ and any positive target deficit, choose a large fixed penalty and then a large fixed depth in Proposition~\ref{prop:diluted}. This gives a graph-local partial factor whose limiting cost per vertex is at most $F+\eta$ and whose limiting mean missing degree is below the target. For every nonempty possible deficit layer $\{K_v-\deg(v)\ge j\}$ the tree retention probability is positive: a root of capacity at least $j$ with no neighbors at the fixed cutoff is an example. The local rule and all its marks are independent of the exponential appetites used in Theorem~\ref{thm:thin}.

\subsection{Layered reserve completion}\label{sec:layers}
A vertex with deficit $j$ needs $j$ distinct new neighbors. To avoid collisions, use one assignment for each of the layers $1,\ldots,k$: layer $i$ consists of the vertices whose deficit is at least $i$. Use disjoint reserve groups for the different layers. Every reserve vertex used in an attachment then has exactly one incident edge, irrespective of how many deficits its original neighbor had. The remaining reserve problem is thus a homogeneous-degree problem on fresh iid groups; Figure~\ref{fig:layers} illustrates the case $k=3$.

We first work deterministically. Let a partial $k$-factor on $M$ base vertices have maximum degree $k$, and let $N-M$ additional vertices be available, with $kN$ even. Define the layers
\[
 D_j=\{v\text{ in base}:k-\deg(v)\ge j\},\qquad d_j=|D_j|,\qquad D=\sum_{j=1}^k d_j.
\]
The number $D$ is the total missing degree. Suppose the reserve has at least $D+R_*$ vertices for a sufficiently large constant $R_*$ depending only on $k$. Assign a distinct reserve group of size $d_j$ to each layer, matching the points of the layer to that group. A vertex occurring in several layers receives distinct neighbors. After these assignments all base degrees are correct. Exactly $D$ reserve vertices now have degree one; all other reserve vertices have degree zero. Hence the final step involves only reserve vertices. The geometry of the base no longer affects their degree demands.

For the attached class split into $k$ groups of size $\lfloor D/k\rfloor$, leaving fewer than $k$ vertices. Match every pair of groups once to supply residual degree $k-1$. For the unattached class first set aside $2k+2$ vertices, divide the rest into $k+1$ equal groups leaving a bounded remainder, and match every distinct pair once to supply degree $k$. All new edges are simple because different group-pairs are disjoint edge sets. The bounded remainder has required degrees in $\{k-1,k\}$ and even sum: the full remaining demand after attachments is
\[
 k(N-M)-D=kN-2kM+2|E_{\rm base}|,
\]
and the bulk systems consume even sums. For $k\ge2$ the remainder sequence is graphical by Erd\H os--Gallai. In fact for a sequence with values in $\{k-1,k\}$ and length $n_*\ge2k+2$, its inequality for $s<k$ follows from $\min(s,k-1)=s$ and $n_*-1\ge k$; for $s=k$ its right side is at least $n_*(k-1)\ge k^2$; for $s\ge k+1$ the term $s(s-1)$ alone dominates $ks$. For $k=1$ the degree-one remainder is even and can be paired. Choose any such bounded remainder graph. This proves feasibility using only assignments and a bounded number of extra edges.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \node at (0,2.7){base};\node at (3.4,2.7){disjoint reserve groups};
 \foreach \y/\lab in {2/1,1/2,0/3}{\fill[inkblue] (0,\y) circle(4pt);\node[left] at (0,\y){deficit \lab};}
 \foreach \x/\y in {2.1/2,2.1/1,2.1/0,3.8/1,3.8/0,5.5/0}{\fill[inkred] (\x,\y) circle(4pt);}
 \draw[inkred,rounded corners] (1.8,-.25) rectangle (2.4,2.25);\draw[inkred,rounded corners] (3.5,-.25) rectangle (4.1,1.25);\draw[inkred,rounded corners] (5.2,-.25) rectangle (5.8,.25);
 \foreach \x/\lab in {2.1/1,3.8/2,5.5/3}{\node[below] at (\x,-.3){$D_{\lab}$};}
 \foreach \y in {2,1,0}{\draw[link,inkred,dashed] (.13,\y)--(1.99,\y);}
 \draw[link,inkred,dashed] (.08,1.08) to[bend left=22] (3.69,1.05);\draw[link,inkred,dashed] (.08,-.08) to[bend right=18] (3.69,-.05);\draw[link,inkred,dashed] (.08,-.13) to[bend right=30] (5.39,-.06);
 \draw[gray] (6.2,-.8)--(6.2,2.7);
 \node at (8.8,2.7){attached reserve};
 \node[draw=inkblue,rounded corners] (a) at (8.8,1.8){group 1};\node[draw=inkblue,rounded corners] (b) at (7.5,.1){group 2};\node[draw=inkblue,rounded corners] (c) at (10.1,.1){group 3};
 \draw[inkblue,thick] (a)--(b)--(c)--(a);\node[align=center] at (8.8,-.65){one matching per group-pair};
\end{tikzpicture}
\caption{Layered completion for degree three. A base vertex with deficit $j$ is matched to $j$ different reserve groups. Attached vertices subsequently need two additional neighbors and can be completed using three equal groups. Unattached vertices use four groups.}\label{fig:layers}
\end{figure}

The cost scale of this construction is simple. A class of residual degree $j$ and asymptotic fraction $a$ of the full sample is divided into $j+1$ groups of size about $aN/(j+1)$, requiring $j(j+1)/2$ assignments. By~\eqref{eq:group} the asymptotic cost per original vertex is bounded by
\begin{equation}\label{eq:reservecost}
 \frac{j(j+1)^r}{2}\,a^{1-r}\Cstar(r).
\end{equation}
This is the origin of the subcritical range for exact degrees.

\subsection{Geometric exact factors}\label{sec:factorproof}
The diluted lower bound gives $\liminf_d B^-_{d,k\text{-factor}}(r)\ge F_k(r)$ by first fixing $\lambda$, then sending it to infinity. To prove the upper bound, fix $0<r<1$, $0<\epsilon<1/2$, and $\eta>0$. Put $b=1-\epsilon$. On $\Omega_N$ take an infinite iid list of points and an independent $M\sim\Pois(bN)$. The first $M$ are the base Poisson cloud, and the first $N$ always form the full sample, even when $M>N$. The latter convention is important: the distribution of the full sample is never conditioned on a favorable count.

Apply the fixed local partial rule at intensity $b$ obtained by dilating the unit-intensity rule. Choose its limiting mean missing degree sufficiently small that the limiting layer intensities $t_j$ (per original volume, including the factor $b$) satisfy $t=\sum_j t_j<\epsilon/4$. The limiting cost per original vertex is at most $b^{1-r}(F_k(r)+\eta)$. The actual layer intensities $t_{j,d}$ converge to $t_j$ by Lemma~\ref{lem:explore}. At fixed $d$ and for large $N$, each layer count has variance $O_d(N)$. One direct proof divides the torus into boxes of bounded side at fixed $d$: a local count is bounded by the base Poisson count in its box, is determined by the process in a deterministic enlargement, and is independent of all but a bounded number of other boxes (with constants depending on $d$ and the rule). Sum their bounded covariances. Together with $\Var M=bN$ and the strict slack this proves
\[
 \PP(N-M-D<\epsilon N/4)=O_d(N^{-1}).
\]
On this failure event use any exact $k$-factor on the first $N$ vertices, for example a circulant construction when $N>k$ and $kN$ is even. Each edge has cost at most $\omega_d^r(\sqrt d/2)^{rd}N^r$, since the torus diameter is $\tfrac{\sqrt d}2N^{1/d}$. The normalized expected failure cost is $O_{d,k,r}(N^{r-1})=o(1)$ in the inner limit. On success there are enough vertices for the bounded parity remainder of Section~\ref{sec:layers}.

Condition on the entire marked base and its count. The reserve labels assigned to layers and internal groups are designated using only counts, never locations. Conditional on the base, all reserve locations are iid uniform. The attachment to layer $j$ therefore satisfies~\eqref{eq:xugamma}, and Theorem~\ref{thm:thin} bounds its contribution after the inner limit by
\begin{equation}\label{eq:attachment}
 t_{j,d}^{1-r}\{\Cstar(r)+C_j e^{-c_jd}\}.
\end{equation}
Here the good event is base-measurable, so the unconditional nonnegative semidiscrete expectation bounds its contribution on that event. Layers are generally dependent, but linearity of expectation is enough. Conditional on the base, the reserve-internal assignments each involve disjoint iid location groups. Their costs may be dependent because groups can be shared. By count concentration, the attached and unattached fractions converge in probability at fixed $d$ to $\sum_jt_{j,d}$ and $\epsilon-\sum_jt_{j,d}$. Use~\eqref{eq:binom} uniformly over sufficiently large group sizes and the fixed-$d$ bound $K_d(r)$ on all sizes for groups with vanishing fraction. Formula~\eqref{eq:group}, bounded fractions, and $1-r>0$ justify passing to expectations. The bounded remainder costs $O_{d,k,r}(N^{r-1})$ per vertex. Thus
\begin{align}\label{eq:factorbudget}
 \limsup_d B^+_{d,k\text{-factor}}(r)\le{}&b^{1-r}(F_k(r)+\eta)+\Cstar(r)\sum_{j=1}^k t_j^{1-r}\notag\\
 &+\frac{(k-1)k^r}{2}\Cstar(r)t^{1-r}
   +\frac{k(k+1)^r}{2}\Cstar(r)(\epsilon-t)^{1-r}.
\end{align}
Since $\sum_jt_j^{1-r}\le k^r t^{1-r}$ and $t<\epsilon/4$, all reserve terms are $O_{k,r}(\epsilon^{1-r})$. Send $\epsilon,\eta$ to zero after the two limits. This proves the geometric factor assertion of Theorem~\ref{thm:factor}.

\subsection{Independent-edge factors and bounded prescribed degrees}
For the independent-edge model take the deterministic first $M=\lfloor bN\rfloor$ vertices as base and normalize their labels by $M$, rather than $N$. Thus their costs in the full sample are multiplied by $(N/M)^r$. The local rule and its limits are the same. Layer count variances are $O(N)$ by Efron--Stein: resampling a base edge can affect decisions only if at least one of its two versions lies below the fixed cutoff, an event of probability $O(N^{-1})$. Conditional on those versions, the affected fixed-hop neighborhood of its endpoints in the union graph has uniformly bounded second moment by path counting in an independent-edge graph. Resampling an iid vertex mark has bounded second-moment influence for the same reason. Summing over the $O(N^2)$ edge and $N$ vertex variables gives $O(N)$. Consequently the failure probability is $O(N^{-1})$; the maximum edge weight $N^r$ makes its expected normalized cost vanish for $r<1$.

Use the same deterministic layered completion. Every attachment or reserve-internal assignment connects disjoint groups using independent edge variables not belonging to the exposed base array. Conditional on the base and group labels, greedy row-by-row assignment between groups of size $m$ has expected cost at most
\begin{equation}\label{eq:greedy}
 N^r\sum_{j=1}^m\E\min(U_1,\ldots,U_j)^r
 \le \Gamma(1+r)N^r\sum_{j=1}^m j^{-r}\le C_r N^r m^{1-r}.
\end{equation}
The unused columns at each step are determined by preceding rows, not by the independent weights of the current row. The first inequality follows by integration of $(1-u)^j\le e^{-ju}$. Each group-pair can be estimated separately, and the bounded remainder costs $O(N^{r-1})$ per vertex. Sending the reserve fraction to zero gives the independent-edge equality in~\eqref{eq:factor}. Since $\Cstar(r)=2F_1(r)$ by the definitions~\eqref{eq:Cstar} and~\eqref{eq:localvalue}, the constant $\Cstar(r)$ of Theorem~\ref{thm:thin} is thereby identified, for $0<r<1$, with the independent-edge monocolor matching value per pair. (For every $r>0$ it is identified with the bipartite value in Proposition~\ref{prop:bridge}.)

\begin{corollary}[Bounded random prescribed degrees]\label{cor:mixed}
Let the required degrees be iid with a fixed law $\pi$ supported on positive integers at most $k_{\max}$, all of the same parity. Take even $N$ if the parity is odd. Then~\eqref{eq:factor} holds with the mixed-capacity value $F_\pi(r)$ for every fixed $0<r<1$.
\end{corollary}
\begin{proof}
Use the mixed-capacity local rule of Proposition~\ref{prop:diluted} and the layers $D_j=\{K_v-\deg(v)\ge j\}$. Attach each missing incidence to a different reserve vertex. Reveal reserve capacity marks independently of locations and outside-base edge weights. Partition reserve labels according to remaining degree $K_v-1$ (attached) or $K_v$ (unattached). For every class of positive residual degree $j$ use $j+1$ equal groups as before. Set aside at least $k_{\max}^2+k_{\max}$ positive-demand unattached vertices in the bounded remainder, which is possible on the same good event. Include all division remainders; residual-zero vertices need no edges. The remaining degree sum is even by the original parity condition. A bounded sequence of maximum degree $k_{\max}$ with at least $k_{\max}^2+k_{\max}$ positive entries is graphical when its sum is even: for $s\le k_{\max}$ in Erd\H os--Gallai the complement contributes at least $k_{\max}^2$ terms of size at least one, and for $s\ge k_{\max}+1$ the term $s(s-1)$ suffices. The same argument proves graphicality of the full sample at every sufficiently large admissible size, giving the failure fallback. Conditional on the base and capacity labels, the groups are still iid uniform, or have independent relevant edge arrays in the random-link model. There are boundedly many group-pair assignments, of total cost $O_{k_{\max},r}(\epsilon^{1-r})$ in the iterated limit; the attachments have the bound~\eqref{eq:attachment}. The remainder and failure estimates are unchanged. This proves the corollary. The common-parity assumption avoids conditioning the iid capacity marks on the total degree sum.
\end{proof}

\section{Connectivity for Hamiltonian tours}\label{sec:tsp}
Degree two is necessary for a tour but does not guarantee connectivity. We will build a union of paths and then join them in pairs. A useful feature of the construction is that the two endpoint clouds of the new paths retain iid marginal laws even though the correspondence between left and right endpoints may depend on all the geometry seen so far. We need this marginal statement, not independence of the paths themselves.

A $2$-factor need not be connected. In high dimension the local rule sees a tree, but this fact alone does not control the cost of patching an optimal cycle cover. We instead create a collection of bounded paths before attaching reserve points. Their endpoints can be connected in a hierarchy which preserves independent marginal distributions and never closes a cycle prematurely.

\begin{lemma}[Bounded local paths]\label{lem:paths}
At each fixed base intensity $b>0$, given $\eta,\tau>0$ there is a graph-local rule with output a disjoint union of paths of bounded vertex count, including singletons. Its limiting expected cost per base vertex is at most $b^{-r}(F_2(r)+\eta)$ and its limiting mean missing degree is less than $\tau$. Its start and end clouds, after orienting each path, are graph-local thinnings with equal count and positive limiting retention.
\end{lemma}
\begin{proof}
Take a low-deficit fixed-depth mutual degree-two rule at fixed cutoff as in Section~\ref{sec:completion}. Independently delete each selected edge with probability $\delta>0$. To realize independent edge-deletion marks using only iid vertex marks, give each vertex a continuous priority and an iid uniform sequence independent of the original rule. Order its cutoff neighbors by weight with a priority tie-break, and use the uniform at the lower-priority endpoint indexed by the rank of the other endpoint. Conditional on the original weighted graph, rule marks and priorities, distinct edges use distinct independent uniforms. The decisions remain graph-local, allowing the additional hop needed for neighbor ranks.

Delete all edges of every surviving component having more than $H$ vertices, and of every remaining cycle. These are bounded-hop tests: a connected component has more than $H$ vertices if and only if its radius-$H$ graph ball contains more than $H$ vertices. An extra adjacency query identifies cycles of size at most $H$. In a maximum-degree-two graph, belonging to a surviving component larger than $H$ implies that at least one of at most two simple original paths of length $\lfloor H/2\rfloor$ from that vertex is undeleted. This has conditional probability at most $2(1-\delta)^{\lfloor H/2\rfloor}$. A remaining short cycle requires a cycle in a fixed-hop original cutoff neighborhood, whose probability tends to zero by Lemma~\ref{lem:explore}. The extra expected degree deficit per base vertex is at most
\begin{equation}\label{eq:pathdef}
 2\delta+4(1-\delta)^{\lfloor H/2\rfloor}+o_d(1)
\end{equation}
after the volume limit. Choose the initial rule, then $\delta$ small and $H$ large, all before $d$ grows. The operations decrease cost. Orient each nonsingleton path from the endpoint with smaller fresh independent continuous priority. A singleton is both a start and an end. Both endpoint rules are graph-local, with auxiliary marks independent of appetites, and isolated roots of the original cutoff tree give positive retention. The same construction and estimates hold in the independent-edge limit, with $o_N(1)$ replacing $o_d(1)$.
\end{proof}

\begin{lemma}[Hierarchical independent bridges]\label{lem:bridges}
Conditional on an initial sigma-field $\mathcal F_0$, let there be $m\ge1$ disjoint nontrivial oriented paths whose endpoint sets are each marginally an unordered sample of $m$ iid points of law $\mu$. The count $m$ is $\mathcal F_0$-measurable. The pairing of endpoints through the paths may depend on both clouds; no joint independence is assumed. Suppose $m$ further iid points of law $\mu$ are available, independent of the initial configuration conditional on $\mathcal F_0$. With distinct vertex labels and a complete underlying graph, all paths and spare vertices can be joined into a simple cycle, by two ordinary assignments of size $s_j=\lfloor m/2^j\rfloor$ for every nonzero $s_j$, $j\ge1$, and $2\operatorname{popcount}(m)$ terminal edges. Here $\operatorname{popcount}(m)$ is the number of ones in the binary representation of $m$. Each assignment has the ordinary two-independent-sample cost law conditional on $\mathcal F_0$. A bounded number of extra spare vertices may be included at one terminal edge per vertex.
\end{lemma}
\begin{proof}
At a stage with $\ell$ active paths, independently uniformly permute the paths, put the last one aside if $\ell$ is odd, and split the remaining paths into two groups of size $s=\lfloor\ell/2\rfloor$. Use $s$ previously unused independent bridge points. Match the right endpoints of the first group to these bridges, and the bridges to the left endpoints of the second group. The two bijections merge the paired paths into $s$ longer disjoint oriented paths. The new left endpoint set is exactly the old left endpoints of group 1, and the new right endpoint set is exactly the old right endpoints of group 2. No cycle can arise at this step.

The invariant is marginal iid sampling conditional only on $\mathcal F_0$. Indeed, condition further on the entire current geometry and the path pairing, but not on the new permutation. For either endpoint cloud, the indices selected by its prescribed group form a uniformly chosen subset of size $s$. For every bounded symmetric test $f$, the marginal expectation of the subset is therefore
\[
 \E\left[\frac1{\binom\ell s}\sum_{I\subset\{1,\ldots,\ell\}:\,|I|=s} f(X_I)\,\middle|\,\mathcal F_0\right]
 =\int f\dd\mu^{\otimes s}.
\]
The equality uses the unordered iid law of the whole cloud, not independence of the path bijection. The bridge batch is independent of either subset because its indices and size are determined by $m$ and the stage, and its locations have not been used. Thus each assignment has the ordinary two-independent-sample cost law; the two assignment costs need not be independent of each other. The new outer endpoint clouds do not depend on the assignment bijections, so the marginal invariant holds at the next stage. Reveal only the current bridge batch, using measurable assignment choices and no future locations.

Iterate down to one active path. The identity
\[
 \sum_{j\ge1}\lfloor m/2^j\rfloor=m-\operatorname{popcount}(m)
\]
follows by summing $2^h-1$ over each nonzero binary digit $2^h$. At the end there are $\operatorname{popcount}(m)$ paths including those set aside at odd stages, and the same number of unused spare vertices. Regard the latter and any extra unused vertices as singleton paths; concatenate all components in any order respecting their orientations and close the cycle, with one terminal edge per component. At least one spare remains, and the nontrivial paths are disjoint, so the resulting cycle has at least three vertices and repeats neither a vertex nor an edge.
\end{proof}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \y in {1.8,.7}{
  \draw[inkblue,very thick,-{Latex[length=2mm]}] (0,\y)--(2.1,\y);\draw[inkblue,very thick,-{Latex[length=2mm]}] (6.1,\y)--(8.2,\y);
  \foreach \x in {0,2.1,6.1,8.2}{\fill[inkblue] (\x,\y) circle(2.3pt);}
  \fill[inkred] (4.1,\y) circle(3pt);\draw[inkred,thick,dashed,-{Latex[length=2mm]}] (2.1,\y)--(4.1,\y);\draw[inkred,thick,dashed,-{Latex[length=2mm]}] (4.1,\y)--(6.1,\y);}
 \node at (1.05,2.35){Group 1};\node at (4.1,2.35){Fresh bridges};\node at (7.15,2.35){Group 2};
 \node[align=center] at (0,-.02){Surviving\\left cloud};\node[align=center] at (8.2,-.02){Surviving\\right cloud};
 \draw[link] (4.1,.25)--(4.1,-.55);
 \draw[inkblue,very thick,-{Latex[length=2mm]}] (0,-1)--(3.2,-1);\draw[inkblue,very thick,-{Latex[length=2mm]}] (5,-1)--(8.2,-1);
 \foreach \x in {0,3.2,5,8.2}{\fill[inkblue] (\x,-1) circle(2.3pt);}
 \fill[inkred] (4.1,-1) circle(3pt);\draw[inkred,thick,dashed,-{Latex[length=2mm]}] (3.2,-1)--(4.1,-1);\draw[inkred,thick,dashed,-{Latex[length=2mm]}] (4.1,-1)--(5,-1);
 \node at (4.1,-1.45){Second round: two paths become one};
 \fill[inkred] (4.1,-2.05) circle(3pt);\draw[inkred,thick,dashed,-{Latex[length=2mm]}] (8.2,-1) to[out=-90,in=0] (4.1,-2.05);\draw[inkred,thick,dashed,-{Latex[length=2mm]}] (4.1,-2.05) to[out=180,in=-90] (0,-1);
 \node[below] at (4.1,-2.14){Terminal closure through last spare};
\end{tikzpicture}
\caption{A bridge hierarchy with four initial paths. Blue segments stand for entire old paths. Two independent-cloud assignments (dashed) merge paths in pairs, preserving the marginal laws of the outer endpoint sets. A final unused vertex closes the tour.}\label{fig:bridges}
\end{figure}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
 \node[flow,text width=2.7cm] (a) at (0,0){5 active paths\\5 spare vertices};\node[flow,text width=2.7cm] (b) at (4,0){2 active paths\\3 spare vertices};\node[flow,text width=2.7cm] (c) at (8,0){1 active path\\2 spare vertices};
 \draw[link] (a)--(b);\draw[link] (b)--(c);\node[font=\scriptsize] at (2,.85){2 bridges};\node[font=\scriptsize] at (6,.85){1 bridge};
 \node[flow,text width=2.6cm] (odd) at (2,-1.6){1 path set aside};\draw[link] (a.south)--++(0,-.45)-|(odd.north);
 \node[flow,text width=4.2cm] (fin) at (6,-1.6){2 paths + 2 singletons\\4 terminal edges};\draw[link] (odd)--(fin);\draw[link] (c.south)--++(0,-.45)-|(fin.north);
\end{tikzpicture}
\caption{Odd-stage accounting when $m=5$. The two nonzero binary digits correspond to two final paths and two unused spare vertices.}\label{fig:odd}
\end{figure}

\subsection{Reserve accounting for tours}\label{sec:tourproof}
Fix $0<r<1$, $\epsilon\in(0,1/2)$ and $b=1-\epsilon$. Use Lemma~\ref{lem:paths} with the limiting deficit so small that the path count per volume tends to $t<\epsilon/12$. The start and end intensities $t_d$ coincide since every path contributes one of each. The identity $n=M-|E|$ for a path forest on $M$ vertices gives $2n=\sum_v(2-\deg(v))$. Thus the path count intensity is half the mean missing degree per volume, and $t_d\to t>0$. The count variance is $O_d(N)$ by the local box argument of Section~\ref{sec:factorproof}.

Use the same Poisson base on $\Omega_N$ with $M\sim\Pois(bN)$ and the full sample of the first $N$ points. Let $n_N$ be the base path count, $R=N-M$, and let
\[
 \mathcal G=\{R\ge\epsilon N/2,\ n_N\le\lfloor R/3\rfloor\}.
\]
For large $d$ the count inequalities have strict slack, so $\PP(\mathcal G^c)=O_d(N^{-1})$. On failure use an arbitrary Hamiltonian cycle through the first $N$ points. Its expected normalized contribution is $O_{d,r}(N^{r-1})$. On success set $m=\lfloor R/3\rfloor$ and divide the reserve labels into disjoint clouds $A_1,A_2$ of size $m$ and a spare pool of size $m$, leaving at most two extra points. Condition on the marked base and count, denoting this information by $\mathcal F_0$. The reserve locations are independent uniforms under this conditioning; the event $\mathcal G$ depends only on $\mathcal F_0$.

Attach the first $n_N$ points of $A_1$ to the start cloud and the first $n_N$ of $A_2$ to the end cloud using two optimal assignments. Each base path becomes nontrivial with one endpoint in each group, even when it started as a singleton. Pair the unused $m-n_N$ vertices of $A_1$ with those of $A_2$ by an ordinary assignment, creating two-vertex paths. There are now exactly $m$ oriented paths, whose endpoint clouds are precisely $A_1,A_2$. They satisfy Lemma~\ref{lem:bridges} conditional on $\mathcal F_0$, regardless of the geometry-dependent path bijection. The spare pool has not been used.

Recall that $1-r>0$. The base cost after both limits is at most $b^{1-r}(F_2(r)+\eta)$. Conditional Xu and Theorem~\ref{thm:thin} give the inner limsup of the normalized total attachment cost at most $2t_d^{1-r}(\Cstar(r)+Ce^{-cd})$. The initial reserve-only assignment has cost at most $\bar C_d(r)(\epsilon/3)^{1-r}$ after the inner limit, by~\eqref{eq:group}. For the bridge hierarchy stage $j$ the conditional expectation per full vertex is
\[
 2(s_j/N)^{1-r}\,\omega_d^r s_j^r b_{s_j},\qquad s_j=\lfloor m/2^j\rfloor,
\]
with zero contribution when $s_j=0$. For fixed $j$, $s_j/N\to\epsilon/(3\cdot2^j)$ in probability. Its inner limsup is bounded by $2\bar C_d(r)(\epsilon/3)^{1-r} 2^{-j(1-r)}$. To sum all stages we must not assume a dimension-uniform bound on the entire binomial sequence. At fixed sufficiently large $d$, its finite bound $K_d(r)$ gives a tail bound $2K_d(r)\sum_{j>J}2^{-j(1-r)}$ valid before the sample-size limit. Take the inner limsup for finitely many stages and then $J\to\infty$, at this fixed $d$. The bridge contribution is thus bounded by
\begin{equation}\label{eq:bridgecost}
 \frac{2 \bar C_d(r)(\epsilon/3)^{1-r}}{2^{1-r}-1}.
\end{equation}
The final closure, including all unused reserve vertices, uses at most $2\operatorname{popcount}(m)+2=O(1+\log N)$ edges, costing $O_{d,r}(N^{r-1}(1+\log N))=o(1)$ per vertex. All constructed edges are actual edges of a simple Hamiltonian cycle, not metric shortcuts. Combining the estimates after $d\to\infty$ gives
\begin{align}\label{eq:tourbudget}
 \limsup_d B^+_{d,\mathrm{TSP}}(r)\le{}&b^{1-r}(F_2(r)+\eta)+2\Cstar(r)t^{1-r}\notag\\
 &+\Cstar(r)(\epsilon/3)^{1-r}\left(1+\frac{2}{2^{1-r}-1}\right).
\end{align}
Send $\epsilon,\eta\downarrow0$. The $2$-factor relaxation gives the lower bound. Since $T_{N,d}\ge Q_{N,d}$ samplewise, the two equality statements imply~\eqref{eq:gap}; Markov also gives vanishing normalized gap in the iterated probability sense.

\subsection{Independent-edge tours}
Use deterministic $M=\lfloor bN\rfloor$ and the fixed local path rule with weights normalized by $M$. Count variances are $O(N)$ by the edge and mark resampling proof for factors, with its fixed influence depth enlarged to include path truncation and orientation. Use the same reserve accounting. All attachment edges and initial reserve-only matching edges are outside the base array. At each bridge stage, edges from the new batch to the current endpoints have never been exposed. Conditional on the past, their arrays are independent uniform edge weights; the two endpoint groups are disjoint. Thus each assignment admits the greedy bound~\eqref{eq:greedy} with its own group size. Sum the geometric series and handle the failure and terminal costs by the bound $N^r$. The extra normalized cost is $O_r(\epsilon^{1-r})+o_N(1)$. Send $\epsilon,\eta\downarrow0$ and apply the diluted lower certificate. This proves the independent-edge part of Theorem~\ref{thm:factor}. The mean-field TSP and $2$-factor equality has classical antecedents in Frieze and W\"astlund~\cite{FriezeTSP,WastlundCOP}; our geometric conclusion uses a different, spatially valid bridge construction.

\section{Minimum spanning trees: controlling the component-count tail}\label{sec:mst}
For a spanning tree there is no need to construct an optimal local edge rule. The forest obtained by Kruskal's algorithm below a threshold has one tree in each connected component of the threshold graph. Counting components is therefore enough to recover the cost. The only difficulty in using the local tree limit is to control the integral over very large thresholds.

The spanning-tree problem does not need a cavity degree constraint. Its cost is determined by the component process of the short-edge graph, as in Avram--Bertsimas~\cite[Theorem 1 and proof]{AB}. The Poisson cluster-size limit of Penrose~\cite[Proposition 1(b), Corollary 1]{PenroseCP} gives the limiting component-count density at each fixed volume threshold. Moreover, Penrose's volume-scale MST theory~\cite[Theorem 2 and Lemmas 3--4]{PenroseMST} includes an exponential bound on the probability that a typical point has a finite threshold component, uniform in sufficiently large dimensions. In particular, if $g_d(u)$ denotes the mean reciprocal size of the Palm Poisson component (zero for infinite components), then $g_d(u)\le C e^{-cu}$ for large $u,d$ by his Lemma 3. Combined with the cluster-size limit this already yields convergence of the integrals $\int_0^\infty r u^{r-1}g_d(u)\dd u$ at every fixed $r>0$. The same exponential estimate and the edge-insertion argument in his equation (26) give uniform moments of the infinite-volume edge intensity. Our proof instead gives a direct finite-sample tail comparison based on the assignment estimates of this paper. Let $\kappa_N(u)$ be the number of components (including isolated vertices) of the graph of volume labels at most $u$. Kruskal's algorithm gives the deterministic identity
\begin{equation}\label{eq:kruskal}
 \frac{M^{\mathrm{MST}}_N(r)}N=\int_0^\infty r u^{r-1}\frac{\kappa_N(u)-1}{N}\dd u.
\end{equation}
Indeed its selected edges below each threshold form a maximal forest of the threshold graph, so exactly $\kappa_N(u)-1$ edges of the tree have label greater than $u$. The identity is valid for ties as well.

For any finite $u$, $\kappa_N(u)/N$ is the average over vertices of $1/|\mathrm{Cl}_u(v)|$, where $\mathrm{Cl}_u(v)$ is its component. This is uniformly approximated, with error at most $1/J$, by the local test that counts $1/|\mathrm{Cl}_u(v)|$ only if the component has at most $J$ vertices. Such a component and its size are determined by a $J$-hop exploration. Lemma~\ref{lem:explore}, then $J\to\infty$, gives convergence of its expectation after the two limits to
\[
 g(u)=\E\bigl[1/|\mathcal T_u|\bigr],
\]
where $\mathcal T_u$ is a Galton--Watson tree of Poisson$(u)$ offspring and the reciprocal is zero on infinite trees. This holds in the independent-edge limit as well. Since $0\le (\kappa_N(u)-1)/N\le1$, integration of the truncated interval $[0,L]$ is legitimate. In the geometric model one may apply the fixed-$d$ Poisson neighborhood limit of the truncated tests and then the outer limit, or use the upper and lower Fatou inequalities for bounded integrands. It remains to control the tail uniformly in the iterated sense. Merely knowing local convergence at each threshold would not be sufficient for this step.

\begin{lemma}[Balanced-color tail estimate]\label{lem:colors}
On any finite complete graph of even order $N=2n$, color exactly $n$ vertices red and $n$ blue uniformly at random, independently of the volume labels. For each coloring let $A_s$ be a bipartite optimal assignment with costs $u^s$, $s>0$. For every $L>0$ and $s>r>0$,
\begin{equation}\label{eq:tail}
 \int_L^\infty r u^{r-1}\frac{\kappa_N(u)-1}{N}\dd u
 \le 3 L^{r-s}\E_{\mathrm{color}}\left[\frac1N\sum_{e\in A_s}u_e^s\right].
\end{equation}
\end{lemma}
\begin{proof}
For each proper component $C$ of a threshold graph, let $I_C$ be its red count minus its blue count. An assignment has at least $|I_C|$ edges leaving $C$. Every edge leaving a threshold component has volume label greater than the threshold $u$. Summing over components counts each crossing edge twice. For an odd-size component $\E|I_C|\ge1$. For even size $2j$ with $1\le j\le n-1$, the red count $X$ is hypergeometric with parameters $(2n,n,2j)$, symmetric about $j$. Its ratio of probabilities satisfies
\[
 \frac{\PP(X=j+1)}{\PP(X=j)}
 =\frac{j}{j+1}\frac{n-j}{n-j+1}\ge\frac14.
\]
Consequently $\PP(X\ne j)\ge1/3$, so $\E|I_C|\ge2/3$. When there is just one component, $\kappa_N(u)-1=0$; otherwise all components are proper. Hence in all cases
\[
 \kappa_N(u)-1\le3\E_{\mathrm{color}}\#\{e\in A_s:u_e>u\}.
\]
Integrate over $u>L$ and use $(u_e^r-L^r)_+\le L^{r-s}u_e^s$. The same assignment $A_s$ can be used at every threshold; Tonelli proves~\eqref{eq:tail}.
\end{proof}
\begin{remark}[Comparison of edge measures]\label{rem:monotonecolor}
The proof in fact compares the numbers of tree and assignment edges above every threshold with the same factor three. Summing these tail inequalities over successive distinct labels gives, for any nonnegative nondecreasing function $f$ with $f(0)=0$,
\[
 \sum_{e\in\mathrm{MST}} f(u_e)\le 3\E_{\rm color}\sum_{e\in A_s}f(u_e).
\]
Indeed one writes $f$ on the finite set of labels as a sum of nonnegative increments times upper-level indicators. The comparison holds for any chosen perfect assignment for each coloring, not only an optimal one.
\end{remark}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[inkblue!70,rounded corners] (0,0) rectangle (2.7,2.5);\draw[inkblue!70,rounded corners] (4.2,0) rectangle (6.9,2.5);\draw[inkblue!70,rounded corners] (8.4,.4) rectangle (10.0,2.1);
 \foreach \x/\y in {.6/1.9,1.8/1.9,1.2/.65,4.8/1.9,9.2/1.35}{\fill[inkred] (\x,\y) circle(4pt);}
 \foreach \x/\y in {.6/.65,5.9/1.9,6.3/.65,5.4/.65,9.2/.8}{\fill[inkblue] (\x,\y) circle(4pt);}
 \draw[gray] (.6,1.9)--(1.8,1.9);
 \draw[gray] (.6,1.9)--(.6,.65)--(1.2,.65);\draw[gray] (4.8,1.9)--(5.9,1.9)--(6.3,.65)--(5.4,.65);\draw[gray] (9.2,1.35)--(9.2,.8);
 \draw[inkred,thick,dashed,->] (1.8,1.9) to[bend left=15] (5.9,1.9);\draw[inkred,thick,dashed,->] (1.2,.65) to[bend right=15] (6.3,.65);
 \node at (1.35,-.3){imbalance $+2$};\node at (5.55,-.3){imbalance $-2$};\node at (9.2,-.3){balanced};
\end{tikzpicture}
\caption{A color imbalance in a short-edge component forces assignment edges to leave it. The dashed links illustrate such forced crossings, not a complete perfect assignment.}\label{fig:colors}
\end{figure}

Apply Lemma~\ref{lem:colors} to the geometric sample. For each balanced coloring, the two clouds of size $N/2$ are independent uniform samples under the original sampling law. With the all-positive-ratio ordinary assignment bound~\eqref{eq:binom} at any fixed $s>r$, the limsup over $d$, after the sample-size limsup over even sizes, of the expectation of the right side of~\eqref{eq:tail} is at most
\[
 3\,2^{s-1}\Cstar(s)L^{r-s}.
\]
It tends to zero with $L\to\infty$ for every $r>0$. For odd sizes, a tree on the first $N-1$ vertices can be extended by attaching the last vertex to its nearest neighbor. The cost on the volume-$N$ torus of the former tree has the dilation factor $(N/(N-1))^r$ relative to the volume-$(N-1)$ torus. By~\eqref{eq:nearestmoment} the additional expected cost divided by $N$ vanishes at fixed $d$. Thus the same upper limit holds on odd sizes; the truncated component-count lower bound holds for every size.

In the independent-edge model a direct tail bound is available for all $r>0$. For $0<u\le N$, the threshold graph is $G(N,u/N)$. If disconnected, all components except possibly one have size at most $N/2$, and $(\kappa_N(u)-1)/N$ is at most the fraction of vertices belonging to these small components. For the root component to have size $j\le N/2$, its $j$-set must contain a spanning tree and have no edges to its complement. For $j\ge2$, a union bound and Cayley's formula give probability at most
\[
 \binom{N-1}{j-1} j^{j-2}(u/N)^{j-1}(1-u/N)^{j(N-j)}
 \le (e^2u)^{j-1}e^{-uj/2}.
\]
Here $j^{j-2}/(j-1)!\le e^{2(j-1)}$; the singleton probability is at most $e^{-u/2}$. For sufficiently large $u$ the sum over $j\le N/2$ is bounded by $2e^{-u/2}$ uniformly in $N$. Above $N$ the graph is complete. Integrating gives a tail tending to zero. This supplies a self-contained independent-edge comparison instead of importing an MST moment theorem.

It remains to evaluate the integral. The total progeny distribution of a Poisson$(u)$ Galton--Watson tree is
\[
 \PP(|\mathcal T_u|=j)=\frac{j^{j-1}}{j!}u^{j-1}e^{-ju},\qquad j\ge1.
\]
For completeness the generating function of finite total progeny solves $z=s\exp(u(z-1))$, by the offspring decomposition (the solution is the generating function vanishing at $s=0$). Lagrange inversion yields the displayed coefficients, also when the tree has positive probability of being infinite. Hence Tonelli gives
\begin{align*}
 \int_0^\infty r u^{r-1}g(u)\dd u
 &=r\sum_{j\ge1}\frac{j^{j-2}}{j!}\int_0^\infty u^{j+r-2}e^{-ju}\dd u\\
 &=r\sum_{j\ge1}\frac{\Gamma(j+r-1)}{j!\,j^{r+1}}.
\end{align*}
The summands are $O_r(j^{-3})$ by the fixed-shift Gamma ratio; for $r=1$ they equal $j^{-3}$. This proves Theorem~\ref{thm:mst}. The independent-edge series belongs to the classical component-count approach of~\cite{AB,PenroseCP}; at $r=1$ it recovers Frieze's constant~\cite{FriezeMST}. Our tail argument gives the geometric finite-sample comparison using ordinary assignment alone.

\section{The regime of small ratios}\label{sec:smallratio}
The fixed-ratio comparison does not, by itself, describe ordinary Euclidean length (where $r=1/d$). For exact degrees there is a useful way to obtain the first correction without any estimate on the rate of convergence of the local rules. The lower bound is an optimization problem with logarithmic edge costs. The upper bound follows from interpolation with a fixed positive ratio. In the spanning-tree problem, the entire component-count integral can instead be controlled quantitatively.

\subsection{The logarithmic degree problem}
Logarithmic rescaling at large dimension already appears in the random-link analyses~\cite{BM,HBM,Cerf}. We use it here to build a signed finite-graph certificate, rather than to expand the solution of the power-cost recursion.
Throughout this section $k$ is fixed. Let $A>0$, set the volume cutoff to $e^{2A}$ and use the exact-degree diluted objective with weights $\log u$ and penalty $A$ per missing incidence. Edges above the cutoff can be removed without increasing this objective. The directed tree message is
\begin{equation}\label{eq:logrde}
 Z=\min\{A,\ord_k(\log U_i-Z_i:i\ge1)\}.
\end{equation}
Unlike the power-cost message, $Z$ is not bounded below. However, the change of variable $Y=e^Z$ makes the update particularly simple. If the incoming messages have mean $m=\E Y$, their reduced volume labels $U_i/Y_i$ form a Poisson process of rate $m$, with zero marks omitted. For $G\sim\operatorname{Gamma}(k,1)$, the updated law is
\[
 Y'=\min(e^A,G/m),\qquad T_A(m)=\E\min(e^A,G/m),\quad T_A(0)=e^A.
\]
All incoming $Z$ are at most $A$, so labels $U>e^{2A}$ cannot affect the capped order statistic. On the finite-degree cutoff tree, iterate the extremal boundary values $Y=0,e^A$ as in Proposition~\ref{prop:unique}.

The nested bounds converge, and their limiting means $m_-,m_+$ obey the crossed update equations (continuity of the finite-list order statistic in $Y$ gives the corresponding tree equations). Both means are at least $T_A(e^A)>0$. Multiplying the crossed equations by their denominators gives
\[
 m_-m_+=\E\min(e^A m_+,G)=\E\min(e^A m_-,G).
\]
Since $x\mapsto\E\min(e^A x,G)$ is strictly increasing for finite $x\ge0$, the means agree. Ordered limiting variables of the same mean agree almost surely. This proves uniqueness of the capped logarithmic messages, and convergence from the finite boundary $Z=A$; the argument applies to all directed cutoff-tree messages by edge-Palm insertion.

For arbitrary finite graphs use the finite-depth log messages $m^h_{v\to i}$ on cutoff edges and the certificate
\begin{equation}\label{eq:logcert}
 \ell_v^h=\min_{J\subseteq N_{\rm cut}(v),\ |J|\le k}
 \left\{\sum_{i\in J}(\log u_{vi}-m^h_{i\to v}+m^h_{v\to i})+2A(k-|J|)\right\}.
\end{equation}
The algebra of Proposition~\ref{prop:certificate} does not require the weights to be nonnegative. Put $W_v=(-\log u_{\min}(v))_+$, where $u_{\min}$ is the smallest incident label in the full graph. The outgoing message at every depth is at least $\min(A,\log u_{\min}(v)-A)$ and the incoming messages are at most $A$. Thus every transformed cutoff score is at least $-2A-2W_v$, and
\[
 -k(2A+2W_v)\le\ell_v^h\le2Ak.
\]
In the binomial geometric model $\PP(W_v>t)\le e^{-t}$ by the union bound: a quotient ball of volume coordinate $e^{-t}$ has volume at most $e^{-t}$. The same bound holds in the independent-edge model and under Poisson Palm conditioning. Hence the certificates are uniformly integrable. At fixed $A,h$, the local tree coupling and the binomial local limit transfer their expected values. In the tree limit $h\to\infty$ the pointwise ordering of reduced scores in Lemma~\ref{lem:scores} applies unchanged: its exact-degree argument uses only the monotone upper clipping and does not require a finite lower endpoint. The symmetric selection is $\log U<Z_{v\to i}+Z_{i\to v}$. Outgoing messages on selected edges have integrable sum by the root bound and degree at most $k$, and the incoming sum is integrable by edge-Palm reversal. Therefore the expected root certificate equals twice the canonical diluted log value, which we denote by $D_A^{\log}$.

The finite-depth mutual rule also approximates the canonical expected edge log cost and mean deficit. Indeed it selects at most $k$ edges at each vertex, each log lying between $-W_v$ and $2A$, so the same uniform-integrability argument applies.

At the fixed point, $m_A^2=\E\min(e^A m_A,G)$ implies $m_A\le\sqrt{k}$ and $m_A\ge\E\min(e^A,G/\sqrt{k})\to\sqrt{k}$. The expected missing degree is $\E(k-P_A)_+$ with $P_A\sim\Pois(e^A m_A)$, so its penalty tends to zero as $A\to\infty$. The edge log energy per vertex is, by Poisson insertion with independent messages $Y,Y'$,
\[
 \frac12\E\int_0^{YY'}\log u\,\dd u
 =m_A\E(Y\log Y)-\frac12m_A^2.
\]
Since $Y=\min(e^A,G/m_A)$ in law and $m_A\to\sqrt{k}$, dominated convergence applies to $Y\log Y$ (its negative part is bounded and its positive part is controlled by an integrable Gamma log moment). Writing $\psi=\Gamma'/\Gamma$, we obtain
\begin{equation}\label{eq:logconstant}
 D_A^{\log}\longrightarrow L_k:=\frac{k}{2}\bigl(2\psi(k+1)-1-\log k\bigr).
\end{equation}

\subsection{First-order geometric expansions}
\begin{theorem}[First-order comparison for degrees and tours]\label{thm:firstorder}
On Euclidean flat tori, for every positive sequence $r_d\to0$, the exact-degree and minimum-degree optima satisfy
\begin{align*}
 B_{d,k\text{-factor}}^\pm(r_d)&=k/2+r_d L_k+o(r_d),\\
 B_{d,\deg\ge k}^\pm(r_d)&=k/2+r_d L_k+o(r_d).
\end{align*}
The same assertion holds for tours with $k=2$. In particular the normalized expected tour--cycle-cover gap is $o(r_d)$ in the iterated sample-size limsup. The lower estimates for exact factors, covers and tours hold also for arbitrary norm sequences. The upper estimates stated here are Euclidean.
\end{theorem}
\begin{proof}
\emph{Exact-degree lower bound.} Every exact factor has $kN/2$ edges. In its log objective delete edges above cutoff and pay the missing-incidence penalty; this can only decrease the log cost. Since $u^r\ge1+r\log u$, cancellation in~\eqref{eq:logcert} gives, for every $r>0$,
\[
 M_{N,d}^{k\text{-factor}}(r)\ge kN/2+(r/2)\sum_v\ell_v^h.
\]
Divide by $Nr$ after subtracting the baseline. Take the sample-size limit inferior, then $d\to\infty$, then $h\to\infty$ and finally $A\to\infty$. This proves the divided lower bound $L_k$ by~\eqref{eq:logconstant}. The certificate was independent of $r$; no local-coupling error is divided by $r_d$. The tour lower bound uses the same argument at $k=2$.

\emph{Derivative of the independent-edge value.} We claim $F_k(s)=k/2+s L_k+o(s)$ as $s\downarrow0$. The preceding lower certificate in the independent model gives one inequality. For the other, fix $\epsilon\in(0,1/2)$ and $b=1-\epsilon$, and use the first $M=\lfloor bN\rfloor$ vertices as base, with labels normalized by $M$. Choose a large fixed log cap and depth so that the local partial rule has expected log edge cost at most $L_k+\eta$ per base vertex and expected missing degree less than $\epsilon/(4b)$. This is possible by~\eqref{eq:logconstant} and the vanishing canonical deficit. The base is completed by the layered reserve construction in Section~\ref{sec:layers}. The graph-local rule has the same count-variance estimate as in the independent-edge proof of Theorem~\ref{thm:factor}. The number of group-pair assignments is bounded in $k$, and the failure probability is $O(N^{-1})$.

Charge each retained or added edge its excess $(u^s-1)/s$, since the exact completion has $kN/2$ edges identically. On the base, the positive excess is bounded at the fixed log cutoff, uniformly for small $s$, and its negative part is bounded by $(-\log u)_+$. Dominated convergence first as $N\to\infty$ and then as $s\downarrow0$ gives a base excess upper bound $b(L_k+\eta)-b e_b\log b$, where $e_b\in[0,k/2]$ is the limiting selected edge count per base vertex. The term $-\log b$ arises from rescaling the volume labels.

For a reserve assignment of $fN$ pairs, use the greedy rule at a fixed $\sigma\in(0,1)$. Equation~\eqref{eq:greedy} gives average $\sigma$-cost at most $C_\sigma f^{-\sigma}$, conditional on the base, with $C_\sigma\ge1$. Jensen on the chosen edges and the randomness bounds the expected excess per full vertex by
\begin{equation}\label{eq:excess-reserve}
 f\frac{(C_\sigma f^{-\sigma})^{s/\sigma}-1}{s}
 \le C_\sigma' f^{1-\sigma/2}(1+|\log f|),\qquad 0<s\le\sigma/2.
\end{equation}
Indeed set $x=\log C_\sigma/\sigma-\log f\ge0$ and use $(e^{sx}-1)/s\le xe^{sx}$. The bound is continuous at $f=0$ with value zero. All reserve group sizes have fractions at most $\epsilon+o_N(1)$, and there are only boundedly many groups. Failure and bounded remainder terms vanish at each fixed $s<1$ in the inner limit: the maximum positive excess per edge is $O_s(N^s)$ and the negative excess is bounded by $1/s$. Thus all reserve excess is at most $O_{k,\sigma}(\epsilon^{1-\sigma/2}(1+|\log\epsilon|))$ after that limit. The construction is an exact competitor, and the independent-edge identification in Theorem~\ref{thm:factor} applies for each $s$. Send $s\downarrow0$ first with all local rule parameters fixed, then $\epsilon,\eta\downarrow0$. This proves the claimed derivative.

\emph{Geometric upper bound.} For $0<r<s$ use a minimizing exact factor at exponent $s$ as competitor at $r$. Jensen on the probability measure obtained by choosing a uniform edge of that optimizer and averaging over the sample gives
\[
 B_{d,k\text{-factor}}^+(r)\le \frac{k}{2}\left(\frac{2B_{d,k\text{-factor}}^+(s)}{k}\right)^{r/s}.
\]
For any fixed $s\in(0,1)$ the bases inside the power converge to $2F_k(s)/k>0$ by Theorem~\ref{thm:factor}. Taylor expansion of the exponential in $r_d/s$ therefore gives a divided limsup at most $(k/2s)\log(2F_k(s)/k)$. Send $s\downarrow0$ using the independent-edge derivative just proved. The same Jensen argument uses the tour optimizer at $s$ with exactly $N$ edges and limiting cost $F_2(s)$. The expected gap follows by subtracting the upper and lower bounds at the same $N,d,r_d$ and then using their sample-size accumulation values.

\emph{Covers.} Use the log messages above on cutoff edges and zero messages on other edges. Transform each incident power cost into $u^r+r(m_{v\to i}^h-m_{i\to v}^h)$; the corrections cancel on every undirected edge. At a root choose any $k$ of the cover's incident edges. Their transformed sum is at least $k+r\ell_v^h$, since noncutoff edges cost at least $1+2Ar$ and substitute for the missing-incidence penalty. Any further edges lower this bound by at most their negative transformed parts. These can occur only on the cutoff graph. Each is bounded in magnitude by $rV_v\ind_{\{V_v>1/r\}}$, where $V_v=2A+2W_v$. With $\deg_{\rm cut}(v)$ the cutoff degree, the expected error divided by $r$ is bounded by $\E[\deg_{\rm cut}(v) V_v\ind_{\{V_v>1/r\}}]$. At fixed $A$, $\deg_{\rm cut}(v)$ has uniformly bounded second moment and $W_v$ has the exponential tail above, so Cauchy--Schwarz makes this bound tend to zero uniformly in $N,d$. The same log-certificate limit proves the lower estimate. For the upper estimate use an exact $k$-factor whenever parity permits. If $kN$ is odd, use an exact factor on the first $N-1$ vertices and attach the last vertex by $k$ nearest edges. At fixed $d,r<1$ the cost per vertex of these added edges vanishes by the diameter bound $O_d(N^{r-1})$; the dilation of the first $N-1$ vertices contributes the factor $(N/(N-1))^r\to1$. The upper exact-degree bound therefore applies to covers. This proves the theorem.
\end{proof}
For perfect matching the coefficient per matched pair is $1-2\gammaEuler$, and for tours the coefficient per vertex is $2-2\gammaEuler-\log2$, with $\gammaEuler$ Euler's constant.

\subsection{A quantitative spanning-tree expansion}
Write $g_d(u)=\E[1/|\mathrm{Cl}_u(0)|]$ for the unit-intensity Poisson Palm component reciprocal at volume threshold $u$ (zero on infinite components), and $g(u)=\E[1/|\mathcal T_u|]$ for the corresponding Poisson$(u)$ branching tree. Put $\chi=\sqrt3/2$. The next observation strengthens the fixed-depth coupling of Lemma~\ref{lem:explore} without exploring a growing number of full generations.
\begin{lemma}[Stopped component exploration]\label{lem:stopped}
For any centrally symmetric norm ball of volume $u>0$ and integer $K\ge1$,
\[
 |g_d(u)-g(u)|\le 2/K+C K^2(1+u)^2\chi^d.
\]
In addition, for $0<u\le1/4$, $|g_d(u)-g(u)|\le C u^2\chi^d$. The constants are numerical.
\end{lemma}
\begin{proof}
Explore the ideal branching tree breadth first, stopping on extinction or the discovery of more than $K$ vertices. Query at most $K$ centers, include their complete offspring lists, and use an order depending on abstract indices, not positions. Their combined size is dominated by $1+K+\sum_{j=1}^K P_j$ for independent $P_j\sim\Pois(u)$ (preassign all lists). Conditional on the counts and the ideal stopping index, every unwanted adjacency uses an abstract path of at least two independent uniform ball increments. A suppressed fresh birth in an already exposed ball is witnessed by the same kind of pair. Each probability is at most $\chi^d$ by sharp Young and convolution contraction as in Lemma~\ref{lem:explore}. The actual process is revealed in fresh regions until the first mismatch, then continued with its proper conditional law. The ideal union bound and the second moment of the displayed size bound give a failure probability at most $C K^2(1+u)^2\chi^d$. Return reciprocal size if the component has at most $K$ vertices, and zero otherwise. The two truncated tests agree on success and each differs from the original by at most $1/K$.

For $u\le1/4$ explore the entire ideal tree, finite almost surely. If its total size is one or two the coupling succeeds: there are no fresh extra births or non-parent adjacencies. Otherwise the conditional union bound is at most $C|\mathcal T_u|^2\chi^d$. The total progeny formula in Section~\ref{sec:mst} and $j!\ge(j/e)^j$ imply $\E[|\mathcal T_u|^2\ind_{\{|\mathcal T_u|\ge3\}}]\le C u^2$ on this range, by summing a geometric majorant (use $eu\le e/4<1$). This proves the second estimate.
\end{proof}
\begin{theorem}[Quantitative spanning-tree comparison]\label{thm:mstquant}
For arbitrary norm sequences on flat tori, and any fixed ${\bar r}\in(0,1)$, the fixed-dimensional sample-size expectation limit $\mathcal K_d(r)$ of the normalized MST cost exists for $0<r\le {\bar r}$ and
\begin{equation}\label{eq:mstquant}
 \sup_{0<r\le {\bar r}}\frac{|\mathcal K_d(r)-\mathcal K(r)|}{r}\le C_{\bar r} e^{-c_{\bar r} d},\qquad
 \mathcal K(r)=r\sum_{j\ge1}\frac{\Gamma(j+r-1)}{j!\,j^{r+1}}.
\end{equation}
On Euclidean tori the same assertion holds for every finite ${\bar r}>0$ and sufficiently large $d$. Near zero the function $\mathcal K$ is analytic, with $\mathcal K(0)=1$ and $\mathcal K'(0)=2-\zeta(2)-\gammaEuler$. For any fixed $p>0$ and integer $J\ge0$, the MST has the geometric expansion
\[
 B_{d,\mathrm{MST}}^\pm(p/d)=\sum_{j=0}^J h_j(p/d)^j+O_{J,p}(d^{-J-1}),\qquad h_j=[z^j]\mathcal K(z).
\]
For arbitrary $r_d\to0$ the remainder relative to the same polynomial is $O_J(r_d^{J+1})+O(r_d e^{-cd})$.
\end{theorem}
\begin{proof}
At each fixed $d,u$, the finite-binomial component reciprocal converges in expectation to $g_d(u)$ by truncation at $K$ and the ordinary Poisson limit, then $K\to\infty$. For an arbitrary norm, the quotient-ball volume at threshold $u$ is at least $c_d u$ up to the largest label $C_d N$: the assertion is exact in the nonwrapping range and follows elsewhere by monotonicity and scaling. The conditional binomial root degree is $\mathrm{Bin}(N-1,v_N(u)/N)$ for the actual ball volume $v_N(u)$, so its reciprocal-one-plus expectation is $(1-(1-v_N(u)/N)^N)/v_N(u)\le C_d/u$. The component reciprocal is at most that quantity in expectation. Beyond the largest label the Kruskal integrand vanishes. Hence dominated convergence in~\eqref{eq:kruskal} for fixed $0<r<1$ gives $\mathcal K_d(r)=r\int_0^\infty u^{r-1}g_d(u)\dd u$. The infinite-volume degree bound yields $g_d(u)\le(1-e^{-u})/u$ uniformly over norms, as does the analogous branching-process degree bound for $g$.

For Euclidean tori and finite ${\bar r}>0$, choose fixed $s>{\bar r}$. The pointwise estimate in the proof of Lemma~\ref{lem:colors} and~\eqref{eq:binom} give $g_d(u)\le C_s u^{-s}$ for sufficiently large $d$, by first passing to the even-sample inner limit. The same bound with a fixed-$d$ constant for all sufficiently large even $N$ supplies dominated convergence of the Kruskal integral. The lower bound for odd sizes follows from compact-interval convergence; the upper bound follows by the nearest-neighbor attachment and dilation argument in Section~\ref{sec:mst}. Thus $\mathcal K_d(r)$ exists with the same integral for $0<r\le {\bar r}$ at these dimensions. In the branching model the extinction probability is at most $e^{-u/2}$ for $u\ge2$: this is a supersolution of $x=e^{-u(1-x)}$, and the extinction probability is its smallest fixed point. Thus $g$ has all polynomial tail moments.

In either setting choose $s>{\bar r}$ for the tail (take $s=1$ in the norm case). Set $K=\lceil e^{\eta d}\rceil$, $L=e^{\kappa d}$, with positive $\eta,\kappa$ satisfying $\eta>{\bar r}\kappa$ and $2\eta+(2+{\bar r})\kappa<\log(1/\chi)$. On $(0,1/4)$ the second estimate of Lemma~\ref{lem:stopped} contributes $O(r\chi^d)$ to the integrated difference. On $[1/4,L]$ its first estimate contributes at most
\[
 C_{\bar r} r\log(4L)L^{\bar r}\left[2/K+C K^2(1+L)^2\chi^d\right],
\]
and on $(L,\infty)$ the tail contributes at most $C_s r L^{r-s}/(s-r)$. The strict parameter margins give~\eqref{eq:mstquant}. The branching formula for $\mathcal K$ is the one evaluated in Section~\ref{sec:mst}.

The first summand of that formula equals $\Gamma(1+z)$. The remaining summands are analytic near zero and uniformly $O(j^{-3})$ on each sufficiently small closed complex disk by the uniform Gamma ratio. Thus $\mathcal K$ is analytic there, and termwise differentiation gives
\[
 \mathcal K'(0)=-\gammaEuler+\sum_{j\ge2}\frac{1}{j^2(j-1)}=2-\zeta(2)-\gammaEuler.
\]
Taylor's formula and~\eqref{eq:mstquant} give the expansions. For fixed $p>0$ the exponential comparison is negligible at every power of $1/d$.
\end{proof}
\begin{remark}[Analytic comparison in finite dimension]
In the norm case, define for $-1<\Re z<1$
\[
 \mathcal K_d(z)=1+z\int_0^\infty u^{z-1}\bigl(g_d(u)-\ind_{\{u\le1\}}\bigr)\dd u,
\]
and similarly $\mathcal K(z)$ with $g$. Near zero $|g_d(u)-1|\le u$ by the root void probability, and at infinity $g_d(u)\le1/u$. These estimates imply holomorphy by dominated differentiation on compact subsets. Applying Lemma~\ref{lem:stopped} and the same three-interval integration to the difference gives $|\mathcal K_d(z)-\mathcal K(z)|\le C_{\bar r} |z|e^{-c_{\bar r}d}$ for $|z|\le {\bar r}<1$. Cauchy's formula thus gives exponential convergence of the Taylor coefficients of the actual fixed-dimensional MST curve at each fixed order. The coefficient bounds are uniform on a fixed disk. This strengthens the ordinary-length expansion without requiring a lower bound on $r_d$; using the actual dimension-dependent coefficients yields a uniform Taylor remainder. The component law and the qualitative all-moment theory are classical (Penrose~\cite{PenroseCP,PenroseMST}); we use a quantitative stopped exploration and a finite-graph tail estimate instead.
\end{remark}

\subsection{All finite orders of the mean-field degree curves}
The formal matching expansion of~\cite{BM,HBM} gives $a_{1,1}$ and $a_{2,1}$ in the theorem below, and the tour calculation of~\cite{Cerf} gives $a_{1,2}$. The purpose of the analytic argument is to justify finite-order expansions with controlled remainders for the entire homogeneous degree family, and to compare the exact and cover laws uniformly at the cap.
\begin{theorem}[Uniform clipping and mean-field expansions]\label{thm:mfexp}
For each fixed $k\ge1$ there are $r_0,c,C>0$ and $L_0<\infty$ such that, for $0<r\le r_0$, $L\ge L_0$, $\lambda=L^r$, the two capped values satisfy
\begin{align*}
 |D_{\lambda,k}^{(-\lambda/2)}(r)-F_k(r)|+|D_{\lambda,k}^{(0)}(r)-G_k(r)|&\le Ce^{-c\sqrt L},\\
 0\le F_k(r)-G_k(r)&\le Ce^{-c/r}.
\end{align*}
Their common finite-order Taylor expansion is, for each fixed $J$,
\[
 F_k(r),\ G_k(r)\quad\text{each equal}\quad\frac{k}{2}\sum_{j=0}^J a_{j,k}r^j+O_{J,k}(r^{J+1}),
\]
where $a_{0,k}=1$, $a_{1,k}=2\psi(k+1)-1-\log k$, and
\[
 a_{2,k}=\frac{a_{1,k}^2+1}{2}+\psi_1(k+1).
\]
Here $\psi,\psi_1$ are the digamma and trigamma functions. The remaining coefficients are computed recursively by Gamma derivatives. For the capped capacity-one law the dummy probability is at most $Ce^{-c\sqrt L}$ uniformly on this interval. These are asymptotic expansions of the \emph{mean-field} values.
\end{theorem}
Appendix~\ref{app:clip} proves the theorem, including the signed-measure regularity, the output-clipping comparison and the coefficient calculation.

The following auxiliary consequence is included to make the comparison with the two-cloud setting explicit. The leading and fixed-ratio statements already belong to~\cite{BipartiteCompanion}; here the growing-order assignment comparison and the mean-field expansion give a uniform estimate on bounded ratio intervals.
\begin{corollary}[Auxiliary bipartite fixed-power comparison]\label{cor:uniformbip}
Let $C_{d,\mathrm{bip}}^\pm(r)$ be the per-pair expected accumulation values for two independent samples of size $N$ each, on the Euclidean torus of volume $N$. For any fixed $p_0>0$ and $\bar r>0$, for all sufficiently large $d$ and uniformly for $p_0\le p\le\bar r d$ and $r=p/d$,
\[
 0\le C_{d,\mathrm{bip}}^\pm(r)-C_*(r)\le Ce^{-cd}.
\]
In particular for each fixed $p>0$, these values have the all-finite-orders expansion $\sum_{j=0}^J a_{j,1}(p/d)^j+O_{J,p}(d^{-J-1})$.
\end{corollary}
\begin{proof}
For the upper bound use the trivial thinning in Theorem~\ref{thm:uniformthin} and the monotone Poisson-to-binomial transfer of Section~\ref{sec:assign}. For the lower bound apply conditional Xu directly to the binomial target sample with independent exponential appetites. At fixed $d,r,\lambda$ use capped prices $h_\lambda(E_i)$ from Section~\ref{sec:prices}. The feasible source potential is $\phi(x)=\min(\lambda/2,\min_i(c(x,Y_i)-h_\lambda(E_i)))$. Weak duality gives expected cost per pair at least $\E[\theta\phi(0)]+\E[E_1h_\lambda(E_1)]$. Replacing $\theta$ by one incurs error at most $\lambda/(2\sqrt N)$. The binomial cutoff neighborhood at the probe converges at fixed $d,\lambda$ to the ordinary unit Poisson process with exactly rate-one radial labels. Thus the inner liminf is at least the capped trial value $2D_{\lambda,1}^{(-\lambda/2)}(r)$, by~\eqref{eq:trial}. Sending $\lambda\to\infty$ at fixed $d$ gives the exact lower bound $C_*(r)$. Theorem~\ref{thm:mfexp} gives the expansion.
\end{proof}

For orientation, Table~\ref{tab:scope} distinguishes the geometric results from the all-finite-orders mean-field expansion above. The latter also gives the independent-edge tour expansion near zero, since its limiting value is $F_2$. For the MST at arbitrary vanishing ratios the error relative to the limiting Taylor coefficients includes $O(r_de^{-cd})$ as in Theorem~\ref{thm:mstquant}.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small]
 \node[flow,text width=5.1cm] (a) at (0,0) {Logarithmic certificate\\$u^r\ge 1+r\log u$};
 \node[flow,text width=5.1cm] (b) at (6.2,0) {Stopped component exploration\\ $|g_d-g|\le 2/K+CK^2(1+u)^2\chi^d$};
 \node[flow,text width=5.1cm] (c) at (0,-1.8) {Fixed positive exponent\\Power-mean interpolation};
 \node[flow,text width=5.1cm] (e) at (6.2,-1.8) {Mellin integral\\Uniform complex comparison};
 \node[flow,text width=5.1cm] (f) at (0,-3.6) {First-order geometry\\Factors, covers, tours};
 \node[flow,text width=5.1cm] (g) at (6.2,-3.6) {All finite orders at fixed power\\Spanning trees};
 \draw[link] (a)--(c);\draw[link] (c)--(f);\draw[link] (b)--(e);\draw[link] (e)--(g);
\end{tikzpicture}
\caption{The two geometric expansion mechanisms. The left route divides out $r$ before taking the dimension limit and needs no quantitative rate of local optimization. The right route controls an integral of component counts and gives a uniform analytic estimate.}\label{fig:expansionroutes}
\end{figure}

\section{Averaged logarithmic fields and the second geometric coefficient}\label{sec:quadratic}
We prove Theorem~\ref{thm:quadratic}. An important feature of the argument is that it uses only the logarithmic problem at $r=0$, not a quantitative solution of the power-cost recursion at $r>0$.

At quadratic accuracy a first-order error of size $o(r)$ is needed in the logarithmic objective. The estimates available for the ordinary finite-depth iteration do not give this accuracy at the exploration depth used here. But the accuracy of an individual message is not the same as the consistency of the decisions obtained from a field of messages. We will average consecutive stationary log-message iterates \emph{before} selecting edges. Convergence of belief propagation and bivariate uniqueness are classical themes~\cite{SalezShah,BandyopadhyayLogistic,AldousBandyopadhyay}; local stability of weighted matching is studied also in~\cite{Cao}. The estimate we need is of a different type: it bounds the error of the excluded-recipient update applied to a window average, not just the error of the last iterate as a predictor.

Here is the deterministic idea. For a list of reduced scores $s=(s_i)_i$, let $S_l(s)$ be the sum of its $l$ smallest entries. Since $S_l$ is a minimum of linear sums, it is concave. The difference between $S_l$ evaluated at averaged scores and the average of $S_l$ at the original scores is nonnegative. It is at most the regret incurred by using the minimizing indices of one reference list instead of optimizing separately in each list. The comparison also holds with one recipient excluded, using the first $l+1$ indices of the reference list. The $k$th score is $S_k-S_{k-1}$, so the estimate controls the message update even though the $k$th score itself is not concave. Finally a shift of the averaging window by one step cancels all but its two boundary terms. Figure~\ref{fig:avgwindows} illustrates this cancellation. Lemma~\ref{lem:hingedecay} bounds the regret, and Lemma~\ref{lem:avgconsistency} combines the two effects.

The rest of the proof has two parts. For the upper bound we retain mutual choices, complete the few missing incidences, and charge only the excess over the exact baseline $k/2$. For the lower bound we use the same directed field in the cancellation certificate. Compactness and essential uniqueness of the logarithmic optimum then identify the selected-edge law; bounded quadratic tests suffice to recover its second moment. In both directions the two coefficients are read off from the logarithmic edge law~\eqref{eq:logedgelaw}, rather than by differentiating an optimal power-cost graph. The equality with the mean-field coefficients of Theorem~\ref{thm:mfexp} is a separate calculation. Beyond second order, the response of the optimizer to the power perturbation also matters.

\subsection{Two-copy logarithmic messages}\label{sec:twocopy}
Write $m=\sqrt{k}$. On the rate-one PWIT the uncapped logarithmic recursion in exponential coordinates is
\begin{equation}\label{eq:logstationary}
 Y=\ord_k(U_i/Y_i:i\ge1),\qquad Y\sim\operatorname{Gamma}(k,\text{rate }m).
\end{equation}
Indeed the marked ratio points form a Poisson race of rate $\E Y=m$. Initialize every vertex with one independent stationary Gamma mark, used for all its depth-zero outgoing messages, and update by recipient deletion. Write $Y^j$ for the message at iteration $j$. For any two different depths $j,j+l$ with $l>0$, their joint law on an unplanted rooted half-tree is the $j$-step shared-tree recursion from independent stationary boundary draws. At depth $j$, the initialization mark is independent of every positive-depth update, which uses only strict descendants; these pairs are independent across boundary vertices. Thus the two-copy law is exchangeable, and its marginals are stationary. Denote it by $(Y,Y')$ and define $e_j(x)=\E(Y-xY')_+$ for $x\ge1$.

The quantity $e_j(x)$ measures the discrepancy between two positive messages at comparable scales. Its usefulness is that the next pair of order statistics can be studied through the common and private points of two Poisson races. The picture in Figure~\ref{fig:twocounts} records exactly the three independent counts entering the calculation.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
 \fill[inkblue!9] (-1.5,0) ellipse (2.5 and 1.13);
 \fill[inkred!9] (1.5,0) ellipse (2.5 and 1.13);
 \begin{scope}
 \clip (-1.5,0) ellipse (2.5 and 1.13);
 \fill[black!14] (1.5,0) ellipse (2.5 and 1.13);
 \end{scope}
 \draw[inkblue,thick] (-1.5,0) ellipse (2.5 and 1.13);
 \draw[inkred,thick,dashed] (1.5,0) ellipse (2.5 and 1.13);
 \node[align=center] at (-2.55,0) {$A_0$\\$(x-1+\epsilon)\tau$};
 \node[align=center] at (0,0) {$C$\\$(1-\epsilon)\tau$};
 \node[align=center] at (2.55,0) {$B_0$\\$\epsilon\tau$};
 \node[inkblue,anchor=south] at (-2.4,1.21) {$A:\ U_i/Y_i\le t$};
 \node[inkred,anchor=south] at (2.4,1.21) {$B:\ U_i/Y'_i\le t/x$};
 \node[anchor=north,font=\footnotesize] at (0,-1.32) {$A=C+A_0,\quad B=C+B_0$};
\end{tikzpicture}
\caption{Two threshold tests of the same marked Poisson process. The regions refer to conditions on the full marks and volume labels, not to spatial balls. The three disjoint regions give independent Poisson counts, with means shown for $\epsilon=e_j(x)/m$ and $\tau=mt/x$. Varying the overlap at fixed marginals leads to~\eqref{eq:overlapderivative}.}\label{fig:twocounts}
\end{figure}
\begin{lemma}[Hinge decay and ranking regret]\label{lem:hingedecay}
For each fixed $k$ there is $C_k$ such that
\begin{equation}\label{eq:hingedecay}
 e_j(x)\le \frac{C_k}{j+1}x^{-\lfloor j/2\rfloor},\qquad
 R_j:=\E[Y\log(Y/Y')]=\int_1^\infty(x^{-1}+x^{-2})e_j(x)\dd x\le\frac{C_k}{(j+1)^2}.
\end{equation}
If $D_l(s,s')$ is the excess of the sum of $s'$-scores on the first $l$ indices of the list $s$ over the sum of the first $l$ $s'$-scores, for two depth lists $s_i=\log U_i-\log Y_i^j$, $s'_i=\log U_i-\log Y_i^{j+l'}$ with $l'>0$, then $\E D_l(s,s')=lR_j/m$. In addition, for any three depths $j_1,j_2,j_3\ge h-1$ (including repetitions),
\begin{equation}\label{eq:triplebias}
 \E[Y^{j_3}|\log Y^{j_1}-\log Y^{j_2}|]\le C_k/h.
\end{equation}
\end{lemma}
\begin{proof}
Put $\epsilon=e_j(x)/m$. For a threshold $t>0$, write $\tau=mt/x$. The counts of points with $U_i/Y_i\le t$ and $U_i/Y_i'\le t/x$ are $A=C+A_0$, $B=C+B_0$, with independent Poisson means $(1-\epsilon)\tau$, $(x-1+\epsilon)\tau$ and $\epsilon\tau$ respectively. This follows by marking the Poisson race: the common mean is $\tau\E\min(xY,Y')/m=(1-\epsilon)\tau$ by exchangeability. The next hinge is given by the layer-cake identity,
\[
 e_{j+1}(x)/m=\mathcal A_k(x,\epsilon):=\frac{x}{k}\int_0^\infty\PP(A<k,B\ge k)\dd\tau.
\]
At $\epsilon=0$ the integral vanishes since $B\le A$. Differentiation in the common and two private Poisson parameters yields
\begin{equation}\label{eq:overlapderivative}
 \partial_\epsilon\mathcal A_k(x,\epsilon)=\frac{x}{k}\int_0^\infty\tau\PP(A=B=k-1)\dd\tau\le x^{-1}.
\end{equation}
Indeed the mixed add-one difference of $\ind_{A<k}\ind_{B<k}$ is $\ind_{A=B=k-1}$, with the negative sign from decreasing the common parameter, and $\PP(A<k)$ is unchanged. The bound uses the Gamma integral of $\tau\PP(\Pois(x\tau)=k-1)$ and justifies integrating the derivative. At $x=1$ the loss in this bound is at least $c_k\epsilon$ for $0\le\epsilon\le1/2$: restrict $\tau$ to $[1,2]$, condition on $A=k-1$, require all its points to be common, and require the independent private $B_0$ to be positive. These events have conditional probabilities $(1-\epsilon)^{k-1}$ and $1-e^{-\epsilon\tau}$, so they give $B\ne k-1$ with probability at least $c_k\epsilon$. For larger $\epsilon$ integrate the gain over $[0,1/2]$. It follows, decreasing $c_k$ if needed, that $\epsilon_{j+1}(1)\le\epsilon_j(1)-c_k\epsilon_j(1)^2$, hence $e_j(1)\le C_k/(j+1)$. Use monotonicity of the hinge in $x$ at depth $\lceil j/2\rceil$, and iterate the $1/x$ bound for the remaining depths. This proves the first inequality in~\eqref{eq:hingedecay}.

\emph{From hinge discrepancy to ranking regret.} The ratio race $U_i/Y_i$ is of rate $m$, with iid $Y/m$-biased marks independent of its ordered scores.

The two ordered score sums have the same expectation. The excess when evaluating the other list on the first $l$ reference indices is therefore $lR_j/m$. To obtain the integral formula for $R_j$, bias the pair by $Y'/m$ and put $z=Y/Y'$. By exchangeability the expectation of the perspective $(Y-Y')\log(Y/Y')/2$ is $R_j$. The convex function $(z-1)\log z/2$ has second derivative $(z^{-1}+z^{-2})/2$, and vanishes together with its first derivative at one. Express it by its positive and negative hinge integrals about one. The positive hinge at $x\ge1$, after removing the bias, is $e_j(x)/m$; the negative integral transforms into the positive one by $x\mapsto1/x$ and exchangeability. This gives~\eqref{eq:hingedecay}, including its factor, and integration of the first bound gives $O_k((j+1)^{-2})$ (the small depths are finite by Gamma moments).

Finally, on $Y'>Y$, $Y\log(Y'/Y)\le Y'-Y$. Thus $\E[Y|\log(Y/Y')|]\le R_j+2e_j(1)$. Insert $\log Y^{j_3}$ between the two logarithms in~\eqref{eq:triplebias}, and apply this pairwise estimate.
\end{proof}

The $O(h^{-2})$ regret bound is all that will be needed. Appendix~\ref{app:sharphinge} gives the exact asymptotic constants for two individual depths, independently of the averaging argument.

\subsection{Averaging and recipient exclusion}\label{sec:average}
For $h\ge2$ let
\[
 G=\exp\left(\frac1h\sum_{j=h}^{2h-1}\log Y^j\right),\quad m_G=\E G,
 \qquad V=\ord_k(U_i/G_i:i\ge1).
\]
The symbols $G,V$ refer here to a message and its recomputation on an unplanted half-tree; $V$ is not a torus volume in this subsection. The arithmetic mean $M=h^{-1}\sum_jY^j$ dominates $G$. On the other hand $e^x\ge1+x$ relative to $Y^h$, followed by Lemma~\ref{lem:hingedecay}, gives
\begin{equation}\label{eq:averagemean}
 m-C_k h^{-2}\le m_G\le m.
\end{equation}
The same bound holds for the preceding and following windows. Jensen and $G\le M$ give uniformly bounded positive exponential moments of $G$ at some fixed positive parameter, and $\E G^{-\varsigma}\le\E Y^{-\varsigma}$ for $0<\varsigma<k$.

\begin{lemma}[Uniform excluded-recipient consistency]\label{lem:avgconsistency}
For the actual directed window-averaged message $G_{o\to i}$ and the excluded-recipient recomputed value $V_{o\to i}$ from the incoming window-averaged field,
\[
 \E\sup_i|\log V_{o\to i}-\log G_{o\to i}|\le C_kh^{-2}.
\]
The same estimate holds without exclusion, and $\E|V-G|\le C_k h^{-2}\log(2h)$ on the unplanted half-tree.
\end{lemma}
\begin{proof}
Write $S_l(s)$ for the sum of the $l$ smallest scores in a list $s$, $S_0=0$, and $I_l(s)$ for their indices. The nonnegative regret is $D_l(s,s')=\sum_{i\in I_l(s)}s'_i-S_l(s')$. A deterministic observation is
\begin{equation}\label{eq:uniformexclude}
 \sup_i D_l(s^{\setminus i},s'^{\setminus i})\le D_l(s,s')+D_{l+1}(s,s').
\end{equation}
If $i\notin I_l(s)$, the comparison set stays unchanged and the excluded minimum can only increase. If $i\in I_l(s)$, the comparison set is $I_{l+1}(s)\setminus\{i\}$; its regret is $D_{l+1}(s,s')$ when $i\in I_{l+1}(s')$, and at most that value otherwise since $s'_i\ge s'_{(l+1)}$. This proves the inequality, including $l=0$ trivially.

For an average list $\bar s=h^{-1}\sum_j s^j$ and one reference list $s^a$, concavity of $S_l$ and evaluation on its reference minimizing indices give
\begin{align*}
0&\le S_l(\bar s^{\setminus i})-h^{-1}\sum_j S_l((s^j)^{\setminus i})\\
 &\le h^{-1}\sum_j D_l((s^a)^{\setminus i},(s^j)^{\setminus i}).
\end{align*}
Apply this with $s_i^j=\log U_i-\log Y_i^j$, using depths at least $h-1$. Lemma~\ref{lem:hingedecay} and~\eqref{eq:uniformexclude} bound the expected supremum of the concavity gap by $C_kh^{-2}$. Subtract the $l=k-1$ sum from the $l=k$ sum. The $k$th score itself is not concave, but the difference of these two estimates bounds the absolute error of interchanging the $k$th score and averaging, uniformly over excluded recipients.

It remains to move the window by one step. The two averaged score lists differ at each index by $h^{-1}$ times the difference of the two boundary log messages. For any excluded recipient the change of $S_l$ is bounded by the sum of the absolute changes at the first $l+1$ indices of each unexcluded list, since every minimizing set after exclusion lies among those indices. Each of these races has independent marks biased by the geometric mean of its own window, divided by its mean. Bound this bias by its arithmetic mean and use~\eqref{eq:averagemean} and~\eqref{eq:triplebias}. The expected sum of the changes is $C_kh^{-2}$. Subtraction of the two ordered sums gives the same bound for the $k$th score. Compare the average of updates from depths $h-1,\ldots,2h-2$ with the recomputed $k$th score in the current window. The concavity-gap estimate and the one-step change prove the assertion, including its no-exclusion version. Finally $V\sim\operatorname{Gamma}(k,\text{rate }m_G)$ and $G$ have uniform exponential upper tails. Restrict to $\max(V,G)\le D_k\log(2h)$ and use the mean value bound $|V-G|\le D_k\log(2h)|\log V-\log G|$. The complementary expectation is $O_k(h^{-3})$ by Cauchy--Schwarz and exponential tails with sufficiently large $D_k$.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \i/\lab in {0/{h-1},1/{h},2/{h+1},3/{\cdots},4/{2h-2},5/{2h-1},6/{2h}}{
  \draw[gray] (\i*1.35,0) rectangle ++(1.13,.62);
  \node at (\i*1.35+.565,.31) {$\lab$};}
 \draw[inkblue,very thick,rounded corners] (-.10,-.09) rectangle (6.63,.71);
 \draw[inkred,thick,dashed,rounded corners] (1.25,-.20) rectangle (7.98,.82);
 \node[inkblue] at (2.9,-.53) {preceding window};
 \node[inkred] at (5.5,1.14) {current window};
 \draw[link] (0.56,-.11)--(0.56,-1.03);
 \draw[link] (7.31,-.23)--(7.31,-1.03);
 \node[align=center] at (3.93,-1.25) {The shift keeps $h-1$ terms.\\Only two boundary terms remain, divided by $h$.};
\end{tikzpicture}
\caption{Averaging precedes selection. The ordered-score concavity estimate controls the error of updating the averaged field, and the common portion of the two windows cancels.}\label{fig:avgwindows}
\end{figure}

\subsection{A partial factor and a lower certificate}\label{sec:avgprimaldual}
We now use the averaged field in two ways. The recomputed excluded score measures whether an edge is proposed; the original averaged message is used in the finite-graph cancellation certificate. The two fields play different roles: recomputation estimates the residual, whereas the actual directed values are what cancel on the original graph.

Propose the first $k$ edges in the ratio race $U_i/G_i$ and retain mutual choices. Across an inserted edge, the independent half-tree pairs are $(G,V),(G',V')$; the two proposal conditions are $u<VG'$ and $u<GV'$. Thus the missing degree has expectation
\begin{equation}\label{eq:avgdeficit}
 \Delta_h=k-\E\min(VG',GV')=\tfrac12\E|VG'-GV'|\le m_G\E|V-G|\le C_kh^{-2}\log(2h),
\end{equation}
since $\E V=k/m_G$.

\emph{Cost of the proposed edges.} The expected sum of the $k$ proposed log labels is
\[
 \sum_{i=1}^k\psi(i)-k\log m_G+k\frac{\E[G\log G]}{m_G}.
\]
The ordered ratios have Gamma laws with rate $m_G$, independent of the $G$-biased marks. We claim $\E G\log G\le\E Y\log Y+C_k h^{-2}\log(2h)$. Indeed $\E(M-G)=O_k(h^{-2})$ by~\eqref{eq:averagemean} and convexity gives $\E M\log M\le\E Y\log Y$. When $G\le M$ and $M\ge1$, $G\log G\le M\log M$. For $M<1$ and $G\ge h^{-D}$ the positive difference is at most $(1+D\log h)(M-G)$; when $G<h^{-D}$ it is bounded by a numerical constant and the probability is $O_k(h^{-D\varsigma})$ by the negative moment of order $\varsigma<k$. Choose $D$ large. This proves the claim. Using the Gamma log moments and $\sum_{i=1}^k\psi(i)=k(\psi(k+1)-1)$, the expected proposed log sum is at most $k a_{1,k}+C_kh^{-2}\log(2h)$.

We next identify the limiting law of a proposed edge as $h\to\infty$. First, $\E|G-Y^h|\to0$: use $|x-y|\le(x+y)|\log x-\log y|$, $G\le M$, and~\eqref{eq:triplebias} on all constituent pairs. Hence $G$ converges in law to the stationary $\operatorname{Gamma}(k,\text{rate }m)$ law. The tilted logarithmic moments converge because $x|\log x|^s$ is continuous at zero by extension and the positive tail is uniformly exponentially bounded. The ordered-ratio moments converge by $m_G\to m$. Thus the limiting law of the uniform proposed edge is that of an incident edge in the stationary canonical factor: its volume label has density $k^{-1}\E\ind_{u<YY'}\dd u$ by Poisson insertion. Equivalently
\begin{equation}\label{eq:logedgelaw}
 U_*=Y_*Y_*'W,\quad Y_*,Y_*'\ \text{iid }\operatorname{Gamma}(k+1,\text{rate }\sqrt{k}),\quad W\sim\operatorname{Unif}(0,1),
\end{equation}
all independent. (The canonical stationary proposals are mutual, as is verified in the next subsection.) To see the product representation, first condition on two messages $Y,Y'$ at the ends of an inserted edge. The eligible interval of volume labels is $[0,YY']$. Sampling an incident edge therefore biases the pair by its interval length $YY'$. This bias factors into two independent size biases, changing each Gamma shape from $k$ to $k+1$. Within the interval the sampled label is uniform, giving the independent multiplier $W$ in~\eqref{eq:logedgelaw}; see Figure~\ref{fig:log-law}.

In particular $\E\log U_*=a_{1,k}$ and $\E(\log U_*)^2=a_{1,k}^2+2\psi_1(k+1)+1=2a_{2,k}$. This describes the coefficient without the analytic branch expansion. For $k=1$ it recovers the historical random-link calculation~\cite{BM,HBM}. The role of the next subsections is to identify this law in limits of geometric optimizers and to realize its moments at quadratic accuracy in an admissible finite graph.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
 \node[flow,text width=3.35cm] (raw) at (0,0) {$Y,Y'$ independent\\$\Gamma(k,\text{rate }\sqrt{k})$};
 \node[flow,text width=3.45cm] (bias) at (6.2,0) {$Y_*,Y_*'$ independent\\$\Gamma(k+1,\text{rate }\sqrt{k})$};
 \draw[link] (raw)--(bias);
 \node[font=\footnotesize,anchor=south] at (3.1,.12) {bias by $YY'$};
 \draw[link] (bias.south)--++(0,-.52);
 \node[font=\footnotesize,anchor=south] at (3.1,-1.47) {uniform point in the eligible interval};
 \draw[thick] (-.15,-1.65)--(7.25,-1.65);
 \draw[inkblue,very thick] (.15,-1.65)--(6.2,-1.65);
 \draw (.15,-1.75)--(.15,-1.55) node[below=8pt] {$0$};
 \draw (6.2,-1.75)--(6.2,-1.55) node[below=8pt] {$Y_*Y_*'$};
 \fill[inkred] (3.1,-1.65) circle (2.8pt);
 \node[anchor=north,text=inkred] at (3.1,-1.83) {$U_*=W Y_*Y_*'$};
\end{tikzpicture}
\caption{Sampling a canonical logarithmic edge. The expected incident measure gives more weight to pairs of messages with a longer eligible interval. After the product size bias, the label is uniform in that interval. Taking logarithms gives two independent Gamma log variables and one independent uniform log variable, so both coefficients in Theorem~\ref{thm:quadratic} follow from their first two moments. The horizontal axis is the volume label, not Euclidean distance.}\label{fig:log-law}
\end{figure}

Taylor's remainder for $u^r$ after the quadratic term is bounded by $C r^3|\log u|^3\max(1,u^r)$. Its integral over all proposed edges divided by $r^3$ is uniformly bounded for $h\ge2$ and $r$ in a small fixed interval, by the independent Gamma ratios, tilted marks and uniform positive exponential tails.

Hence the expected proposed centered sum is at most $k r a_{1,k}+k r^2a_{2,k}+O_k(rh^{-2}\log(2h))+r^2o_h(1)+O_k(r^3)$. Deleting nonmutual edges can increase this sum only through negative centered costs, at most $r W_o$ per deleted edge, where $W_o=(-\log U_{\min})_+$ has tail at most $e^{-t}$.

The probability of any deletion is at most $\Delta_h$. For any event of probability $a\in(0,1]$, $\E W_o\ind_E\le a(1+\log(1/a))$ by splitting at $\log(1/a)$. We obtain the incident core bound
\begin{equation}\label{eq:avgcore}
 \E\sum_{i\sim_H o}(U_{oi}^r-1)
 \le k r a_{1,k}+k r^2a_{2,k}+O_k(rh^{-2}\log^2(2h))+r^2o_h(1)+O_k(r^3).
\end{equation}

\emph{The lower certificate.} Use the actual directed averaged field and let
\[
 \ell_h=\min_{|J|=k}\sum_{i\in J}(s_i+\log G_{o\to i}),\qquad s_i=\log U_i-\log G_{i\to o}.
\]
Replacing the outgoing messages by recomputed excluded $k$th scores yields the root minimum $S_k(s)+k s_{(k+1)}$: the first $k$ transformed scores have the common shift $s_{(k+1)}$, the rest have shift $s_{(k)}$. Lemma~\ref{lem:avgconsistency} bounds the change in expected minimum. Therefore
\begin{equation}\label{eq:avgcert}
 \E\ell_h\ge\sum_{i=1}^k\psi(i)+k\psi(k+1)-2k\log m_G-C_kh^{-2}\ge k a_{1,k}-C_kh^{-2}.
\end{equation}
The actual outgoing and incoming messages cancel across every undirected edge in a finite graph; recomputed values are used only for the comparison of the root minimum.

The certificate is uniformly bounded in $L^2$: a lower bound is $S_k(s)$ plus $k$ times the average first reduced log score of the preceding races, since excluding a recipient cannot decrease a $k$th score below the first. For an upper bound evaluate on the first $k$ indices of a reference depth, bound each outgoing excluded score by the average $(k+1)$st preceding score, and the incoming corrections by averages of log ratios under the reference size-biased mark. Gamma log moments and Cauchy--Schwarz give bounded second moments for these ratios; ordered Gamma log scores have the same property. This also justifies the minimum for the infinite list, as outgoing messages have a finite common lower bound and incoming ordered scores tend to infinity.

\subsection{The invariant logarithmic optimizer}\label{sec:logunique}
Invariant optimization on random trees is a central part of the objective method~\cite{AldousSteele,AldousLyons}. For matchings on infinite graphs and optimal unimodular matchings see~\cite{BordenaveLelargeSalez,EnriquezLiuMenardPerchet}. We need uniqueness for the signed logarithmic energy and for every fixed homogeneous degree. The proof below derives it directly from the two-copy estimate and the special structure of the possible rank-$k$ ties.
For the quadratic lower bound it is not enough to control the mean log cost. We must also identify the distribution of near-optimal edges. We prove that the canonical invariant logarithmic factor is essentially unique. Recall the general endogeneity framework of Aldous--Bandyopadhyay~\cite{AldousBandyopadhyay} and the PWIT analysis of belief propagation for assignment by Salez--Shah~\cite{SalezShah}; here the cost is logarithmic and the recursion is~\eqref{eq:logstationary}.

\begin{proposition}[Endogeneity and essential uniqueness at the logarithmic endpoint]\label{prop:logunique}
The stationary Gamma recursive decoration has a version that is a measurable function of the weighted recipient-deleted half-trees. On the PWIT, the symmetric selection by $U_{oi}<Y_{o\to i}Y_{i\to o}$ gives an exact $k$-factor $H_*$. Every edge-exchange-invariant exact $k$-factor with integrable negative log part and finite expected incident log cost has incident expectation at least $k a_{1,k}$. Equality implies coincidence with $H_*$ almost surely.
\end{proposition}
\begin{proof}
\emph{The two-sided field.} Construct consistent finite-generation stationary recursive decorations by iid stationary boundary messages and inward updates; consistency follows from the one-copy law. Kolmogorov extension applies on the countable tree. Given the first $j$ generations of labels, two independent conditional draws of the root message have the shared-tree two-copy law of Lemma~\ref{lem:hingedecay}. Conditional Jensen bounds $\E|Y-\E(Y\mid\mathcal F_j)|$ by their expected absolute difference $2e_j(1)$. The conditional expectations converge in $L^1$, and the bound tends to zero. Hence the root message is a measurable rooted-tree function of its labels alone.

For reverse directions, compute the outgoing root values excluding their recipients and then compute reverse messages along finite paths. Mark the root's offspring list by the complete independent recursively decorated descendant processes. Poisson insertion gives two independent rooted decorated PWIT halves across an inserted edge, with the two directed messages their respective root valuations. Computing all reverse messages is the same measurable operation on the two joined halves. Thus both messages are the endogenous half-tree function under edge-Palm insertion. For every fixed finite cutoff, the expected number of exceptional incident edges is zero by this insertion identity; take a countable union of cutoffs and propagate along finite paths by edge reversal. The half-tree function, defined using ordered labels, is equivariant under rooted isomorphisms. Adjoining this deterministic field to any invariant marked PWIT preserves edge-exchange invariance.

\emph{Optimality and the only possible tie.} At the root sort the reduced logs $s_i=\log U_i-\log Y_{i\to o}$. Its excluded outgoing log message is $s_{(k+1)}$ for indices in the first $k$ and $s_{(k)}$ for all other indices. Thus the first-$k$ selection is equivalent to the symmetric condition in the proposition, at every vertex, with no raw-score ties. It is an exact factor, and its incident log energy is $k a_{1,k}$ by~\eqref{eq:logedgelaw}. In any invariant exact factor, the outgoing log-message sum has finite absolute expectation, since its terms lie between the $k$th and $(k+1)$st log scores, and the degree is $k$. Incoming integrability and cancellation in expectation follow by edge reversal on the selected edges. The transformed root minimum is $S_k(s)+k s_{(k+1)}$, of expectation $k a_{1,k}$. Hence no invariant exact factor can do better. Equality forces pointwise minimization at the root and then at every vertex by edge reversal. Because the raw scores are strictly ordered, the only selected--unselected tie in the transformed scores is between ranks $k$ and $k+1$, both of transformed value $s_{(k)}+s_{(k+1)}$. Every alternative minimizing set agrees on the first $k-1$ and may exchange ranks $k$ and $k+1$.

\emph{Termination of the tied chain.} A different equal-energy invariant factor would give double rays of symmetric difference on the tree. Each changed vertex has exactly one removed canonical edge of rank $k$ and one added edge of rank $k+1$. We show that such an infinite alternating ray cannot pass through a typical root. The following marked-Poisson conditional law makes the successive exposure precise. In a rate-$m$ ratio race $U_i/Y_i$, if the mark is the \emph{entire} recursively decorated descendant half-tree, its transformed intensity is $\dd a\,Y\,\mathcal L(\text{mark})$. Consequently the ordered marks are iid with their original law biased by $Y/m$, independently of all ordered ratio scores. Their root valuations have law $\operatorname{Gamma}(k+1,\text{rate }m)$. Inside such a biased half-tree, conditional on its $k$th score $Y=y$, the first $k-1$ downward scores are ordered iid uniforms on $[0,y]$, the next increment is independent exponential of rate $m$, and the ordered descendant marks still have their iid size-biased laws independent of these scores. The last assertion holds because the bias is a function only of $y$. This is the ordinary marked PPP mapping theorem and conditional order-statistic law.

At the original root let $t=s_{(k+1)}-s_{(k)}>0$. Follow the putatively added edge of rank $k+1$. The excluded outgoing root score in volume coordinates is $a_{(k)}$, while the edge label is $a_{(k+1)}y$, where $y$ is the next half-tree's valuation. At that neighbor the incoming score is therefore $e^t y$. To be rank $k+1$ it must lie below the next downward score. Conditional on $y$ this has probability $e^{-my(e^t-1)}$; averaged over the fresh biased Gamma mark it is $e^{-(k+1)t}$. If the test succeeds, the forced removed edge is the $k$th downward score $y$, and the new gap is still $t$. At its child of valuation $y'$ the incoming score is $e^{-t}y'$. To have rank $k$, all first $k-1$ downward scores must lie below this value, of probability $e^{-(k-1)t}$ by the conditional uniform law. If it succeeds the forced added edge is the $k$th downward one, and again the gap is $t$.

At each step expose the downward reduced scores needed for the rank test, but do not expose their descendant marks until the next edge is determined. By the marked conditional law, the mark of the chosen downward index is fresh and size-biased, independent of all tests so far. Inductively the exploration moves strictly away from the original root; conditional on its gap, the probability of surviving $n$ complete pairs of tests is $e^{-2knt}$. This tends to zero, including $k=1$ where the removed-edge test is vacuous. An infinite symmetric-difference ray through the root would force all these tests. Therefore equality forces agreement at the root almost surely and then everywhere by edge reversal.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \x in {0,2.4,4.8,7.2,9.6}{\fill[inkblue] (\x,0) circle(3pt);}
 \draw[inkred,thick,dashed,-{Latex[length=2mm]}] (0.12,0)--(2.28,0);
 \draw[inkblue,thick,-{Latex[length=2mm]}] (2.52,0)--(4.68,0);
 \draw[inkred,thick,dashed,-{Latex[length=2mm]}] (4.92,0)--(7.08,0);
 \draw[inkblue,thick,-{Latex[length=2mm]}] (7.32,0)--(9.48,0);
 \node[above] at (1.2,.12) {added};\node[above] at (3.6,.12) {removed};
 \node[above] at (6,.12) {added};\node[above] at (8.4,.12) {removed};
 \node[below,align=center] at (2.4,-.14) {$e^t y$ at rank $k+1$\\prob. $e^{-(k+1)t}$};
 \node[below,align=center] at (4.8,-1.03) {$e^{-t}y'$ at rank $k$\\prob. $e^{-(k-1)t}$};
 \node[below,align=center] at (7.2,-.14) {same gap $t$\\fresh biased mark};
 \draw[gray] (4.8,-.13)--(4.8,-.97);
\end{tikzpicture}
\caption{The only possible alternative minimizing chain alternates the two boundary ranks. The positive gap $t$ persists. Each test uses fresh ordered descendant marks, so the probability of an infinite chain vanishes.}\label{fig:tiedchain}
\end{figure}

\subsection{Transfer with a growing but sublinear depth}\label{sec:avgtransfer}
We now make the rule finite. On the unit-intensity cutoff graph take $Y_{\max}=d^2$, $A=\log Y_{\max}$, $L=Y_{\max}^2$, initialize the directed exponential messages with $Y^0\wedge Y_{\max}$ using independent stationary Gamma vertex marks, and at each step use the $k$th ratio score excluding the recipient, capped at $Y_{\max}$. A missing order statistic is capped at $Y_{\max}$. In log units all messages are at most $A$, and every outgoing message after the first step is at least $\min(A,\log U_{\min}-A)$. Form the averaged log field at depths $h,\ldots,2h-1$, propose the first $k$ cutoff scores (or all if fewer), and keep mutual proposals. The finite log certificate $\ell_{\rm cap}$ is~\eqref{eq:logcert} with these actual averaged messages and log cap $A=\log Y_{\max}$. Its value lies between $-k(2A+2W_o)$ and $2Ak$, with $W_o=(-\log U_{\min})_+$. At all sample sizes $\PP(W_o>t)\le e^{-t}$ in volume coordinates. The certificate is valid for any $k$ selected incident edges, with messages extended by zero off cutoff, because off-cutoff logs are at least $2A$.

\begin{lemma}[Finite cutoff transfer]\label{lem:avgtransfer}
If $h=\lceil d^{\kappa_h}\rceil$ for fixed $0<{\kappa_h}<1$, then in the inner volume limit the degree deficit, incident centered cost, and expected log certificate of the finite rule satisfy~\eqref{eq:avgdeficit},~\eqref{eq:avgcore}, and~\eqref{eq:avgcert}, respectively, with additional errors at most $Ce^{-cd}$. The cost bound is uniform for $r=r_d$ with $0<r_d\le C d^{-\alpha}$ for fixed $\alpha>0$. The assertion is for the unmodified partial rule on intensity-one geometry; it holds after exact rescaling of a different base intensity.
\end{lemma}
\begin{proof}
First use the uncapped stationary iterations on the PWIT with the same initial marks. Generate the cutoff tree to depth $2h+O(1)$. Its expected size is $\exp(O((h+1)\log d))$. At a downward subtree discovered by ancestral cutoff labels, the descendant process is independent of the discovery, so the following tests can be bounded by their unconditioned stationary probabilities. A Gamma initialization or a downward $k$th or $(k+1)$st reduced-volume score exceeding $Y_{\max}$ has probability $\poly_k(Y_{\max})e^{-c_kY_{\max}}$. The expected number of outside-cutoff competitors with raw label $u>L$ and score $u/Y^j\le Y_{\max}$ is
\[
 \int_L^\infty\PP(Y\ge u/Y_{\max})\dd u\le \poly_k(Y_{\max})e^{-c_kY_{\max}}
\]
by Mecke and the Gamma tail. For the averaged race, the first $k+1$ ratio scores have the same type of tail because $m_G$ is bounded below. An outside competitor with averaged score at most $Y_{\max}$ has at least one constituent mark at least $u/Y_{\max}$, already covered by the constituent tests. Union over all needed time levels and the expected explored population, conditioning only on ancestral discovery for each tested downward component. The total failure is $\exp(-c_kd^2+O(h\log d))$ after decreasing $c_k$.

All messages directed toward the root depend only on descendant subtrees, so induction on iteration depth gives agreement of the needed upward messages. A root outgoing message is one excluded order statistic of upward messages; the first $k+1$ downward candidates suffice for every exclusion. On the good event these candidates have scores at most $Y_{\max}$ and lie within the cutoff. The neighbor mutuality test uses this single root outgoing message and the upward messages of the neighbor's other children; the extra fixed generations supply those messages. Its first $k$ choices are unchanged, since the first $k+1$ downward candidates at the neighbor lie inside the cutoff and below the cap, and the parent edge is already known. No further outward recursion is needed. Thus all root proposals, outgoing messages and mutual decisions agree with the uncapped rule.

For the certificate, a penalized subset of $j<k$ cutoff edges can be extended to $k$ distinct edges by taking unused indices from the first $k+1$ averaged scores. Each appended transformed log score is at most $2A$ (both the relevant ratio log and the outgoing log are at most $A$). Its full $k$-set cost is thus at most the penalized value. It follows that $\ell_{\rm cap}\ge\ell_h$ on the good event, including for the empty choice. On the complement use the uniform $L^2$ bound of $\ell_h$ and the cutoff certificate bound above. Cauchy--Schwarz controls the error. The centered costs are likewise controlled by cutoff labels and the uniformly bounded full proposal moments, and the deficit is bounded by $k$.

The geometric tree coupling in Lemma~\ref{lem:explore}, with depth $2h+O(1)$ and cutoff $L$, has error at most $\exp[-d\log(1/\chi)+O(h\log d)]$, $\chi=\sqrt3/2$. This matches labels and marks exactly on agreement. All decisions are fixed at each $d$ before the sample-size limit; local binomial neighborhoods converge to their Poisson versions and the deterministic metric radius is nonwrapping for sufficiently large tori. For the signed certificate the raw-min tail supplies an $L^2$ bound $O_k((1+\log L)^2)$. The cutoff centered cost is bounded in absolute value by $k(1+L^r)$, uniformly bounded in the stated ratio range for large $d$. Cauchy--Schwarz absorbs the geometric coupling error into an exponential bound. This proves all three assertions.
\end{proof}

\subsection{Centered reserve completion: proof of the upper bound}\label{sec:avgupper}
We give the parameter choices for the full polynomial sequence range in Theorem~\ref{thm:quadratic}. Select fixed ${\kappa_h},{\kappa_\epsilon}$ satisfying $\beta/2<{\kappa_h}<1$ and $\beta<{\kappa_\epsilon}<2{\kappa_h}$, set $h=\lceil d^{\kappa_h}\rceil$, $\epsilon=d^{-{\kappa_\epsilon}}$, and choose any fixed $0<\sigma<1$ as comparison ratio (for example $\sigma=1/2$). For fixed $p$ one may simply take ${\kappa_h}=3/4$, ${\kappa_\epsilon}=5/4$. Independently mark each base vertex with probability $d^{-2}$ and remove all edges incident to a marked vertex. This operation \emph{forces} isolation, whether or not the vertex was already isolated. It increases mean deficit by at most $2kd^{-2}$, and increases the centered incident cost by at most $O_k(rd^{-2})$ by independence and the raw-min log tail. It guarantees retention at least $d^{-2}$ in every deficit layer. The cap and all rule depths are unchanged up to a fixed increment. For reference the estimates used below are
\begin{table}[htbp]\centering\small
\begin{tabular}{p{.28\linewidth}p{.60\linewidth}}
\toprule Parameter & Required estimate \\\midrule
$h=\lceil d^{\kappa_h}\rceil$ & $h\log d=o(d)$; $h^{-2}\log^2(2h)=o(r)$ \\
$Y_{\max}=d^2$, $L=Y_{\max}^2$ & exponential cutoff and geometry errors; $L^r=O(1)$ \\
$\epsilon=d^{-{\kappa_\epsilon}}$ & $\epsilon=o(r)$; total deficit $o(\epsilon)$ \\
forced isolation $d^{-2}$ & polynomial positive retention; $d^{-2}=o(\epsilon)$ \\
fixed $0<\sigma<1$ & $\epsilon^{1-r}(1+|\log\epsilon|)=O(\epsilon\log d)=o(r)$ \\
\bottomrule
\end{tabular}
\caption{Quantitative choices for quadratic accuracy. The comparison assignment is at ratio $\sigma$, even if the desired physical power $p_d=dr_d$ is small.}\label{tab:quadraticparams}
\end{table}

On the volume-$N$ torus form a Poisson base with intensity $b=1-\epsilon$ from the first $M_{\rm base}\sim\Pois(bN)$ points of an infinite iid list, independently of the list. The full sample is always its first $N$ points. Apply Lemma~\ref{lem:avgtransfer} after scaling the base to intensity one by $b^{1/d}$. Its deficit layer intensities $t_j$ obey $b d^{-2}\le t_j\le C_k h^{-2}\log(2h)+2kd^{-2}$, and their sum is $o(\epsilon)$. At fixed $d$ they are finite-range thinnings, and their count variances are $O_d(N)$. The good reserve event of Section~\ref{sec:factorproof} has complement probability $O_d(N^{-1})$. On failure the arbitrary exact factor cost per vertex is $O_d(N^r)$, hence negligible in expectation at fixed $d$ as $r<1$. On success use the layered reserve completion of Section~\ref{sec:layers}, with attachments to disjoint reserve groups followed by the internal group-pair matchings and bounded parity remainder. Conditional on the entire marked base, reserve labels are designated only by counts and labels and their locations remain independent uniform samples. The bounded remainder has normalized cost $O_d(N^{r-1})$. All these steps are at fixed $d$ before sending $N$ to infinity.

Since the completed graph has exactly $kN/2$ edges, charge each edge its \emph{centered cost} $U^r-1$. The base intensity scaling converts the centered core bound to the original coordinates by multiplying by $b^{1-r}$, and adds $b(b^{-r}-1)$ times its unit-intensity edge density. This addition is $O_k(r\epsilon)$, since the partial degree is bounded by $k$. By~\eqref{eq:avgcore}, the normalized centered core is at most
\[
 \frac{k}{2}(r a_{1,k}+r^2a_{2,k})+O_k(r\epsilon+rh^{-2}\log^2(2h))+r^2o_h(1)+O_k(r^3)+Ce^{-cd}.
\]
This remains true on the good reserve event in the inner limit: the absolute signed core is bounded by a fixed-$d$ constant times $M_{\rm base}$, so Cauchy--Schwarz and the failure probability control the discarded term.

Every reserve assignment is performed by minimizing $U^\sigma$, rather than the desired $U^r$. For each layer, conditional Xu and Theorem~\ref{thm:uniformthin} apply after scaling to fixed base intensity one. Its cutoff is polynomial, decision and influence depth $2h+O(1)$, and Palm retention at least $d^{-2}$. Undoing the scaling gives expected $\sigma$-cost per original vertex at most $C t_j^{1-\sigma}$ in the inner limsup. For internal reserve group-pairs the same bound holds with their common limiting size fraction $f$, by the ordinary assignment bound and~\eqref{eq:group}. This uses the fixed-$d$ boundedness of the entire normalized binomial sequence and $\sigma<1$, so groups of vanishing fractions cause no difficulty. Restriction to success is bounded by the unrestricted nonnegative cost for dependent layers, while their expected edge mass on success divided by $N$ tends to the corresponding fraction by count concentration. For the iid group-pairs use the conditional iid law and dominated convergence of the bounded count fractions. In both cases let $\mu_N$ be the finite annealed edge-count measure restricted to success, divided by $N$. Its mass $f_N$ tends to $f$, and $S_N=\int u^\sigma\dd\mu_N$ satisfies $\limsup_N S_N\le C f^{1-\sigma}$.

Apply Jensen before the sample-size limit: for $0<r\le\sigma/2$ and $f_N>0$, $\int(u^r-1)\dd\mu_N\le f_N[(S_N/f_N)^{r/\sigma}-1]$. Thus for $f>0$ the inner limsup of the centered $r$-cost is bounded by
\begin{equation}\label{eq:centeredassignment}
 f\big[(C f^{-\sigma})^{r/\sigma}-1\big]\le C_\sigma r f^{1-r}(1+|\log f|).
\end{equation}
Increase $C\ge1$ and use $e^x-1\le xe^x$ with $x=r[(\log C)/\sigma-\log f]$. If $f=0$, apply the noncentered bound and Jensen to the actual edge measure before the inner limit; it yields vanishing upper cost, since $r<\sigma$ and both $f_N$ and $S_N$ tend to zero, without dividing by zero. The number of group-pairs and layers is bounded in terms of $k$, each fraction at most $\epsilon$. For $0<f\le\epsilon$ and large $d$, the function $f^{1-r}(1+\log(1/f))$ is increasing (differentiate and use $r\to0$, $\epsilon\to0$). Hence their total centered upper cost is $O_{k,\sigma}(r\epsilon^{1-r}(1+|\log\epsilon|))=O_{k,\sigma}(r\epsilon\log d)=o(r^2)$ by Table~\ref{tab:quadraticparams}; here $r\log d=o(1)$ and ${\kappa_\epsilon}>\beta$. Every other displayed error is $o(r^2)$. Adding the exact baseline $k/2$ proves the upper bound for both accumulation values of exact factors. Covers follow by inclusion; when $kN$ is odd, use an exact factor on the first $N-1$ vertices and attach the last to $k$ distinct previous vertices. The extra cost is $O_d(N^r)$ total, negligible per vertex; the volume scaling $N/(N-1)$ tends to one.

\subsection{Compactness and the quadratic lower bound}\label{sec:avglower}
The upper construction gives a family of near-optimal graphs. It does not yet show that the geometric optimizers have the same quadratic correction. For that, we first identify every local subsequential limit of their selected edges as the unique logarithmic optimum. We need only convergence against bounded tests of the log label, not convergence of the entire squared-log moment. We then use a truncated Taylor lower bound together with the quantitative certificate.

Fix a sequence $r=r_d$ in the theorem's range. Along a subsequence realizing the desired dimension liminf of the normalized quadratic remainder, choose admissible $N=N(d)$ arbitrarily large, with expected finite optimum within $o(r^2)$ of the sample-size liminf. Choose $N$ also beyond the thresholds for the already obtained upper estimate, for convergence of the growing-depth cutoff-certificate expectation to its inner bound within $o(r)$, and for all fixed cutoff and depth local tests (a diagonal choice). These are compatible because $N$ is taken first at each fixed $d$. Root the finite optimal graph at an independent uniform vertex $o$, with a measurable choice of optimum. Its incident expected power cost satisfies
\begin{equation}\label{eq:quadupperseq}
 \E\sum_{i\sim o} U_{oi}^r\le k+k a_{1,k}r+O(r^2).
\end{equation}
This applies to covers as well as exact factors. The optimal graph need not be given by a local rule.

\emph{No loss of edges at infinity.} The sum over all potential incident edges with $U<1$ of $-\log U$, denoted $S_o^-$, dominates the negative part of the selected log sum. In the nonwrapping label window $[0,1]$ the binomial root labels have intensity density at most one. Independence conditional on the root gives $\E S_o^-\le1$, $\E(S_o^-)^2\le3$, and the tails on $U<e^{-T}$ tend uniformly to zero in expectation by the integral of $-\log u$. Since $u^r\ge1+r\log u$ and selected degree is at least $k$,~\eqref{eq:quadupperseq} implies
\[
 \E(\deg(o)-k)=O(r),\qquad
 \E\sum_{i\sim o}\log U_{oi}\le k a_{1,k}+O(r),\qquad
 \E\sum_{i\sim o}(\log U_{oi})_+\le C_k.
\]
In particular selected labels cannot escape all finite windows: the probability of any selected incident edge above $L'>1$ is at most $C_k/\log L'$. The selected degree surplus tends to zero in expectation, not just in probability.

\emph{Identifying the log-optimal marking.} On each fixed cutoff and depth the unmarked weighted rooted neighborhood converges to the corresponding Poisson-tree neighborhood; adjoining binary selected-edge indicators gives joint tightness, since conditional on a bounded neighborhood size there are only finitely many indicator configurations. Represent the finite neighborhoods by their graph, ordered continuous edge labels and indicator labels; extract diagonally over integer cutoffs and depths. Restrict a larger neighborhood to a smaller window by removing edges above the smaller cutoff and retaining vertices within the smaller rooted depth. These restriction maps are continuous almost surely in the tree limit (fixed label boundaries and ordering ties are null). The consistent limit is thus a marking of the full PWIT.

For bounded cylinder tests of a distinguished oriented root edge in a fixed cutoff, uniform rooting gives exact edge reversal on finite graphs. Passing to the limit is justified by the uniform second moment of cutoff degree. Monotone-class extension and increasing cutoffs give edge reversal for all nonnegative measurable tests.

The limiting selected degree is $k$ almost surely by the surplus and escape estimates: at most $k$ in the limit in every fixed window, and the probability of fewer than $k$ is bounded by $C_k/\log L'$ in the window $L'$. The degree property propagates along finite paths by reversal.

\emph{Identifying the energy.} The negative log contributions converge by the uniform negative tails and the local cutoff convergence. The positive part is lower semicontinuous by bounded increasing truncated tests. Consequently the limiting marked factor has finite expected incident log energy at most $k a_{1,k}$. Adjoin the deterministic endogenous field of Proposition~\ref{prop:logunique}. Its optimality and essential uniqueness identify the entire marking with $H_*$. Every extracted subsequence therefore has the same selected-edge limit. In particular for every bounded continuous test of compact log-label support the incident sum converges to $k$ times its expectation under~\eqref{eq:logedgelaw}. For covers, keeping any $k$ selected incident edges changes this bounded sum in expectation by at most the bound times the vanishing mean surplus. This establishes precisely the bounded-test convergence we need.

\emph{A lower Taylor estimate.} Choose continuous $q_T\ge0$ of compact support on the log line with $q_T(z)\le z^2$, increasing to $z^2$ as $T\to\infty$. Taylor on its support and the tangent inequality elsewhere give, for every $u>0$,
\[
 u^r\ge1+r\log u+\tfrac12r^2 q_T(\log u)-C_T r^3.
\]
Use the actual finite averaged directed field of Lemma~\ref{lem:avgtransfer}, extended by zero off cutoff in log coordinates. Add $r(\log G_{\rm out}-\log G_{\rm in})$ to each incident power score; summing over undirected selected edges cancels these increments exactly. For any chosen $k$ incident edges their transformed sum is at least
\[
 k+r\ell_{\rm cap}+\frac{r^2}{2}\sum_{\text{chosen } k} q_T(\log U)-kC_T r^3.
\]
Outside-cutoff edges have both messages zero and $\log U\ge2A$, which pays the missing-incidence penalty of the log certificate. For covers, any extra edge can only lower this bound by its negative transformed part. This can occur only on cutoff edges and the sum of all such negative parts is bounded by
\[
 r\deg_{\rm cut}(o)(2A+2W_o)\ind_{\{2A+2W_o>1/r\}},
\]
where $\deg_{\rm cut}(o)$ is the cutoff graph degree, not the selected degree. Indeed each cutoff transformed score is at least $1-r(2A+2W_o)$ by the log-message bounds. The cutoff degree has second moment $O((1+L)^2)$, and $W_o$ has exponential tail. By Cauchy--Schwarz the expected error is bounded by a polynomial in $d,1/r$ times $e^{-c/r}$, as $A=O(\log d)$ and $r\le C d^{-\alpha}$. This is $o(r^2)$ in the stated range.

Taking expectations, canceling the actual messages, and using~\eqref{eq:avgcert} and Lemma~\ref{lem:avgtransfer} gives
\[
 \liminf_d\frac{\E\sum_{i\sim o}U_{oi}^r-k-k a_{1,k}r}{r^2}
 \ge \frac{k}{2}\E q_T(\log U_*),
\]
since $h^{-2}=o(r)$ and the bounded selected-edge tests converge by the preceding compactness argument. Send $T$ to infinity and use~\eqref{eq:logedgelaw}. The right side is $k a_{2,k}$. Dividing by two counts each edge once. The sample-size liminf subsequence was arbitrary and the upper bound applies to the limsup, proving Theorem~\ref{thm:quadratic}. Tours are a subclass of exact $2$-factors, so the quadratic lower bound follows. We next give the quantitative connectivity construction for the corresponding tour upper bound.

\section{The second geometric coefficient for tours}\label{sec:quadtour}
We prove Theorem~\ref{thm:quadtour}. In contrast with the formal random-link computation of the first correction~\cite{Cerf}, the main issue here is the price of connectivity in the geometric problem. The lower bound is already a consequence of the exact $2$-factor theorem, since every tour is a $2$-factor. To prove the upper bound we must make the degree-two construction connected with excess cost $o(r^2)$.

The earlier fixed-ratio construction orients short paths locally. At quadratic precision we cannot use that construction directly: cutting at probability $o(r)$ makes the typical path too long for the sublinear decision-depth estimate. The following three steps resolve the difficulty.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
 \item Inspect the selected paths by following them, rather than exploring all branches out to their entire length. This makes short selected cycles exponentially unlikely.
 \item Cut edges rarely, and delete exceptional components. Keep the ordinary missing incidences and the newly created exceptional incidences in separate layers. They require different assignment estimates.
 \item Attach every missing incidence to a single iid reserve cloud. Orient the resulting paths using independent coins. Their oriented endpoint clouds are not iid, but can be matched cheaply to two further fresh iid clouds. The bridge hierarchy of Section~\ref{sec:tsp} applies to these new endpoints.
\end{enumerate}
The first two steps control the number and cost of attachments; the third supplies genuine iid outer endpoint marginals without assuming that path orientation preserves them.

\subsection{Selective exploration of short selected cycles}
\begin{proposition}[Selective cycle test]\label{prop:selective}
On the unit-intensity Euclidean Poisson graph, suppose a graph-local rule of decision depth $H=H_d$ and volume cutoff $L\le d^B$ produces a graph of maximum degree two, with $(H+1)\log d=o(d)$. Assume that the rule uses abstract radial edge labels and independent marks, not embedding directions. For any fixed $D>0$, the Palm probability that the root lies on a selected cycle of length at most $J=\lceil d^D\rceil$ is $O(e^{-cd})$ for all sufficiently large $d$. The same bound holds in the inner binomial limit, and after dilation of a base of intensity $b$ to intensity one.
\end{proposition}
\begin{proof}
Put $|B_R|=L$. Work in the universal cover at fixed dimension, with the torus sufficiently large for all the queries below to lift. Inspect the selected component of the Palm root by following at most $J$ steps in each of its two possible directions. At each visited vertex, inspect its complete cutoff decision neighborhood, including the mutuality test and boundary adjacencies, of depth $H+O(1)$. Stop if it terminates, closes or the traversal exceeds the bound. Figure~\ref{fig:selective} contrasts this exploration with querying the entire ball of graph radius $J$.

Use a single rooted Poisson tree for the ideal exploration, generating each fresh offspring list only once. Reuse known tree vertices and edges, including the parent of a queried center. The list count, radial labels and iid marks determine the entire ideal query schedule. Put $\bar N_d=\lceil d^{B+3}+d^3\rceil$ (enlarge $B$ to be nonnegative). If a newly sampled list count exceeds $\bar N_d$, stop \emph{before revealing its labels}. This is only a stopping device for analysis. Increasing the absolute constant in the depth exponent by one absorbs the factor $\bar N_d$ for accepted offspring labels. Both the total number of accepted listed vertices and the number of list queries are at most
\[
 Q_d=C(J+1)(\bar N_d+1)^{H+C}=\exp(o(d)).
\]
Sum over the predictably generated fresh lists, before conditioning on the completed ideal exploration. A fresh count is Poisson$(L)$ given the past, so a Chernoff bound and the union bound control the oversized-count event by $Q_d e^{-c d^2}$. Given an accepted count, its fresh radial labels are iid uniform on $[0,L]$ before any later query decisions. Summing over these revelations (at most $Q_d$ accepted labels) bounds the probability that any accepted displacement is shorter than $0.95R$ by $Q_d(0.95)^d$.

Condition on the entire ideal abstract exploration, including the count and radial stopping tests and all rule marks, on these good events. Its spatial increment directions are still independent uniform sphere directions. If $A,B$ are two such independent increments of lengths in $[0.95R,R]$, the probability that their normalized scalar product is below $-0.1$ is $O(e^{-cd})$ by the spherical cap density proportional to $(1-z^2)^{(d-3)/2}$. Otherwise $|A+B|>1.2R$. Rotational invariance makes its direction uniform conditional on its length $s$. Membership of such a vector in a ball of radius $R$ centered at distance $z>0$ requires the cosine to be at least
\[
 \frac{s^2+z^2-R^2}{2sz}\ge\sqrt{1-R^2/s^2}\ge\sqrt{1-1/1.2^2}.
\]
The centered ball is impossible. A second spherical cap bound therefore gives $O(e^{-cd})$ uniformly over translates. This applies also to signed increments, and to sums of at least two increments after conditioning on all but two.

For the actual graph reveal fresh Poisson points only in the as-yet unqueried part of each ball, retaining previously revealed real points in its overlap with old balls. Couple the fresh part to the corresponding ideal list. Before first discrepancy, genuine parent and known tree links are accounted for. A suppressed proposed fresh birth in an already queried ball is witnessed by the fresh child and an earlier queried center, whose ideal tree path has at least two increments; a center is never queried twice. Any unintended edge between distinct nonadjacent ideal vertices is also witnessed by a path of at least two increments. Stop the comparison at first discrepancy, continuing the actual process with its correct conditional law if necessary. Bound all such events in the unrestricted stopped ideal exploration, \emph{not} conditional on prior geometric agreement. There are at most $Q_d^2$ pairs, so the total failure probability is
\[
 C Q_d^2 e^{-cd}+Q_d(0.95)^d+Q_de^{-cd^2}=O(e^{-c'd}).
\]
On agreement every inspected decision is the same on the actual graph and the ideal tree. The latter cannot contain a selected cycle. Finally, at fixed $d$ the actual test has deterministic metric radius at most $(2J+H+C)R$, even without the artificial list cap, giving the fixed-dimensional Poisson/binomial transfer.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,scale=.88]
 \node at (0,2.4) {Full graph ball};
 \foreach \a in {0,30,...,330}{
  \draw[gray!65] (0,0)--(\a:1);
  \foreach \b in {-12,0,12}{\draw[gray!65] (\a:1)--({\a+\b}:1.95);\fill[gray!65] ({\a+\b}:1.95) circle(1.3pt);}
  \fill[gray] (\a:1) circle(1.6pt);}
 \fill[inkblue] (0,0) circle(3pt);
 \node[align=center] at (0,-2.45) {All branches to depth $J$};
 \node at (6.6,2.4) {Selective path test};
 \foreach \x in {3.8,4.9,6.0,7.1,8.2,9.3}{
  \draw[inkblue,dashed,fill=inkblue!5] (\x,0) circle(.73);
  \draw[gray] (\x,0)--++(-.22,.51) (\x,0)--++(.25,-.53);
  \fill[gray] (\x-.22,.51) circle(1.8pt);\fill[gray] (\x+.25,-.53) circle(1.8pt);}
 \draw[inkblue,very thick,-{Latex[length=2mm]}] (3.8,0)--(9.55,0);
 \foreach \x in {3.8,4.9,6.0,7.1,8.2,9.3}{\fill[inkblue] (\x,0) circle(2.6pt);}
 \node[align=center,text width=6.4cm] at (6.6,-1.65) {$O(J)$ selected vertices;\\inspect a depth-$H+O(1)$ neighborhood\\at each, reusing previous queries};
\end{tikzpicture}
\caption{The depth $J$ of a path test may be polynomially large. Only the local decision depth $H$ determines the branching factor in the query budget. The dashed circles are schematic decision neighborhoods, not Euclidean metric balls.}\label{fig:selective}
\end{figure}

\subsection{Two auxiliary assignment bounds}
For ordinary deficits we use the sharp comparison of Theorem~\ref{thm:uniformthin}. To handle rare exceptional incidences and long-range path orientation we need only much weaker bounds. The following two lemmas use uniform allocations and the heat-current method, without cavity calibration; their proofs are in Appendix~\ref{app:tourtransport}.

\begin{lemma}[Coarse rare-thinning bound]\label{lem:rarecoarse}
Consider a stationary marked Poisson thinning of base intensity $b\le1$, retained intensity $0<t\le1$, and deterministic Euclidean dependence radius $\ell$. Let the comparison be to an independent iid uniform cloud of the same (possibly random) count. For $d\ge3$, $p>0$ and $r=p/d<1/8$, the inner expected assignment limsup per unit volume is bounded by
\begin{equation}\label{eq:rarecoarse}
 2\big[C(\max(2,p))^5\sqrt d(1+\ell)\big]^p t^{1-4r},
\end{equation}
with numerical $C$. Here $d,t,\ell,p$ are fixed during the volume limit. If $t=0$ the cost is zero. In particular this bound is exponentially small for $t\le C_0e^{-c_0d}$, $\ell\le d^C$, and $p\log d=o(d)$.
\end{lemma}
\begin{lemma}[Assignment after arbitrary pairing]\label{lem:pairorient}
Let $2m$ iid uniform points on a Euclidean torus of volume $m$ be paired by any measurable rule, possibly depending on all their locations and additional data. Conditional on the entire paired cloud, select one vertex from each pair by independent fair coins. For each fixed $\sigma>0$ and sufficiently large $d$, the normalized expected $U^\sigma$ assignment cost of the selected $m$-point cloud to a fresh independent iid uniform $m$-point cloud has limsup at most
\begin{equation}\label{eq:pairorient}
 C_\sigma d^{20\sigma}.
\end{equation}
The bound is uniform over pairing rules; at fixed $d$ the entire sequence in $m$ is bounded uniformly in the pairing. The conclusion also holds for the unchosen cloud, and conditionally on external data for which the full $2m$-point cloud is iid. The fresh source group must not be used in the pairing or orientations.
\end{lemma}
The conditional mean of a sum over the chosen cloud is half the corresponding sum over the full iid cloud. This is the essential input to Lemma~\ref{lem:pairorient}. Independence of the coins gives quantitative moment estimates even for a nonlocal pairing.

\subsection{A path forest with separately controlled defects}
Use the full polynomial-range parameters of Theorem~\ref{thm:quadratic} and Table~\ref{tab:quadraticparams}: $h=\lceil d^{\kappa_h}\rceil$, $\epsilon=d^{-{\kappa_\epsilon}}$, $\beta/2<{\kappa_h}<1$, $\beta<{\kappa_\epsilon}<2{\kappa_h}$, and fixed $0<\sigma<1$. Put $p=dr$, $b=1-\epsilon$. In the intensity-$b$ Poisson base, take the averaged-log partial $2$-factor of Section~\ref{sec:avgupper}, including its forced isolation of vertices marked with probability $d^{-2}$. Its centered cost per full vertex is bounded by $a_{1,2}r+a_{2,2}r^2+o(r^2)$, and its deficit density is $O(h^{-2}\log(2h)+d^{-2})=o(\epsilon)$.

Independently delete each selected edge with probability $\delta=d^{-2}$, using the rank-indexed independent edge marks of Lemma~\ref{lem:paths}. Call the new graph $H_0$. Its additional mean degree deficit is at most $2\delta$ per base vertex. The increase in centered cost is $O(r\delta)=o(r^2)$: the negative part of $U^r-1$ is at most $r(-\log U)_+$ and the raw-min negative-log tail has uniformly bounded mean. Independence of the cuts from the original graph justifies the factor $\delta$.

Set $J=\lceil d^4\rceil$. Delete all edges of every component of $H_0$ with more than $J$ vertices, and of every remaining cycle. The resulting graph $H_1$ is a path forest, including isolated vertices. Conditional on the pre-cut graph, the probability of a surviving component of size greater than $J$ at a root is bounded by $2(1-\delta)^{\lfloor J/2\rfloor}=O(e^{-c d^2})$. Any remaining short cycle is a short cycle of the original selected graph, so Proposition~\ref{prop:selective} bounds its Palm probability by $O(e^{-cd})$. The increase in centered cost from deleting these exceptional components is exponentially small times $r$, by Cauchy--Schwarz and the exponential raw-min log tail. Thus the centered bound for the core is unchanged at quadratic accuracy.

The exceptional deletion test may have polynomial depth, much larger than $2h+O(1)$. To preserve the hypotheses of the sharp assignment estimate for the ordinary defects, use the four separate layers
\[
 D_j=\{v:2-\deg_{H_0}(v)\ge j\},\qquad
 E_j=\{v:\deg_{H_0}(v)-\deg_{H_1}(v)\ge j\},\quad j=1,2.
\]
Their combined incidence count at each vertex is exactly $2-\deg_{H_1}(v)$. Figure~\ref{fig:two-defects} illustrates why the two kinds of defect must be recorded separately. The $D_j$ have total intensity $o(\epsilon)$, retention at least $d^{-2}$ in the base, and the original graph locality up to a fixed number of extra hops. They satisfy Theorem~\ref{thm:uniformthin} after exact dilation of the base to unit intensity. The $E_j$ have intensity $O(e^{-cd})$ and a deterministic metric radius $\ell\le C(J+2h+1)R=\poly(d)$ (using the base-intensity cutoff radius). They need not meet the sublinear graph-depth condition. Lemma~\ref{lem:rarecoarse} at the actual power $p=dr$ applies to them, since $p\log d=O(d^{1-\alpha}\log d)=o(d)$. Their entire nonnegative attachment cost is exponentially small, including when $p$ tends to zero. This separation is essential to the proof.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
 \node[anchor=east,align=right] at (0,0) {$H_0$\\after independent cuts};
 \node[anchor=east,align=right] at (0,-2.05) {$H_1$\\after exceptional deletion};
 \foreach \y in {0,-2.05}{
  \draw[inkblue,thick] (.6,\y)--(1.35,\y+.32)--(2.1,\y)--(2.85,\y+.32);
  \foreach \x/\z in {.6/0,1.35/.32,2.1/0,2.85/.32}{\fill[inkblue] (\x,\y+\z) circle (2.6pt);}
  \foreach \x/\z in {4.0/0,4.7/.55,5.5/.2,5.05/-.5}{\fill[inkred] (\x,\y+\z) circle (2.6pt);}
  \draw[inkblue,thick,dashed] (.6,\y)--(.24,\y-.3);\draw[inkblue,thick,dashed] (2.85,\y+.32)--(3.2,\y+.62);
 }
 \draw[inkred,thick] (4,0)--(4.7,.55)--(5.5,.2)--(5.05,-.5)--cycle;
 \draw[inkred,densely dotted] (4,-2.05)--(4.7,-1.5)--(5.5,-1.85)--(5.05,-2.55)--cycle;
 \foreach \x/\z in {4/0,4.7/.55,5.5/.2,5.05/-.5}{
  \draw[inkred,thick,dashed] (\x,-2.05+\z)--++(-.22,.19);
  \draw[inkred,thick,dashed] (\x,-2.05+\z)--++(.22,-.19);
 }
 \node[inkblue,font=\footnotesize,anchor=north,align=center] at (1.75,-2.9) {ordinary deficits\\(here $D_1$)};
 \node[inkred,font=\footnotesize,anchor=north,align=center] at (4.8,-2.9) {exceptional deficits\\$E_1,E_2$};
\end{tikzpicture}
\caption{Two different sources of missing degree. A path already has two missing incidences in $H_0$ (blue dashed ends); they remain ordinary defects in $H_1$. Deleting a short surviving cycle (inkred) creates two new missing incidences at each of its vertices. The same exceptional deletion rule also applies to overly long components. Every missing incidence is counted once, and the rare exceptional layer need not satisfy the small graph-depth hypothesis of the sharp comparison theorem.}\label{fig:two-defects}
\end{figure}

\begin{lemma}[Five-group path completion]\label{lem:fivegroups}
Condition on an initial base path forest with $n$ components, including singleton paths, and on the number of reserve labels. Suppose $m\ge n$, $m\ge1$, and the reserve comprises $2m$ iid points $A$, $m$ iid points each in $B,C$, $m$ iid bridge points, and at most four extras, all independent of the base. Suppose the $2n$ missing incidences of the forest can be assigned to distinct designated labels of $A$ (in any prescribed incidence layers). Then all vertices can be joined in a single simple Hamiltonian cycle, using these attachments, one ordinary assignment of size $m-n$, two assignments between randomly oriented halves of $A$ and fresh iid groups of size $m$, two ordinary assignments of size $\lfloor m/2^j\rfloor$ at each positive bridge stage, and at most $2\operatorname{popcount}(m)+4$ terminal edges. The outer endpoint clouds after the two orientation assignments have iid marginal laws conditional on the initial base and counts, regardless of the geometry-dependent pairing.
\end{lemma}
\begin{proof}
Attach both missing incidences of each path to distinct labels among the first $2n$ points of $A$. A singleton receives two different neighbors, and multiple layers at one vertex use disjoint labels. Pair the unused $2(m-n)$ labels by an assignment between two equal groups. There are exactly $m$ disjoint nontrivial paths with endpoint set $A$. Their pairing is allowed to use all $A$ locations and the base, but not the locations in $B,C$ or the bridge pool.

Orient the paths using independent fair coins. Assign their starting endpoints to $B$ and their ending endpoints to $C$. Concatenating the edges gives $m$ longer paths with left and right endpoint clouds precisely $B,C$. Each is an unordered iid sample conditional on the initial base and counts, even though the pairing is a function of both sets. Apply Lemma~\ref{lem:bridges}: independently permuting paths selects uniform subsets of each endpoint cloud, and each new bridge group is independent of the past. This costs two assignments at each positive size $s_j=\lfloor m/2^j\rfloor$. The bridge pool uses $\sum_{j\ge1}s_j=m-\operatorname{popcount}(m)$ vertices; the remaining paths and unused bridge vertices number $\operatorname{popcount}(m)$ each. Treat unused vertices as singleton paths, include the extras, and concatenate all components into a cycle, using at most $2\operatorname{popcount}(m)+4$ edges. The original paths are disjoint and nontrivial and at least one unused bridge remains, so the final cycle is simple. Figure~\ref{fig:fivereserves} illustrates the endpoint laws.
\end{proof}

\subsection{The five reserve groups and the centered budget}
\begin{proof}[Proof of Theorem~\ref{thm:quadtour}]
The lower bound follows from Theorem~\ref{thm:quadratic} for $2$-factors. For the upper bound use the base and path forest just constructed. As in Section~\ref{sec:avgupper}, take the first $M_{\rm base}\sim\Pois(bN)$ vertices of an infinite iid list for the Poisson base, independently of the list. The full sample is always its first $N$ vertices. Let $n_N$ be the number of paths of $H_1$; $2n_N$ is the total missing incidence count. At fixed $d$, each of the four layer counts has variance $O_d(N)$ by deterministic metric locality and the Poisson box argument, hence so does $n_N$. The total limiting incidence intensity is $o(\epsilon)$. With $R_N=N-M_{\rm base}$ the event
\[
 \mathcal G=\{R_N\ge\epsilon N/2,\quad n_N\le\lfloor R_N/5\rfloor\}
\]
has complement probability $O_d(N^{-1})$ for sufficiently large $d$ by strict slack. On failure take any tour, costing $O_d(N^{r-1})$ per vertex in expectation on that event, which vanishes for fixed $d$ and $r<1$. The signed centered core restriction loses $o_N(1)$ by Cauchy--Schwarz, since its absolute cost is bounded by a fixed-$d$ multiple of $M_{\rm base}$.

On success take $m=\lfloor R_N/5\rfloor$ and use Lemma~\ref{lem:fivegroups}. The groups are designated by labels and base counts only, before inspecting any reserve locations. Attach the four deficit layers to disjoint subsets of the first $2n_N$ labels of $A$. For $D_j$ minimize $U^\sigma$, for $E_j$ minimize $U^r$. Use $U^\sigma$ for the unused-$A$ pairing, the two orientation extensions, and the bridge assignments. Conditional Xu bounds the nonnegative attachment costs even after restriction to success. Lemma~\ref{lem:pairorient} applies to each orientation assignment conditional on the initial base and counts, and the ordinary iid assignment estimate applies at every bridge stage. The terminal edges cost $O_d(N^{r-1}(1+\log N))=o_N(1)$ per full vertex.

The completed graph has exactly $N$ edges, so its baseline cost is exactly one per vertex; we now charge every edge its centered cost $U^r-1$. The core bound (including the sparse cuts and exceptional deletions) has already been proved in original coordinates, with the $O(r\epsilon)$ dilation term as in Section~\ref{sec:avgupper}. For assignments other than the two orientation extensions and exceptional attachments, use~\eqref{eq:centeredassignment}. For an ordinary group of limiting fraction $f$ its annealed expected $\sigma$-cost per full vertex is at most $C f^{1-\sigma}$; for the main layers the same follows from the uniform thinning comparison. The mass $f_N$ of the finite annealed edge-count measure restricted to success, normalized by $N$, tends to $f$. Jensen is applied to this finite measure before passing to the limit. The orientation assignments instead have expected $\sigma$-cost at most $C_\sigma d^{20\sigma}f^{1-\sigma}$ after dilation and the inner limit, by Lemma~\ref{lem:pairorient}. Its fixed-$d$ bound uniform over group sizes and pairings justifies averaging over the base-measurable random $m$. In this case $f=\epsilon/5$, so the centered cost is bounded by
\[
 f\big[\exp\{r(20\log d+\sigma^{-1}\log C_\sigma-\log f)\}-1\big]
 =O_\sigma(r\epsilon\log d)=o(r^2).
\]
Here $r\log d=o(1)$ and ${\kappa_\epsilon}>\beta$. For the exceptional assignments we bound the centered cost by the full power cost at $r$, which is $O(e^{-cd})=o(r^2)$ by~\eqref{eq:rarecoarse}. Table~\ref{tab:tourbudget} summarizes these three bounds. For the infinitely many possible bridge stages the fractions are $f_j=\epsilon/(5\cdot2^j)$, with two assignments per stage. The sum of $f_j^{1-r}(1+|\log f_j|)$ is $O(\epsilon^{1-r}(1+|\log\epsilon|))$ uniformly for $r\le1/2$, by the geometric series and its first moment. In particular the ordinary assignments, including all bridges, cost $O(r\epsilon\log d)=o(r^2)$ in centered units. To justify the infinite sum, truncate the stages at $j\le j_0$ at fixed $d$, using the fixed-$d$ bounded ordinary assignment sequence, Hölder, and the edge mass to bound the absolute centered tail by a convergent geometric series in $2^{-j(1-r)}$ and $2^{-j}$. Send $j_0$ to infinity after the sample-size limit and before increasing $d$. There is no requirement of a dimension-uniform finite-size assignment bound. Thus all three kinds of reserve cost contribute $o(r^2)$, as do the failure and terminal terms in the inner limit. Adding the baseline proves~\eqref{eq:quadtour}. Subtracting the quadratic lower bound for $2$-factors from the upper bound for tours gives~\eqref{eq:quadgap}, since the finite-sample difference is nonnegative.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
 \node[flow,text width=3.5cm] (core) at (0,2.45) {Base path forest\\ordinary and exceptional\\incidence layers};
 \node[flow,text width=4.5cm] (a) at (5.5,2.45) {$A$: $2m$ iid endpoints\\after attachments and pairing};
 \draw[link] (core)--(a);
 \node at (5.5,1.35) {Independent orientation coins};\draw[link] (a.south)--(5.5,1.65);
 \foreach \y in {.72,-.05}{
  \draw[inkblue,thick,-{Latex[length=2mm]}] (4.4,\y)--(6.6,\y);
  \fill[inkblue] (4.4,\y) circle(2.5pt);\fill[inkblue] (6.6,\y) circle(2.5pt);
  \fill[inkred] (2.5,\y) circle(3pt);\fill[inkred] (8.5,\y) circle(3pt);
  \draw[inkred,thick,dashed] (2.5,\y)--(4.4,\y) (6.6,\y)--(8.5,\y);}
 \node[align=center] at (2.5,1.08) {$B$: $m$ iid};\node[align=center] at (8.5,1.08) {$C$: $m$ iid};
 \node[align=center,font=\footnotesize] at (5.5,-.65) {Paired selections of $A$: not iid};
 \node[flow,text width=4.4cm] (br) at (5.5,-2.0) {$m$ fresh bridge vertices\\hierarchical merging and closure};
 \draw[link] (2.5,-.35)--(2.5,-2)--(br.west);\draw[link] (8.5,-.35)--(8.5,-2)--(br.east);
\end{tikzpicture}
\caption{The reserve contains $5m$ points (and at most four extra vertices). The two dashed extension assignments restore genuine iid outer endpoint marginals, permitting the independent-bridge hierarchy.}\label{fig:fivereserves}
\end{figure}
\begin{table}[htbp]\centering\small
\begin{tabular}{p{.28\linewidth}p{.32\linewidth}p{.30\linewidth}}
\toprule Assignment type & Input bound & Total centered upper cost \\\midrule
Main layers, reserve pairs, bridges & $C f^{1-\sigma}$ at $\sigma$ & $O(r\epsilon\log d)$ \\
Two orientation extensions & $C_\sigma d^{20\sigma} f^{1-\sigma}$ at $\sigma$ & $O(r\epsilon\log d)$ \\
Exceptional layers & Coarse bound~\eqref{eq:rarecoarse} at $r$ & $O(e^{-cd})$ \\
\bottomrule
\end{tabular}
\caption{The centered connectivity budget, with $f$ denoting a limiting group fraction. All three terms are $o(r^2)$ throughout the polynomial-ratio range.}\label{tab:tourbudget}
\end{table}

\section{Proof of the semidiscrete comparison}\label{sec:transport}
We now prove Theorem~\ref{thm:thin}. By dilation we may work at retained intensity one. The target points $Y_i$ have independent exponential appetites $E_i$; the exact mass needed at each target is prescribed. Our source must be uniform, with density $\theta=V^{-1}\sum_i E_i$. Directly assigning all source mass at once would obscure the effect of the dependent target cloud. Instead we construct an intermediate plan, then correct its source.

There are three stages.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
 \item A local price competition assigns points of the continuum to nearby targets, almost calibrating the volume of each cell to its appetite. Clip each cell's assigned mass so that it never exceeds its appetite. The mean missing mass $m$ is exponentially small in $d$.
 \item Exchange capacity on a larger ball around each target. This fills the appetites \emph{exactly}, at the cost of a small error in the source density $\rho$. The new edges go directly to their own targets; we never compose two long geometric edges.
 \item Move the uniform source $\theta\,\dd x$ to $\rho\,\dd x$ by a small continuous current, then glue to the target-exact plan. This gives an admissible transport between the original marginals.
\end{enumerate}
The next sections establish these statements in order. For orientation, suppress polynomial factors in $d$. Calibration gives $m\lesssim e^{-\kappa d}$. We average over balls of volume $v=d^4e^{c_0d}$, with $rc_0<\kappa/2$. The cost of the new direct edges is of order $v^r m^{1-1/p}$, which is exponentially small; centered fluctuations on those same balls are of order $v^{-1/2}$ even in $L^p$. Thus the small exceptional mass pays for using a large ball, while the large volume suppresses density fluctuations. A current converts the remaining density error into an exponentially small correction in the $p$th-root scale. This is why the construction works for any fixed $r>0$, without paying a fixed factor raised to $p=rd$.

\subsection{Capacity-one prices and their calibration}\label{sec:prices}
Here $K=1$ and the exact-degree lower cap is $-A$. The local law determines a price as a monotone function of the target appetite. A larger appetite should attract a larger cell; the formula below makes that statement quantitative. Set $\lambda=L^r$, $A=\lambda/2$, and use the bounded law of Proposition~\ref{prop:unique}. Write
\[
 \begin{gathered}
 F(t)=\PP(X\ge t)=e^{-G(t)},\qquad G(t)=\E(t+X)_+^q,\qquad -A\le t\le A,\\
 K_\lambda=G(A),\quad \rho_\lambda=e^{-K_\lambda},\quad
 h_\lambda(e)=G^{-1}(e\wedge K_\lambda).
 \end{gathered}
\]
The function $G$ is strictly increasing on $[-A,A]$ with $G(-A)=0$. When $E\sim\operatorname{Exp}(1)$, $h_\lambda(E)$ has law $X$: it is the quantile parametrization by the exponential log-survival, with a plateau at the upper cap. Extend $F$ by one below $-A$ and zero above $A$.

Consider a rate-one volume Poisson process with independent exponential appetites. Select the real index minimizing $U_i^r-h_\lambda(E_i)$ if this minimum is below $A$, and a dummy of reduced cost $A$ otherwise. Its minimum including the dummy has law $X$ by the Poisson void formula, and the dummy probability is $\rho_\lambda$. By insertion of one Poisson arrival, the real selected mark density at $e$ is $e^{-e}M_\lambda(e)\dd e$, where
\begin{equation}\label{eq:calibration}
 M_\lambda(e)=\int_0^L F(u^r-h_\lambda(e))\ind_{\{u^r-h_\lambda(e)<A\}}\dd u
 =G(h_\lambda(e))=e\wedge K_\lambda.
\end{equation}
Indeed the integration ends at $(A+h_\lambda(e))^q\le L$. Conditioning on an independent $X$ and integrating $\ind_{\{u^r<h_\lambda(e)+X\}}$ gives $(h_\lambda(e)+X)_+^q$; this is the second equality.

The upper endpoint is a null radial value, even when $X$ has a cap atom. All integrals are finite; for $q<1$ no negative power of zero is needed in this layer-cake argument. The expected real-edge cost (zero for a dummy selection) is
\begin{equation}\label{eq:edgecost}
 E_{q,\lambda}=\frac{q}{q+1}\E(X+X')_+^{q+1}=qJ,\qquad
 J=\int_{-A}^A F(t)G(t)\dd t.
\end{equation}
The first equality follows from the same Mecke calculation with the factor $u^r$; the second follows by integrating the survival of $X$ against $q(t+X')_+^q$ conditional on $X'$. The capacity-one local value thus satisfies
\begin{equation}\label{eq:trial}
 2D_{\lambda,1}^{(-A)}(r)=E_{q,\lambda}+\lambda\rho_\lambda.
\end{equation}

We bound this value directly, without importing an all-ratio random-link matching theorem. For prices $h\le A$ with $\E E|h(E)|<\infty$, put
\[
 \Phi_\lambda(h)=\E\min\{A,\inf_i(U_i^r-h(E_i))\}+\E[E h(E)].
\]
Evaluate the minimum on the real/dummy choice made with $h_\lambda$. Formula~\eqref{eq:calibration} gives
\[
 \Phi_\lambda(h)\le E_{q,\lambda}+A\rho_\lambda+\E[(E-K_\lambda)_+ h(E)]
 \le E_{q,\lambda}+\lambda\rho_\lambda.
\]
Equality holds for $h=h_\lambda$, which is constant $A$ on $[K_\lambda,\infty)$.

Another useful competitor is the index minimizing $U_i/E_i$. Under $(u,e)\mapsto(u/e,e)$ the intensity $\dd u\,e^{-e}\dd e$ becomes $\dd v\,e e^{-e}\dd e$. The first ratio is therefore exponential of mean one and independent of the selected size-biased Gamma$(2,1)$ mark. Evaluating the minimum at this index (which need not satisfy the cap) cancels the price contribution. This gives
\begin{equation}\label{eq:gamma}
 0\le E_{q,\lambda}\le 2D_{\lambda,1}^{(-A)}(r)
 =\Phi_\lambda(h_\lambda)\le \Gamma(1+r)\Gamma(2+r)=:\Upsilon(r).
\end{equation}
The expression $2D_{\lambda,1}^{(-A)}$ is nondecreasing by Proposition~\ref{prop:diluted} and the finite optimization penalty monotonicity. It is positive for any positive cutoff because the deficit has positive probability. Hence its supremum $\Cstar(r)$ is a finite positive limit.

The cap probability admits a bound independent of the ratio. This follows directly from the survival equation, without any information about the moments of $X$ or the uncapped law.
\begin{lemma}[Universal cap saturation]\label{lem:uniformsaturation}
For every $r>0$ and $L\ge1$, with $\lambda=L^r$, the capacity-one capped law satisfies
\[
 K_\lambda\ge c_*\sqrt L,\qquad c_*e^{c_*}=1,\quad c_*>0.
\]
In particular $\rho_\lambda\le\exp(-e^{-1}\sqrt L)$. At fixed $r>0$, as $L\to\infty$, one has $\lambda\rho_\lambda\to0$ and $E_{q,\lambda}\to\Cstar(r)$.
\end{lemma}
\begin{proof}
Put $u=\sqrt\lambda\ge1$ and choose the test price $t_0=u-A\in(-A,A]$. For every $x\in[-A,A]$,
\[
 (t_0+x)_+\le u^{-1}(A+x)_+,
\]
since $A=u^2/2$ gives $u^{-1}(A+x)-(t_0+x)=(1-u^{-1})(A-x)\ge0$, and $A+x\ge0$. Raising to $q=1/r$ and integrating gives $G(t_0)\le u^{-q}K_\lambda=K_\lambda/\sqrt L$. On $\{X\ge t_0\}$ one has $A+X\ge u$, so $K_\lambda=\E(A+X)^q\ge u^q\PP(X\ge t_0)$. The survival formula $F(t_0)=e^{-G(t_0)}$ holds also when $t_0=A$ (that is, $L=1$), where it is the cap atom. Hence
\[
 K_\lambda\ge \sqrt L\,F(t_0)=\sqrt L\,e^{-G(t_0)}
 \ge\sqrt L\,e^{-K_\lambda/\sqrt L}.
\]
Thus $z=K_\lambda/\sqrt L$ satisfies $ze^z\ge1$, yielding the stated bound. Since $c_*>e^{-1}$ and $\lambda=L^r$, the last assertions follow from~\eqref{eq:trial} and the definition of $\Cstar$.
\end{proof}

The constant $\Cstar$ is defined here through the capped local problem, without reference to any matching model. It is nevertheless the classical random-link assignment constant. Following~\cite{BipartiteCompanion}, write $\beta_{\rm bip}(q)$ for the limiting cost per matched pair of the random bipartite assignment problem in pseudo-dimension $q$ (Aldous~\cite{Aldous} for $q=1$, W\"astlund~\cite{Wastlund} for $q\ge1$, Larsson~\cite{Larsson} for $0<q<1$), and $\mathcal C(r)=\beta_{\rm bip}(1/r)$.
\begin{proposition}[Identification of the capacity-one constant]\label{prop:bridge}
For every $r>0$, with $q=1/r$,
\[
 \mathcal C(r)=\Cstar(r)=2F_1(r)=\lim_{\lambda\to\infty}E_{q,\lambda}.
\]
\end{proposition}
\begin{proof}
Since $\lambda\mapsto2D_{\lambda,1}^{(-A)}(r)$ is nondecreasing, its supremum~\eqref{eq:Cstar} is its limit, which is $2F_1(r)$ by definition; Lemma~\ref{lem:uniformsaturation} identifies it with $\lim_\lambda E_{q,\lambda}$. For $k=1$ and lower cap $-A$, the recursion~\eqref{eq:rde} reads $X\stackrel{\rm law}=\min\{A,\max(-A,\min_i(U_i^r-X_i))\}$, and the Poisson void formula shows that its survival function satisfies $-\log\PP(X\ge t)=\E(t+X)_+^q$ for $-A\le t\le A$. This is the capped valuation with cutoff $\lambda$ of~\cite[Section~2.2]{BipartiteCompanion}, whose law is unique (Proposition~\ref{prop:unique}), and $E_{q,\lambda}$ in~\eqref{eq:edgecost} is the participating-edge cost defined there. By~\cite[Proposition~4.5]{BipartiteCompanion}, $\lim_{\lambda\to\infty}E_{q,\lambda}=\beta_{\rm bip}(q)$ for every $q>0$. That proposition combines the monotone trial value with the cutoff limit $\limsup_\lambda E_{q,\lambda}=\beta_{\rm bip}(q)$, which is W\"astlund's~\cite{Wastlund} for $q\ge1$ and Larsson's~\cite{Larsson} for $0<q<1$.
\end{proof}
The identification concerns the limiting constants only. In particular the bipartite comparison of~\cite{BipartiteCompanion} gives no exponential comparison between the one-cloud geometric costs of this paper and their mean-field values. Combined with Theorem~\ref{thm:mfexp} at $k=1$, it gives $\mathcal C(r)=\sum_{j=0}^Ja_{j,1}r^j+O_J(r^{J+1})$ for every $J$. The per-pair normalization removes the factor $1/2$ of the per-vertex value $F_1$, so the coefficients $c_j$ of $\mathcal C$ in~\cite[Theorem~2.4]{BipartiteCompanion} are the per-edge coefficients: $c_j=a_{j,1}$. In particular $c_1=a_{1,1}=1-2\gammaEuler$ and $c_2=a_{2,1}=\pi^2/6+2\gammaEuler^2-2\gammaEuler$.

\subsection{Cavity cells of the thinned cloud}\label{sec:cells}
Dilate the original torus and the point process by $t_d^{1/d}$ so that the retained intensity is one, with base intensity $b_d=b/t_d$. Since the limiting retention probability is positive, $b_d$ ranges in a compact subinterval of $(0,\infty)$ for large $d$. In these coordinates the thinning still has a fixed hop depth and a bounded volume cutoff: evaluate its decision on inverse-rescaled edge labels. Let $L=d^4$, $\lambda=L^r$, and choose $R$ with $\omega_d R^d=L$. A winning cell $C_i$ consists of points $x$ for which $c(x,Y_i)-h_\lambda(E_i)$ is below the dummy $A$ and is the smallest real reduced cost. Use fixed auxiliary continuous tie marks throughout all comparisons. Every cell lies in $B_R(Y_i)$; denote its volume by $m_i$. The cells are disjoint up to the fixed tie convention.

We claim that the cell volume is almost calibrated to its own appetite even though the retained cloud is dependent. To prove a second-moment bound for a random cell, sample two independent uniform probes in its cutoff ball. Conditional on the cell, the probability of one win is its volume fraction, and the probability of two wins is the square of that fraction. The coupling in Figure~\ref{fig:probes} lets us calculate these probabilities without requiring actual independence of the cell's competitors. Let $\delta_d$ and $\delta_{\rm tree}$ be the base-Palm retention probabilities in these coordinates. The one-root coupling gives
\[
 |\delta_d-\delta_{\rm tree}|\le\poly(1+L)\chi^d,\qquad b_d\delta_d=1.
\]
In the ideal one- or two-probe exploration of Lemma~\ref{lem:explore}, erase the artificial vertices and links before evaluating retention. The real root and each distinct real competitor then live in independent real rooted components. Their retention decisions are independent and have probability $\delta_{\rm tree}$.

In particular the artificial incoming radial label to a competitor is independent of its own retention. In each probe the retained competitor volume process is thus Poisson of intensity $b_d\delta_{\rm tree}$; couple it to intensity one on $[0,L]$ by Poisson thinning or superposition, with failure probability at most $L|b_d\delta_{\rm tree}-1|$. The root's appetite is independent throughout.

Now condition on actual root retention. Comparing the numerators and denominators of the conditional expectations of bounded tests costs at most a constant times the joint mismatch probability divided by the positive lower bound for $\delta_d$. The ideal root retention is independent of both ideal competitor races and probe displacements. Each ideal winning probability is $(e\wedge K_\lambda)/L$ by~\eqref{eq:calibration}, conditional on root appetite $e$, and the two tests are conditionally independent.

In the actual configuration the probes have iid uniform locations in $B_R(Y_i)$: the construction of the coupled Poisson process has the correct law for each prescribed probe position, so its marginal is independent of those positions. Their one- and two-win probabilities conditional on the configuration are $m_i/L$ and $(m_i/L)^2$. The preceding comparison gives the first two moments of $m_i$ to within polynomial-in-$L$ times $\chi^d$, uniformly in $e$. Combining them yields
\begin{equation}\label{eq:cell}
 \E[(m_i-(e\wedge K_\lambda))^2\mid\text{retained Palm root}, E_i=e]
 \le\poly(1+L)\chi^d.
\end{equation}
Only the ideal races, integrated over the probes, need to be independent; this is why the graph-local thinning can be dependent.

\paragraph{The unthinned case.} The ordinary assignment estimate does not need the preceding artificial-probe coupling for dependent retentions. For a unit-intensity Poisson process with fixed planted appetite $e$, the expected cell volume is exactly $e\wedge K_\lambda$ by the radial identity~\eqref{eq:calibration}. To bound its variance, consider the two probes $x,y$ in the planted ball. Their winning events are void events for forbidden marked competitor sets $\mathcal F_x,\mathcal F_y$; if the planted edge is ineligible the corresponding indicator vanishes. The Poisson void formula bounds the covariance in absolute value by the intensity of $\mathcal F_x\cap\mathcal F_y$, which is at most $|B_R(x)\cap B_R(y)|$. The integral of this overlap over $x,y\in B_R(Y_i)$ equals $L^3$ times the probability that a sum of three independent signed uniform $B_R$ increments lies in $B_R$. By~\eqref{eq:young} it is at most $L^3\chi^d$. Thus~\eqref{eq:cell} holds directly. At an unplanted observation center the price race has the exact ideal law. With the trivial rule, the moment and current arguments below now give~\eqref{eq:binom} without the dependent-probe part of Lemma~\ref{lem:explore}. This isolates the particular assignment input needed in the spanning-tree argument.

Retain from each cell the fraction
\begin{equation}\label{eq:cores}
 \begin{gathered}
 g_i=\min(1,E_i/m_i),\quad Q_i=g_i\ind_{C_i}\dd x,\quad
 \nu_i=\min(E_i,m_i),\quad \zeta_i=E_i-\nu_i,\\
 \nu=\sum_i\nu_i\delta_{Y_i},\quad \zeta=\sum_i\zeta_i\delta_{Y_i},\quad
 f_{\rm res}(x)=1-\sum_i g_i\ind_{C_i}(x),\quad \mu=f_{\rm res}\dd x.
 \end{gathered}
\end{equation}
Use $g_i=1$ for zero-volume cells. The measure $Q_i$ is the clipped source allocation for target $Y_i$; $f_{\rm res}$ is the unallocated source density. The intensity of the retained process is one and its appetites have mean one. Hence stationarity gives $m:=\E f_{\rm res}(0)=V^{-1}\E\zeta(\Omega_V)$ and $V^{-1}\E\nu(\Omega_V)=1-m$. Using $(E_i-m_i)_+\le (E_i-K_\lambda)_++|m_i-E_i\wedge K_\lambda|$ in the retained Palm law and~\eqref{eq:cell},
\[
 m\le\poly(L)\chi^{d/2}+e^{-K_\lambda}.
\]
The same coupling at an unplanted source observation transfers the untrimmed selector's expected cost with error at most $\lambda\poly(L)\chi^d$, since eligible edges have cost at most $\lambda$. Clipping only decreases the cost. Thus for some $\kappa>0$ and large $d$,
\begin{equation}\label{eq:corebound}
 m\le\poly(d)e^{-\kappa d},\qquad
 V^{-1}\E\sum_i\int c(x,Y_i)Q_i(\dd x)\le\Cstar(r)+\poly(d)e^{-\kappa d}.
\end{equation}
All these estimates hold for sufficiently large $V$ at fixed $d$; $\poly$ denotes a polynomial with constants depending on the fixed rule and $r$, not on the dimension. The polynomial may change from one line to the next.

\subsection{Exchange of capacity at the targets}\label{sec:exchange}
Clipping makes each individual allocation safe, but it leaves holes in the source and shortages at the targets. Filling the shortages alone would leave the density too uneven for a cheap final lift. We will withdraw a small fraction of each existing cell allocation and redistribute it in a target-centered way, while filling the missing appetites. The choice of withdrawal fraction ensures that every target mass is preserved exactly. The density identity that results is the reason for this particular exchange.

There is little exceptional mass in~\eqref{eq:corebound}, but moving it by an arbitrary spatial coupling would be too expensive at $p=rd$. The following identity is deterministic. Rather than moving a source cell, it redistributes the mass assigned to each target while maintaining its total appetite.
\begin{lemma}[Target-exact exchange]\label{lem:exchange}
Let $K$ (in this section, an averaging kernel) be a symmetric uniform probability density on a torus ball of radius $S$ and volume $v$. With~\eqref{eq:cores}, put $a_i=(K*f_{\rm res})(Y_i)$. Then
\begin{equation}\label{eq:exchange}
 \Pi_i=(1-a_i)Q_i+\nu_i f_{\rm res}(x)K(x-Y_i)\dd x+\zeta_i K(x-Y_i)\dd x
\end{equation}
is nonnegative and has mass $E_i$ exactly. The sum of the $\Pi_i$ has a density $\rho$ satisfying
\begin{equation}\label{eq:rhoid}
 \rho-1=f_{\rm res}(K*\nu-1)+K*\zeta-\sum_i a_i g_i\ind_{C_i}.
\end{equation}
The cost of assigning each $\Pi_i$ directly to $Y_i$ is at most
\begin{equation}\label{eq:exchangecost}
 \operatorname{Cost}(Q)+v^r\left[\zeta(\Omega_V)+\int_{\Omega_V}f_{\rm res}(K*\nu)\dd x\right].
\end{equation}
\end{lemma}
\begin{proof}
Since $0\le f_{\rm res}\le1$, we have $0\le a_i\le1$. By symmetry of the kernel the three terms of~\eqref{eq:exchange} have respective masses $(1-a_i)\nu_i$, $a_i\nu_i$, and $\zeta_i$, summing to $E_i$. Summing their densities and subtracting one yields~\eqref{eq:rhoid}. The retained core term only decreases cost, and the two new terms are supported within distance $S$ of the target itself, so their cost per unit mass is at most $v^r$; summing their masses gives~\eqref{eq:exchangecost}.
\end{proof}
For example, if a target has appetite $1.2$, retained mass $1$, and $a_i=0.15$, its new allocation consists of masses $0.85$, $0.15$, and $0.2$. We withdraw a fraction $0.15$ of the old allocation, replace it using the uncovered density in the averaging ball, and then fill the original deficit. The support of the two new measures is a ball centered on the target, not a convolution of its former cell. A convolution of a radius-$R$ cell by a radius-$S$ displacement would allow cost amplification $(1+R/S)^{rd}$. The exchange avoids this factor altogether. The price is that $\rho$ need not be exactly uniform.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[inkblue,dashed,thick] (0,0) circle (2.05);
 \fill[inkblue!20] (-1.25,-.6)--(-.6,.9)--(.5,.8)--(.85,-.45)--(-.3,-1.15)--cycle;
 \begin{scope}\clip (-1.25,-.6)--(-.6,.9)--(.5,.8)--(.85,-.45)--(-.3,-1.15)--cycle;
 \fill[pattern=north east lines,pattern color=inkblue!75] (-1.5,-1.3) rectangle (1,1.1);\end{scope}
 \fill[inkblue] (0,0) circle(3pt) node[below right]{$Y_i$};
 \draw[link] (-.7,.3)--(0,0);\draw[link] (.45,-.4)--(0,0);
 \foreach \x/\y in {1.5/.7,-1.4/1.1,.9/-1.45}{\fill[inkred!25] (\x,\y) circle(.23);\draw[-{Latex},inkred,thick,dashed] (\x,\y)--(0,0);}
 \draw[-{Latex},inkblue,thick,densely dotted] (1.1,-.9)--(0,0);
 \draw[-{Latex},inkblue,thick,densely dotted] (-.6,1.65)--(0,0);
 \node[inkblue] at (0,2.4){target-centered ball};
 \node[align=left,text width=5.8cm] at (5.4,1.05) {\textcolor{inkblue}{Retain:} $(1-a_i)Q_i$\\ old core, reduced proportionally.};
 \node[align=left,text width=5.8cm] at (5.4,-.08) {\textcolor{inkred}{Replace (dashed):} $\nu_i f_{\rm res}K(\cdot-Y_i)\dd x$\\ mass $a_i\nu_i$ from uncovered density.};
 \node[align=left,text width=5.8cm] at (5.4,-1.25) {\textcolor{inkblue}{Fill (dotted):} $\zeta_iK(\cdot-Y_i)\dd x$\\ uniformly spread original deficit.};
\end{tikzpicture}
\caption{The three terms of the exchange. Hatching represents a fractional withdrawal on the entire cell, not a spatially deleted subcell. Both new edge types go directly to the target inside its averaging ball.}\label{fig:exchange}
\end{figure}

\subsection{A nearly uniform source density}
The growing-order moment estimate used here is proved in Appendix~\ref{app:moments}. For any deterministic Borel set $B$ of volume $v\ge1$, any $h\ge2$, and the fields of~\eqref{eq:cores}, it gives
\begin{equation}\label{eq:moment}
 \left\|\frac{\xi(B)-\E\xi(B)}v\right\|_h\le\frac{\poly(h,1+L)}{\sqrt v},\qquad \xi\in\{\mu,\nu,\zeta\}.
\end{equation}
The polynomial's coefficients and degree depend only on the fixed graph-local rule and intensity bounds. Under a base Palm insertion, the same centered average has at most an additional $\poly(h,1+L)/v$ in its norm. The estimate uses paths of bounded-volume steps rather than the volume of a metric neighborhood of $H$ hops, and thus permits moment order $h=p=rd$ without an exponential dimensional loss.

Work in retained intensity-one coordinates. Choose a small $c_0>0$ with $rc_0<\kappa/2$ in~\eqref{eq:corebound}, and set
\[
 v=Le^{c_0d},\qquad S=e^{c_0}R,\qquad K=v^{-1}\ind_{B_S}.
\]
In the inner limit the ball is nonwrapping. The densities of the mean measures $\mu,\zeta,\nu$ are respectively $m,m,1-m$. Applying~\eqref{eq:moment} at order $p$ (at sufficiently large $d$, $p\ge2$) gives
\begin{equation}\label{eq:avg}
 \|K*f_{\rm res}(0)-m\|_p+\|K*\zeta(0)-m\|_p+\|K*\nu(0)-(1-m)\|_p\le\poly(d)v^{-1/2}.
\end{equation}
The first norm under the base Palm law has the additional $\poly(d)/v$. The final term of~\eqref{eq:rhoid} satisfies, using disjointness and Campbell over the base cloud,
\[
 \left\|\sum_i a_i g_i\ind_{C_i}\right\|_{L^p(\PP\otimes\dd x/V)}^p
 \le V^{-1}\E\sum_i m_i a_i^p
 \le b_d L\,\E^0[(K*f_{\rm res})(0)^p].
\]

The last expectation is under the base Palm law, not the retained Palm law. The factor $(b_d L)^{1/p}$ is harmless. By~\eqref{eq:corebound},~\eqref{eq:rhoid},~\eqref{eq:avg} and $0\le f_{\rm res}\le1$, there is $c_1>0$ such that
\begin{equation}\label{eq:rhobound}
 \|\rho-1\|_{L^p(\PP\otimes\dd x/V)}\le\poly(d)e^{-c_1d}.
\end{equation}

Exact target accounting gives $\fint\rho=\theta$ and $\E\rho(0)=1$.

All fields are stationary. The density $\rho(x)$ is a finite-range functional of the independent marked base process: candidate roots for a probe lie within $R$, a cell is determined by competitors within $2R$ of its root, their retention takes $H$ steps of radius $R_0$, and the convolution uses radius $S$. Composing these dependencies gives a deterministic Euclidean locality radius $\ell\le C_H(S+R+HR_0)$. Thus $\omega_d^{1/d}\ell$ is bounded independently of $d$ for this fixed rule and choice of $c_0$. This radius, rather than the volume of its ball, will enter the current estimate.

For cost control the exceptional mean mass is more useful than the centered averaging error. H\"older gives
\[
 V^{-1}\E\int f_{\rm res}(K*\nu)\dd x\le m^{1-1/p}\|K*\nu(0)\|_p
 \le m^{1-1/p}(1+o_d(1)).
\]
By~\eqref{eq:corebound}, $m^{1-1/p}\le\poly(d)e^{-\kappa d+O_r(1)}$. Multiplication by $v^r$ in~\eqref{eq:exchangecost} still gives an exponentially small term because $rc_0<\kappa/2$. Therefore
\begin{equation}\label{eq:refcost}
 \limsup_{V\to\infty}V^{-1}\E\operatorname{Cost}(\Pi)
 \le\Cstar(r)+\poly(d)e^{-c_2d}
\end{equation}
for some $c_2>0$.

This cost estimate uses the small exceptional mass to pay for the large averaging ball; the role of the high moments is to make the source density error small even in $L^p$. There is no restriction $r<1$ in this argument.

\subsection{A single current correction and lift}\label{sec:lift}
At this point the constructed plan has the correct discrete target marginal but its continuous source is $\rho\,\dd x$, not $\theta\,\dd x$. We know that the source density is close to uniform. The remaining step is to translate this density estimate into a short coupling between the two continuous measures, then compose it with the allocations $\Pi_i$. Figure~\ref{fig:lift} shows the two couplings and their common marginal.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
 \node[flow,text width=3.1cm,minimum height=1.25cm] (a) at (0,0) {Uniform source\\$\theta\,\dd x$};
 \node[flow,text width=3.1cm,minimum height=1.25cm] (b) at (4.65,0) {Intermediate source\\$\rho\,\dd x$};
 \node[flow,text width=3.1cm,minimum height=1.25cm] (c) at (9.3,0) {Exact targets\\$\sum_i E_i\delta_{Y_i}$};
 \draw[link] (a)--(b);
 \node[anchor=south,font=\footnotesize,align=center] at (2.325,.78) {current correction};
 \draw[link] (b)--(c);
 \node[anchor=south,font=\footnotesize,align=center] at (6.975,.78) {reference allocations};
 \draw[inkblue,thick,-{Latex[length=2mm]}] (a.south) -- ++(0,-.65) -| (c.south);
 \node[fill=white,inner sep=2pt,font=\footnotesize] at (4.65,-1.28) {glued coupling, exact marginals};
 \node[anchor=north,align=center,font=\footnotesize] at (4.65,-1.63) {$\operatorname{Cost}^{1/p}\ \le\ \text{small correction root}+\text{reference cost root}$};
\end{tikzpicture}
\caption{The last step of semidiscrete transport. The exchange has already filled every target appetite. A continuous correction changes only the source marginal; the two plans are glued at $\rho\,\dd x$ by density ratios. The inequality for $p\ge1$ is used in the annealed finite-mass norm, avoiding a fixed triangle factor raised to $p$. For $p<1$ the uniform version uses subadditivity instead.}\label{fig:lift}
\end{figure}

Appendix~\ref{app:flux} constructs for a stationary $\ell$-local field $\rho$ a current $J$ with $\operatorname{div}J=\rho-\fint\rho$, satisfying for $d\ge3$, $p\ge2$, $T\ge640\ell$
\begin{equation}\label{eq:flux}
 \|J\|_p\le Cp\sqrt d\,\ell A_0+C_{d,p}T(\ell/T)^{d/2}A_0,
 \qquad A_0=\|\rho(0)-\E\rho(0)\|_p.
\end{equation}
Here field norms are with respect to $\PP\otimes\dd x/V$ and the leading constant is numerical. From~\eqref{eq:rhobound}, taking $V\to\infty$ at fixed $d$, we obtain
\[
 \limsup_{V\to\infty}\omega_d^{1/d}\|J\|_p\le\poly(d)e^{-c_1d}.
\]
Only one continuous transport is needed to correct the density. On $\{\theta\ge1/2\}$, let $t(s)=1-(1-s)^p$ and consider $\rho_s=(1-t(s))\theta+t(s)\rho$, $j_s=-t'(s)J$. This pair satisfies the continuity equation. As $\rho_s\ge(1-s)^p\theta$ and $|t'(s)|^p/(1-s)^{p(p-1)}=p^p$, the dynamic transport inequality~\cite{BB,AGS} yields
\begin{equation}\label{eq:dynamic}
 \OT_{\operatorname{dist}^p}(\theta\dd x,\rho\dd x)^{1/p}
 \le p\,\theta^{-(p-1)/p}\|J\|_{L^p(\dd x)}.
\end{equation}

The interpolation may reach a density with zeros; the action is nonetheless finite by the displayed estimate and the weak dynamic formulation. Alternatively smooth the two densities and the current in space, use the same estimate, and pass to the endpoint by compactness of couplings on the torus.

The common finite mass can be normalized to one, with the normalization canceling from the inequality.

Glue a continuous coupling from $\theta\dd x$ to $\rho\dd x$ to the label-specific allocations $\Pi_i$ by their density ratios relative to $\rho$. Where $\rho=0$ the ratios can be arbitrary, since the second marginal gives zero mass there. Measurable optimal couplings on the compact torus can be chosen by the standard measurable selection for compact minimizers, or measurable approximating couplings suffice.

The lifted plan has the exact target appetites. Apply the distance triangle inequality and then Minkowski in the joint finite-mass coupling, including expectation and division by $V$. On the good event the normalized $p$th-root cost is at most the sum of the reference root cost and the normalized root cost in~\eqref{eq:dynamic}, with the factor $\omega_d^{1/d}$ for volume normalization. This avoids a fixed $2^p$ factor.

On $\{\theta<1/2\}$ use the finite-mass product coupling, with zero cost if there are no targets. Its normalized cost per volume is at most $C_{d,p}\theta V^r$. The sum $\nu+\zeta$ is the total appetite measure. By~\eqref{eq:moment} on the entire torus at any fixed even order $2s$, $\PP(\theta<1/2)=O_{d,s}(V^{-s})$. Its expected cost contribution vanishes for $s>r$. Combining~\eqref{eq:refcost} and~\eqref{eq:dynamic} yields
\[
 \limsup_{V\to\infty}V^{-1}\E\OT_c\left(\theta\dd x,\sum_iE_i\delta_{Y_i}\right)
 \le\left[(\Cstar(r)+\poly(d)e^{-c_2d})^{1/p}+\poly(d)e^{-c_1d}\right]^p.
\]
Since $\Cstar(r)>0$ is fixed, $p=rd$, and $(1+x)^p\le e^{px}$, the right side is at most $\Cstar(r)+Ce^{-cd}$ for some $C,c>0$ after reducing the exponent to absorb polynomial factors. Undo the initial dilation: the volume was multiplied by $t_d$ and the cost by $t_d^r$, with the target appetites unchanged. The resulting factor is exactly $t_d^{1-r}$. This proves Theorem~\ref{thm:thin}, modulo the moment estimate~\eqref{eq:moment} and the current estimate~\eqref{eq:flux}, which are proved in Appendices~\ref{app:moments} and~\ref{app:flux}.

\section{Discussion}\label{sec:discussion}
The common theme of the results is that a local tree approximation is useful only when one also understands the cost of making a global feasible graph. For covers, an addition of edges preserves feasibility. For spanning trees, Kruskal's formula reduces the problem to component counts, and assignment at a higher moment controls their tail. For exact factors, the missing incidences are repaired through an independent reserve, at cost $O(\epsilon^{1-r})$ per vertex. Tours additionally require a hierarchy of mergers that preserves the endpoint marginal distributions. These different repairs explain the ranges of the fixed-ratio theorems.

The small-ratio results exploit additional structure. The first-order exact-degree comparison uses a logarithmic certificate and interpolation at a fixed positive ratio. At second order the averaged-message construction provides a quantitative improvement of local consistency, while centered reserve costs avoid charging the deterministic edge baseline twice. The logarithmic optimal edge law determines the first two coefficients. Connectivity requires selective cycle exploration, a coarse bound for rare exceptional targets, and a conditional moment estimate for the two oriented halves of a paired cloud. Together these give the same quadratic coefficients for cycle covers and tours. The geometric argument is independent of the law-level smoothness analysis in Appendix~\ref{app:clip}.

Several problems remain. At $r\ge1$, the sparse-reserve estimate no longer makes the repair cost vanish: attaching $tN$ defects to a reserve of density comparable with $t$ costs order $t^{1-r}N$, which does not tend to zero with $t$. This is a limitation of the construction, not an indication of a change in the limiting values at $r=1$. A different construction might use a positive-density reservoir, for example existing matched pairs as intermediates of augmenting paths. Since at any fixed volume cutoff isolated vertices have positive density, a fixed-cutoff Hall or path-count estimate cannot suffice for exact completion: some all-scale control is needed. Connected exact degrees above two and bounded-degree spanning trees also impose global constraints not covered by the present construction.

Beyond quadratic order, both a more accurate certificate and the response of the optimizer to the power perturbation become relevant. The present proof does not give third or higher geometric coefficients for one-cloud degree problems. It does give all finite orders for the mean-field degree curves, for the auxiliary bipartite comparison at fixed physical power, and for spanning trees.

The earlier random-link calculations explain why the coefficients have the form they do. The result here is the geometric comparison with a controlled error: the quadratic matching coefficients of~\cite{BM,HBM} survive the dependence of Euclidean edges, and the predicted linear tour coefficient of~\cite{Cerf} extends to an explicit quadratic term with negligible connectivity cost. The ordinary two-cloud estimates in~\cite{BipartiteCompanion} and the classical mean-field and MST theories are antecedents; the dependent-thinning comparison, averaged consistency estimate, and completion arguments are the parts tailored to the one-cloud problem.

The stability of almost optimal configurations is relevant to the next perturbative order; the excitation-cost viewpoint of Aldous and Percus~\cite{AldousPercus} suggests a related question. For the general uncapped $k$-min recursion and its endogeny see~\cite{KhandwawalaRDE,KleptsynTriestino,Murthy}.

\appendix
\section{Growing-order Poisson estimates for clipped local allocations}\label{app:moments}
We prove~\eqref{eq:moment}. Since the moment order is comparable to $d$, local interactions must be counted by paths of bounded-volume steps rather than by the volume of a large metric neighborhood.
 The proof proceeds from a connected-pattern bound, to a comparison under insertion and deletion of a point, to integrated square functions, and finally to a dyadic Poincar\'e recursion. Each stage is stated separately so that the origin of the dimension dependence can be checked.

Write $\mathcal P$ for the independent marked base Poisson configuration and $\mathcal S(\mathcal P)$ for the retained set. The cell prices, dummy and tie conventions of Section~\ref{sec:cells} are fixed functions of the individual marks; in particular inserting one base point does not recompute the prices of old nuclei. Define the same cells and clipped masses on any finite marked subset, including a union of two thinnings. Let $L_0$ be a fixed bounded volume cutoff for retention and $H$ its hop depth; $L\ge\max(1,L_0)$. Work on sufficiently large tori with base intensity bounded above and below. Marks for retention and the exponential appetites are independent.
\begin{lemma}[Local-thinning moments]\label{lem:moments}
For $\xi\in\{\mu,\nu,\zeta\}$, any deterministic Borel set $B$ of volume $v\ge1$, and $h\ge2$,
\[
 \|\xi(B)-\E\xi(B)\|_h\le\poly(h,1+L)\sqrt v.
\]
For insertion at a prescribed base point $z$ with independent marks, there is a nonnegative envelope $B_z$ such that
\begin{equation}\label{eq:TV}
 \|D_z\xi\|_{\TV}\le B_z,\qquad \|B_z\|_h\le\poly(h,1+L).
\end{equation}
The coefficients and degree of the polynomial depend only on the fixed rule and intensity bounds, not on $d,V,B$ or the cap prices. The corresponding bounds hold for the base-Palm deletion envelopes and imply the Palm version of~\eqref{eq:moment}.
\end{lemma}
\subsection{Connected patterns}
We first record an elementary counting estimate. Its key feature is that after choosing a spanning tree of the pattern, each spatial integration costs at most one cutoff-ball volume; no estimate on the volume of a ball of several hops is needed. A pattern is a fixed finite connected graph with one distinguished spatial root. Its other vertices are integrated Lebesgue variables or summed base-Poisson labels. Edges restrict spatial displacements to balls of volume at most $L_*\ge1$. Vertices may carry nonnegative monomials in independent exponential marks of fixed total degree per pattern; other auxiliary-mark indicators can be bounded by one. Finite products of such patterns anchored at the same root are allowed. A prescribed Palm point at the root may be included. If the number of occurrences and mark degree in one pattern are bounded by $M$, then its $s$th-root moment for each integer $s\ge1$ is at most
\begin{equation}\label{eq:pattern}
 C_M(1+s+L_*)^{C_M},
\end{equation}
with constants depending also on the intensity bound. To prove this, expand its $s$th power. Keep continuous variables distinct from Poisson labels, as coincidences are Lebesgue-null. For a prescribed Palm root, first designate which Poisson occurrences use that distinguished label, at most $2^{CMs}$ choices; partition the remaining occurrences into equal labels. Its independent mark is integrated with the other marks. This handles repeated occurrences of the prescribed point without applying Mecke to it. Partition the $O(Ms)$ Poisson occurrences into equal labels; there are at most $(C_Ms)^{C_Ms}$ partitions. Drop terms forbidden by distinctness conditions. Factorial Mecke integrates the distinct labels for each remaining partition. Identifying vertices cannot disconnect the graph from the anchor. Drop all restrictions except a spanning tree and integrate its leaves successively, at cost at most $L_*$ per variable and a bounded intensity factor per Poisson variable. The independent mark moments are products of factorials of orders with total $O(Ms)$, bounded by $(C_Ms)^{C_Ms}$. Taking the $s$th root proves~\eqref{eq:pattern}. An inserted spatial variable with independent mark can also be integrated in this argument. Finite sums and products of fixed patterns only enlarge the polynomial. We have used single-step volumes rather than the volume of a ball of radius $HR$.

\subsection{Comparison through a union}\label{sec:union}
For a base insertion at $z$ compare the retained sets through
\[
 \mathcal U=\mathcal S(\mathcal P)\cup\mathcal S(\mathcal P+z).
\]
Each comparison to $\mathcal U$ only adds nuclei. Let $W_z$ consist of vertices in the $H$-hop influence neighborhood in the enlarged base graph (increase $H$ once if necessary), including the inserted point. All changed retained labels belong to $W_z$. Set
\begin{equation}\label{eq:envelope}
 J_z=|W_z|,\quad A_z(x)=\sum_{w\in W_z}\ind_{B_R(w)}(x),\quad
 B_z=C L J_z+C\sum_{w\in W_z} E_w,
\end{equation}
with a sufficiently large numerical constant $C$. Counts and appetite sums of $W_z$ are bounded by endpoint sums over paths of length at most $H$ starting at $z$; use distinct real vertices on such paths. Equation~\eqref{eq:pattern} proves polynomial $h$-moment bounds on $B_z$ under insertion and under the base Palm law. For deletion the larger base graph is the graph before deletion.

Consider a one-sided addition of retained nuclei to reach the union. All old cells shrink because prices and tie order are fixed. Any changed winner belongs to a cutoff ball of an added nucleus. If $C'_i\subseteq C_i$ has volume $m'_i=m_i-\ell_i$, then $0\le\ell_i\le\int_{C_i}A_z$. With clipped weights $g_i=\min(1,E_i/m_i)$ and $g'_i$ after shrinking, $g'_i\ge g_i$ and $g'_im'_i\le g_im_i$. Thus $(g'_i-g_i)m'_i\le g_i\ell_i$, and when $m_i>0$,
\[
 0\le g'_i-g_i\le\ell_i/m_i.
\]
If $m'_i\ge E_i$, use $E_i\ell_i/(m_im'_i)\le\ell_i/m_i$; if $m'_i<E_i\le m_i$, use $(m_i-E_i)/m_i\le\ell_i/m_i$; otherwise both weights equal one. The zero-cell convention is consistent. The total old-cell volume loss is at most $LJ_z$, and the new cells have total volume at most $LJ_z$. Changes in old atomic clipped masses and deficits are at most $\ell_i$; new labels contribute at most $L+E_w$. Hence the total variation of each of the two one-sided differences is bounded by a constant times $LJ_z+\sum_{W_z}E_w$. Choose $C$ in~\eqref{eq:envelope} for the sum of the differences. This proves~\eqref{eq:TV}.

For the spatially integrated bounds we use sharper one-sided envelopes. The variation measure for $\mu$ has density bounded by
\begin{equation}\label{eq:contev}
 A_z(x)+\sum_i\ind_{C_i}(x)\frac{1}{m_i}\int_{C_i}A_z(y)\dd y,
\end{equation}
where the zero-volume terms are zero. The first term covers changed winners and the second covers the increase in clipping density on the remaining old cell. For $\nu$ and $\zeta$ the variation on a set $B$ is bounded by
\begin{equation}\label{eq:atomev}
 \sum_{i:Y_i\in B}\int_{C_i}A_z(y)\dd y+\sum_{w\in W_z\cap B}(L+E_w).
\end{equation}
These are nonnegative bounds, so retention indicators may be dropped when bounding their moments by patterns. Here all $C_i$ are the old cells in the one-sided comparison.
\begin{figure}[htbp]\centering
\begin{tikzpicture}
 \node[flow,text width=4.2cm] (u) at (0,0){$\mathcal S(\mathcal P)\cup\mathcal S(\mathcal P+z)$\\common marked union};
 \node[flow,text width=3.5cm] (a) at (-3,-2){$\mathcal S(\mathcal P)$\\fixed old cells};
 \node[flow,text width=3.5cm] (b) at (3,-2){$\mathcal S(\mathcal P+z)$\\fixed old cells};
 \draw[link] (a)--node[left,font=\small,align=center]{addition\\cells shrink}(u);
 \draw[link] (b)--node[right,font=\small,align=center]{addition\\cells shrink}(u);
 \node[align=center,font=\small] at (0,-3.15){Mecke moves the second comparison to a deletion sum at the current base.};
\end{tikzpicture}
\caption{A base insertion may both create and delete retained nuclei. Passing through the union replaces growing cells by shrinking cells. After the Mecke change of variables, both square functions use the current fixed cell partition.}\label{fig:union}
\end{figure}

\subsection{Integrated square functions}
Write $D_{z,+}\xi=\xi_{\mathcal U}-\xi_{\mathcal S(\mathcal P)}$. At a point $z\in\mathcal P$ let $D_{z,-}\xi=\xi_{\mathcal S(\mathcal P)\cup\mathcal S(\mathcal P-z)}-\xi_{\mathcal S(\mathcal P)}$. This is an addition to the current retained set, with the new labels determined by deletion. Write $\mathbf m$ for the base intensity measure including marks, and
\[
 T_{j,+}=\int |D_{z,+}\xi(B)|^j\mathbf m(\dd z),\qquad T_{j,-}=\sum_{z\in\mathcal P}|D_{z,-}\xi(B)|^j.
\]
We show that for integers $s\ge1$, $j\ge2$,
\begin{equation}\label{eq:squares}
 \|T_{2,+}\|_s+\|T_{2,-}\|_s\le\poly(s,1+L)v,\qquad
 \E(T_{j,+}+T_{j,-})\le v\poly(j,1+L)^j.
\end{equation}
For the square functions use $|D\xi(B)|^2\le B_z|D\xi|(B)$ and define
\[
 b_+(x)=\int B_z A_z(x)\mathbf m(\dd z),\qquad b_-(x)=\sum_{z\in\mathcal P}B_zA_z(x).
\]
The fixed-location $L^s$ norms are polynomial by~\eqref{eq:pattern}: the path-sum factors in $B_zA_z(x)$ share the root $z$, with one endpoint $w$ joined to $x$ by a ball restriction. Thus the pattern connects to $x$ and has fixed size, with $z$ integrated for the addition case and a Poisson label for deletion.

For $\mu$, the spatial envelope obtained by weighting and integrating or summing~\eqref{eq:contev} is $b_\pm+\bar b_\pm$, where
\[
 \bar b_\pm(x)=\sum_i\ind_{C_i}(x)\frac1{m_i}\int_{C_i} b_\pm(y)\dd y.
\]
All cells are those of the current fixed retained set. By Jensen on each cell and disjointness, $\int |\bar b_\pm|^s\le\int|b_\pm|^s$ configurationwise. Stationarity gives the same annealed inequality at a point. Minkowski over $B$ now gives the first estimate in~\eqref{eq:squares} for $\mu$. In particular no inverse moment of small cell volumes is needed.

For $\nu,\zeta$, the first sum of~\eqref{eq:atomev} after weighting is bounded by atomic weights $\int_{B_R(Y_i)} b_\pm(y)\dd y$. These have polynomial Palm $L^s$ norms by~\eqref{eq:pattern}, with an extra continuous vertex connected to the anchor. The second sum gives weights at existing $w$, again bounded by connected patterns rooted at $w$ through the path from $z$; in the insertion case $w=z$ gives a Lebesgue density with the same pattern bound. For an atomic measure with such nonnegative weights $W_i$, Campbell suffices at $s=1$. At integers $s\ge2$ use
\[
 \left(\sum_{Y_i\in B} W_i\right)^s\le N_B^{s-1}\sum_{Y_i\in B}W_i^s,
\]
where $N_B$ can be the base count. Campbell--Mecke and H\"older bound its expectation by $b_d v$ times the Palm $L^{2s-2}$ norm of $N_B$ to power $s-1$ times the Palm $L^{2s}$ norm of $W_i$ to power $s$. This does not require independence of count and weight. The Palm count is bounded in law by $1+\Pois(b_d v)$, whose $L^h$ norm is at most $C(v+h)$ by its exponential moment. Since $v\ge1$, the $s$th root is bounded by $\poly(s,1+L)v$. The continuous weight has the same scaling by Minkowski. This proves the square-function bound for both atomic fields.

For the $j$th variation terms use $|D\xi(B)|^j\le B_z^{j-1}|D\xi|(B)$. The positive measure so bounded after integration or summation in $z$ is stationary, with expected mass per unit volume at most $b_d\E B_0^j$ or $b_d\E^0 B_0^j$ by~\eqref{eq:TV} and Tonelli--Campbell. Its expected mass on $B$ is thus at most $v\poly(j,1+L)^j$. This completes~\eqref{eq:squares}.

\subsection{Dyadic Poincar\'e recursion}
Let $Z=\xi_{\mathcal S(\mathcal P)}(B)-\E\xi(B)$, with the same deterministic centering constant used when evaluating the intermediate union. Apply the Poisson Poincar\'e inequality~\cite{LP} to $Z^s$. Insert the union value $Z(\mathcal U)^s$ in the add-one difference, square with a factor two, and in the second term use Mecke on the full square:
\begin{multline*}
 \E\int |Z(\mathcal U)^s-Z(\mathcal P+z)^s|^2\mathbf m(\dd z)\\
 =\E\sum_{z\in\mathcal P}|Z(\mathcal S(\mathcal P)\cup\mathcal S(\mathcal P-z))^s-Z(\mathcal P)^s|^2.
\end{multline*}
Here notation $Z$ on a set always means its clipped fields minus the original deterministic centering constant. Now both squares use the same current variable and the two square functions just bounded. This is the reason for taking the Mecke change before estimating the powers.

For real $x,y$ and integer $s\ge2$, the mean value theorem gives
\[
 |(x+y)^s-x^s|\le es|x|^{s-1}|y|+2(s+1)^s|y|^s.
\]
When $|y|\le|x|/s$ use $(|x|+|y|)^{s-1}\le e|x|^{s-1}$; otherwise $|x|\le s|y|$ gives the second term. The coefficient of the first term is only linear in $s$. Write $X_s=\|Z\|_s$ and $T_2=T_{2,+}+T_{2,-}$. Poincar\'e and H\"older imply
\begin{equation}\label{eq:dyadic}
 X_{2s}^{2s}\le X_s^{2s}+Cs^2 X_{2s}^{2s-2}\|T_2\|_s
       +C(s+1)^{2s}\E(T_{2s,+}+T_{2s,-}).
\end{equation}
At $s=1$ ordinary Poincar\'e gives $X_2^2\le C\E T_2$. For $s\ge2$, if $X_{2s}>0$, at least one of the three right-hand terms is at least one third of the left-hand side. Hence
\[
 X_{2s}\le\max\left\{3^{1/(2s)}X_s,\ Cs\|T_2\|_s^{1/2},\ C(s+1)[\E(T_{2s,+}+T_{2s,-})]^{1/(2s)}\right\}.
\]
The zero case is immediate. By~\eqref{eq:squares} and $v\ge1$ the last two terms are at most $\poly(s,1+L)\sqrt v$. The product of $3^{1/(2s)}$ over dyadic orders is bounded. Iteration proves the desired estimate at dyadic orders and then for every real $h\ge2$ by passing to the next dyadic order at most $2h$. All moments on a finite torus are finite because the total appetite is bounded by the marked base sum and the source mass by $V$. The base Palm insertion version follows from~\eqref{eq:TV} and Minkowski, dividing by $v$ for normalized averages. This proves Lemma~\ref{lem:moments}.

\section{A periodic current with polynomial dimension dependence}\label{app:flux}
The estimate~\eqref{eq:current} is the periodic flux theorem of~\cite[Theorem~13.1]{BipartiteCompanion}, stated there for fields of the exponentially marked target process. We reproduce its short proof because here the field is a function of the marked base process of the thinning, and because Appendix~\ref{app:tourtransport} uses the argument for a nonstationary field with constant pointwise mean; the proof uses only the independence of the base process on disjoint sets.

Let $u$ be a jointly measurable stationary marked-Poisson field on a torus of side $T$, determined at $x$ by the independent base process within Euclidean distance $\ell$ of $x$. Assume $d\ge3$, $p\ge2$, $T\ge640\ell$. Set $v=u-\E u(0)$ and $A_0=\|v(0)\|_p$. Field norms below are with respect to $\PP\otimes\dd x/V$. For the torus heat semigroup $P_t$ we prove that the Bochner integral
\begin{equation}\label{eq:current}
 J=-\int_0^\infty\nabla P_t v\dd t,\qquad \operatorname{div}J=u-\fint u,
 \qquad\|J\|_p\le Cp\sqrt d\,\ell A_0+C_{d,p}T(\ell/T)^{d/2}A_0
\end{equation}
exists, with numerical leading constant $C$. The second constant may depend on fixed $d,p$, since the volume limit precedes dimension.

Partition the torus into $m^d$ cubes, $m=\lfloor T/\ell\rfloor$, with sides in $[\ell,2\ell]$. Color the square of the cyclic coordinate graph by at most five colors (maximum degree four), then use the product coloring. The $\ell$-enlarged neighborhoods of distinct cubes of a given color have disjoint interiors: cyclic indices differ by at least three in some coordinate. Thus their integrals of the centered field against deterministic kernels are independent and centered. For a scalar kernel $K$ put $I_Q=\int_Q|K(-x)|\dd x$. Minkowski gives the $L^2$ and $L^p$ random norms of each cube integral at most $A_0I_Q$. Use the quantitative Rosenthal inequality~\cite[Theorem 4.1 and the remark on p.~247]{JSZ}: for independent centered $Z_i$ and $p\ge2$,
\[
 \Big\|\sum_i Z_i\Big\|_p\le Cp\left[(\sum_i\|Z_i\|_2^2)^{1/2}+(\sum_i\|Z_i\|_p^p)^{1/p}\right]
\]
with numerical $C$ (the sharper order for $p>2$ is $p/\log p$). Applying this on each color, then Cauchy--Schwarz over colors for the variance term, H\"older over colors for the $p$th-moment term and H\"older inside cubes give
\begin{equation}\label{eq:kernel}
 \|K*v\|_p\le Cp A_0\left[(10\ell)^{d/2}\|K\|_{L^2(\dd x)}
             +(10\ell)^{d(1-1/p)}\|K\|_{L^p(\dd x)}\right].
\end{equation}
There are at most $5^d$ colors and each cube has volume at most $(2\ell)^d$, giving the displayed factors. Stationarity identifies the fixed-location and annealed field norms. These potentially exponential factors are used only at sufficiently large heat times.

For $0<t\le T^2$, the periodized one-dimensional Gaussian heat kernel has maximum at most $(4\pi t)^{-1/2}+T^{-1}\le 2t^{-1/2}$ by comparison of decreasing Gaussian tails with their integral (or the Fourier Gaussian sum). Its $d$-fold tensor product $k_t$ has mass one. Interpolation and subtraction of the constant kernel yield, for $a=2,p$,
\[
 \|k_t-V^{-1}\|_{L^a(\dd x)}\le (8/\sqrt t)^{d(1-1/a)}.
\]
For example use $\|k_t-V^{-1}\|_1\le2$, its supremum at most $(2/\sqrt t)^d+T^{-d}$, and $d\ge3$, $a\ge2$ (or bound the two terms by interpolation and the triangle inequality). Let $t_0=(160\ell)^2$. For $t_0\le t\le T^2$, apply~\eqref{eq:kernel} to this centered kernel. Since $80\ell/\sqrt t\le1/2$ and $d(1-1/p)\ge d/2$, we obtain
\begin{equation}\label{eq:heatmiddle}
 \|P_t v-\fint v\|_p\le Cp A_0(t_0/t)^{d/4}.
\end{equation}
For $t\ge T^2$, the spectral gap $4\pi^2/T^2$ and smoothing at time $T^2$ on the unit-scaled torus give
\begin{equation}\label{eq:heatlong}
 \|P_t v-\fint v\|_p\le C_{d,p} A_0(\ell/T)^{d/2}e^{-4\pi^2t/T^2}.
\end{equation}
Indeed start from~\eqref{eq:heatmiddle} at $T^2$, use $L^p$ contraction for an additional interval of length $T^2$, and thereafter use, for each configuration, the $L^2(\dd x/V)$ spectral decay of the spatially mean-zero field followed by $L^2$-to-$L^\infty$ smoothing at a fixed unit-scaled positive time; then take the $L^p(\PP)$ norm and use Jensen's inequality in $x$ (as $p\ge2$).
 Scaling with normalized spatial measure and taking the probability norm makes the additional constants depend only on $d,p$; the bounded initial interval is absorbed by enlarging this constant.

The gradient kernel has $L^1(\dd x)$ norm (Euclidean vector norm) at most $\sqrt{d/(2t)}$ by the Gaussian second moment and periodization. For $0<t<2t_0$ apply this directly to $v$; its time integral is at most $C\sqrt{dt_0} A_0$. For $2t_0<t<2T^2$ write $\nabla P_t v=\nabla P_{t/2}(P_{t/2}v-\fint v)$ and use~\eqref{eq:heatmiddle}; the integral is bounded by
\[
 Cp\sqrt d A_0\int_{2t_0}^\infty t^{-1/2}(2t_0/t)^{d/4}\dd t
 \le Cp\sqrt{dt_0}A_0,
\]
with numerical constant since $d\ge3$. For $t>2T^2$ use~\eqref{eq:heatlong} similarly to obtain $C_{d,p}T(\ell/T)^{d/2}A_0$. This proves Bochner integrability and the bound in~\eqref{eq:current}. Testing against smooth functions and integrating the heat equation from positive time to infinity gives the asserted divergence by heat continuity at zero and the long-time decay. The random spatial zero mode is removed exactly. The locality hypothesis is relative to the independent base process, not to the thinned process. Applied to the exchange density of Section~\ref{sec:exchange}, this is precisely~\eqref{eq:flux}.

\section{Uniform cavity clipping near zero}\label{app:clip}
We prove Theorem~\ref{thm:mfexp}. The point of this argument is to compare the infinite-depth capped laws uniformly as the ratio decreases.

\subsection{The smooth branch in centered variables}
Fix $k$ and $0<\delta<1/4$. Let $\mathcal B$ be the space of signed measures with norm $\|\eta\|_w=\int w(z)|\eta|(\dd z)$, where $w(z)=e^{\delta|z|+z_+}$, and $\mathcal B^0$ its zero-mass subspace. Rescale $X=1/2+rZ$ and put
\[
 K_r(s)=(1+rs)_+^{1/r},\quad K_0(s)=e^s,\quad H_{r,\mu}(t)=\int K_r(t+z)\mu(\dd z).
\]
The law update $\mathscr T_r$ is given by the density
\[
 \mathscr T_r(\mu)(\dd t)=\frac{e^{-H}H^{k-1}H'}{(k-1)!}\dd t,\qquad H=H_{r,\mu}.
\]
For probability inputs this is the $k$th-score law with survival $S_k(H)$, where $S_k(x)=e^{-x}\sum_{i=0}^{k-1}x^i/i!$. At zero its output satisfies $me^Z\sim\Gamma(k,1)$, $m=\int e^z\mu(\dd z)$. The reference fixed point $\mu_0$ has $\sqrt{k}e^Z\sim\Gamma(k,1)$; write $m_0=\sqrt k$ and $f_0(t)=e^{-y}y^k/(k-1)!$, $y=m_0e^t$.

\begin{lemma}[Weighted regularity]\label{lem:weighted-branch}
For each finite derivative order $J$, on a sufficiently small interval $0\le r\le r_J$ and open ball around $\mu_0$ in the affine space $\mu_0+\mathcal B^0$, $\mathscr T_r$ is jointly one-sided $C^J$ into that affine space. Derivatives are continuous in their multilinear operator norms. There is a common locally unique probability fixed-point branch $\mu_r$ near zero, with continuous right derivatives of every prescribed finite order on possibly shrinking intervals.
\end{lemma}
\begin{proof}
For $j\le J$ and $l=0,1$, after reducing $r_J$,
\begin{equation}\label{eq:uniformkernel}
 |\partial_r^j\partial_s^l K_r(s)|\le C_J e^s(1+|s|)^{M_J}.
\end{equation}
Indeed on $rs\ge-1/2$, differentiate $\log K_r(s)=\int_0^s(1+ru)^{-1}\dd u$ and use $K_r\le e^s$. The differentiated expressions are polynomially bounded because the denominator along the interval is at least $1/2$. In the strip $-1<rs<-1/2$ write $y=1+rs$. The ratios of the mixed derivatives to $K_r$ are bounded by $C_Jr^{-M}y^{-M}(1+|\log y|)^M$, by repeated differentiation. But $K_r/e^s=\exp[-(y-1-\log y)/r]$ and $y-1-\log y\ge (1+|\log y|)/10$ for $0<y\le1/2$. Taking $r_J$ small absorbs all these powers and gives continuous zero extensions through the requisite orders. Continuity at $r=0$ for fixed $s$ follows from the regular integral formula.

On a small signed mass-one neighborhood, $H(t)\ge c K_r(t)\ge c(1+r_Jt)^{1/r_J}$ for $t\ge0$: use the reference mass on $[0,1]$ and $K_r(t+z)\le K_r(t)e^{z_+}$ to bound the signed perturbation. All derivatives of $H,H'$ in parameter and signed-measure directions are bounded by $C e^t(1+|t|)^M$ times the product of the direction norms, by~\eqref{eq:uniformkernel}. Every differentiated density term is therefore bounded for $t<0$ by $Ce^t(1+|t|)^M$, and for $t\ge0$ by $C e^{Ct}(1+t)^M e^{-cK_r(t)}$. These are uniformly integrable against $w(t)$ since $r_J<1$. The integer power $H^{k-1}$ poses no problem even for negative signed $H$. The density has mass one by its primitive $-S_k(H)$ and the endpoint limits $0,+\infty$ of $H$.

For operator-norm continuity, on bounded $t$ split the kernel integrals into compact $z$ and the tail. The quotient $e^{t+z}(1+|t+z|)^M/w(z)$ tends uniformly to zero in that tail; on compact sets all derivatives are jointly continuous. The preceding $t$-envelopes then give continuity uniformly over unit directions. Integrate candidate derivatives along line segments in the affine ball and parameter interval, using right segments at zero, to obtain their Fr\'echet remainders inductively in the weighted norm. Thus these are actual derivatives. Positivity holds on probability inputs.

The derivative at $(0,\mu_0)$ is $D\mathscr T_0\eta=m(\eta) f_0'\dd t/m_0=-P\eta$, $m(\eta)=\int e^z\eta(\dd z)$. Integration by parts gives $m(f_0'\dd t)=-m_0$, so $P$ is a bounded rank-one projection on $\mathcal B^0$. In the equivalent norm $\|\eta\|_*=\|P\eta\|_w+\|(I-P)\eta\|_w$, the derivative of $(I+\mathscr T_r)/2$ at zero is $(I-P)/2$. Choose a closed ball inside the open neighborhood and shrink the interval so its derivative norm is at most $3/4$ on that ball. Its displacement at $\mu_0$ is $O(r)$, so the ball is invariant for small $r$. The averaged map contracts; iteration from $\mu_0$ preserves positivity and mass. Subtracting fixed-point equations first gives Lipschitz parameter dependence; the Fr\'echet remainder and uniformly bounded inverse of $I-D_\mu[(I+\mathscr T_r)/2]$ then give the first derivative by difference quotients. Induction on this differentiated equation proves the stated regularity. Branches on smaller intervals agree by local uniqueness. Taylor with one additional derivative gives the finite-order remainders.
\end{proof}

\subsection{Output clipping and energy identification}
Write $P_{[b,A]}$ for pushforward by clipping to $[b,A]$, allowing infinite endpoints. For $b\le0\le A$ the pushforward contracts the weighted norm and
\[
 \|(P_{[b,A]}-I)\eta\|_w\le 2\int_{t<b\ \mathrm{or}\ t>A}w(t)|\eta|(\dd t).
\]
Apply this only to the smooth output $\mathscr T_r(\mu)$ and its measure derivative. The envelopes in the preceding proof at order one give, on the same closed ball,
\begin{multline}\label{eq:restrictedclip}
 \|(P_{[b,A]}-I)\mathscr T_r(\mu)\|_w
 +\|(P_{[b,A]}-I)D_\mu\mathscr T_r(\mu)\|_{\mathcal B^0\to\mathcal B^0}\\
 \le C\{e^{-c|b|}+e^{-cK_r(A)}\}.
\end{multline}
An infinite endpoint contributes zero. The negative tail follows by integrating the polynomial times $e^{(1-\delta)t}$. For the positive tail split $e^{-cK_r(t)}$ in two, extract $e^{-cK_r(A)/2}$ and use the uniform integrable envelope for the remainder. The derivative estimate is in the zero-mass tangent space, since both derivatives preserve mass zero.

At volume cutoff $L$, the rescaled upper cap is
\[
 A_{r,L}=\frac{L^r-1}{2r}\ge\tfrac12\log L,\qquad K_r(A_{r,L})=((1+L^r)/2)^{1/r}\ge\sqrt L.
\]
Exact degrees use $P_{[-\infty,A_{r,L}]}\mathscr T_r$; minimum degrees use $P_{[b_r,A_{r,L}]}\mathscr T_r$, $b_r=-1/(2r)$. Reduce $r_0$ so that $r_0\le r_1$, the radius of Lemma~\ref{lem:weighted-branch} for $J=1$, and increase $L_0$ so that by~\eqref{eq:restrictedclip} the averaged clipped maps contract on the same ball with constant at most $7/8$, and their displacements at $\mu_0$ are at most one eighth of its radius. Their probability fixed points are the rescaled bounded laws of Proposition~\ref{prop:unique}: for the exact upper-only map the original lower bound $-L^r/2$ follows because input messages are at most $L^r/2$ and edge costs are nonnegative. The lower-only cover map also contracts on this ball; denote its fixed point by $\mu_r^{\rm cov}$. Comparing the fixed-point equations, using contraction on one side and~\eqref{eq:restrictedclip} on the other, yields
\begin{align*}
 \|\mu_{r,L}^{\rm ex}-\mu_r\|_w+\|\mu_{r,L}^{\rm cov}-\mu_r^{\rm cov}\|_w&\le Ce^{-c\sqrt L},\\
 \|\mu_r^{\rm cov}-\mu_r\|_w&\le Ce^{-c/r}.
\end{align*}
In the first cover comparison the two maps have the same lower clip, so only the upper-tail estimate is used; the lower clip is norm-contracting. Constants are uniform for $0<r\le r_0$, $L\ge L_0$.

The energy functional is
\[
 \mathcal V_r(\mu)=\frac1{2(1+r)}\iint(1+r(z+z'))_+ K_r(z+z')\mu(\dd z)\mu(\dd z').
\]
It is uniformly Lipschitz on the ball by $K_r(s)\le e^s$ and $(1+rs)_+\le 1+r_0|s|$. The cap mean $H(A_{r,L})\ge c\sqrt L$, hence the Poisson missing-degree term in~\eqref{eq:localvalue}, including its factor $L^r/2$, is at most $Ce^{-c\sqrt L}$ (reduce $c$ to absorb $L^{r_0}$ and the fixed Poisson polynomial). Consequently the two capped values are within $Ce^{-c\sqrt L}$ of $\mathcal V_r(\mu_r)$ and $\mathcal V_r(\mu_r^{\rm cov})$, respectively. Sending $L\to\infty$ at fixed $r$ identifies these as $F_k,G_k$. In particular $0\le F_k-G_k\le Ce^{-c/r}$, the sign following from feasible-set inclusion in the independent-edge model and Theorems~\ref{thm:factor}--\ref{thm:cover}. The branch energy inherits every finite order of right differentiability from Lemma~\ref{lem:weighted-branch}, since~\eqref{eq:uniformkernel} applies also to the energy kernel. This proves the claimed all-orders mean-field expansion and uniform cutoff estimates.

\subsection{The first two coefficients}
The formal kernel polynomials are given by $K_r(s)\sim e^s\sum_{j\ge0}r^jP_j(s)$, with generating formal exponential $\exp(\sum_{l\ge1}(-1)^l r^ls^{l+1}/(l+1))$. At order $j$ the unknown zero-mass law coefficient solves $(I+P)\eta_j=b_j$, hence $\eta_j=(I-P/2)b_j$; the right side is determined by lower orders. All integrals at the reference law reduce to Gamma derivatives. We detail the quadratic coefficient to make the normalization and cancellations explicit.

Put $\ell=\psi(k+1)-\log\sqrt k$ and $v=\psi_1(k+1)$, the mean and variance of the exponentially tilted reference $Q(\dd z)=e^z\mu_0(\dd z)/m_0$. Under $Q$, $m_0e^Z\sim\Gamma(k+1,1)$. Write $Z,W$ for independent $Q$ variables, $S=Z+W$, and $m(r)/m_0=1+A_1r+B_1r^2+O(r^3)$. Use $H=y(1+rh_1+r^2h_2+\cdots)$. The first survival variation gives $\eta_1=-(f_0 b)'\dd t$, where
\[
 A_1=\ell^2+v/2,\quad h_1=-b,\quad b(t)=\tfrac12(t+\ell)^2-\ell^2,
 \qquad \E_Q b=A_1.
\]
Indeed $h_1=A_1-\E_Q(t+W)^2/2$ and $\int e^t\eta_1(\dd t)/m_0=-\E_Q h_1$, which solves for $A_1$. For any polynomial $f$,
\[
 m_0^{-1}\int e^t f(t)\eta_1(\dd t)=\E_Q[b(Z)(f(Z)+f'(Z))].
\]
Thus with $P_2(s)=s^3/3+s^4/8$ we have
\[
 h_2(t)=B_1-\tfrac12\E_Q[b(W)((t+W)^2+2(t+W))]+\E_Q P_2(t+W).
\]
The second survival coefficient is $f_0[-h_2+(y-k+1)b^2/2]$. Layer cake for $m$ and the tilted Gamma identity $\E_Q[(y-k-1)g]=\E_Q g'$ give $B_1=\E_Q[-h_2+b^2+bb']$, or
\[
 2B_1=2\E_Q[Sb(Z)]+\tfrac12\E_Q[S^2b(Z)]-\E_Q P_2(S)+\E_Q b(Z)^2.
\]
All integrations by parts are legitimate by the reference exponential left and superexponential right tails and the weighted differentiability proved above. The normalized energy numerator (before dividing by $1+r$) has linear coefficient $2\ell$. Its quadratic coefficient, from the two law variations and the kernel polynomials $S-S^2/2$, $P_2(S)-S^3/2$, is
\[
 2B_1+A_1^2+2\E_Q[b(Z)(1-S^2/2)]+\E_Q P_2(S)-\tfrac12\E_Q S^3.
\]
Substitute $2B_1$ and the denominator. The terms $-\E_Q[S^2b(Z)]/2+\E_Q b^2+A_1^2$ cancel since $\E_Q[S^2\mid Z]/2=b(Z)+A_1$. Also $2\E_Q[Sb(Z)]=\E_Q S^3/2$, by expanding the two independent variables around their common mean. The remaining coefficient is $2A_1-2\ell+1$. Hence $a_{1,k}=2\ell-1$ and $a_{2,k}=(a_{1,k}^2+1)/2+v$. This calculation concerns the mean-field energy only.

\section{Uniform comparison for growing-depth thinnings}\label{app:uniform}
We prove Theorem~\ref{thm:uniformthin} by returning to the same three stages of Section~\ref{sec:transport}. The changes are quantitative: the thinning can be polynomially rare, and its depth can increase with dimension. The retained-intensity dilation increases the base intensity and the cutoff by polynomial factors. We show that the resulting combinatorial losses are subexponential, so that the geometric coupling and averaging estimates still dominate them.

\subsection{Calibration with growing neighborhoods}
Dilate to retained intensity one, so the base intensity becomes $b_d=1/\delta_d\le d^{\alpha_*}$. The rule cutoff after dilation is at most $bd^{\beta_*}$. Take $L=d^{B'}$ with fixed $B'\ge4$ large enough to dominate this cutoff. The price cap $\lambda=L^r\le L^{\bar r}$ is polynomial in $d$. Lemma~\ref{lem:uniformsaturation} gives $K_\lambda\ge e^{-1}\sqrt L$, so the uncovered probability is at most $\exp(-e^{-1}d^2)$ uniformly in the stated interval. The participating cost is at most $C_*(r)\le\Upsilon(r)$, uniformly bounded above. Also $C_*(r)\ge e^{-1}$ by the isolated-root deficit at $\lambda=L=1$ in~\eqref{eq:Cstar}.

The ideal exploration for the probes has depth at most $H_d+O(1)$ and Poisson offspring mean $b_d L$. Iterating the branching second-moment recursion bounds its total population second moment by $[C(1+b_d L)]^{C(H_d+1)}$. The sharp Young estimate~\eqref{eq:young} is unchanged for every nonadjacent pair, conditional on the abstract counts, not on the displacements. The proof of Lemma~\ref{lem:explore} therefore gives mismatch probability $\exp[-d\log(1/\chi)+O((H_d+1)\log d)]$. Conditioning on actual retained Palm roots costs at most $d^{\alpha_*}$, and correction of the ideal intensity and conversion to cell moments cost only powers of $b_d,L$. The rule sees no artificial probe and is independent of the appetites, exactly as in Section~\ref{sec:cells}. Thus~\eqref{eq:corebound} holds uniformly with error $Ce^{-\kappa d}$ and mean residual mass $m\le Ce^{-\kappa d}$, for some fixed $\kappa>0$.

\subsection{A pattern ledger with explicit depth dependence}
Use $B$ for a deterministic averaging region (in this appendix its volume is denoted $v_B$), and $L$ for a bound on single-step ball volumes. A rooted connected pattern with at most $M$ spatial occurrences and total exponential-mark degree at most $M$ satisfies, for integer $s\ge1$,
\begin{equation}\label{eq:patternuniform}
 \|\text{pattern}\|_s\le [C(1+Ms)(1+b_d)(1+L)]^{CM}.
\end{equation}
Here $C$ is numerical. To see the exponent, expand $s$ copies: there are at most $Ms$ occurrences before identifications. Designate any prescribed Palm label (shared between copies) first, with at most $2^{Ms}$ choices, and partition the remaining Poisson occurrences, at most $(CMs)^{CMs}$ choices. Integrated continuous insertion variables and their integrated marks are separate occurrences in each copy (coincidences have zero Lebesgue measure). Identifications preserve connection to the fixed anchor. Factorial Mecke and integration along a spanning tree give at most $(1+b_d)^{Ms}(1+L)^{Ms}$, and the product of factorial mark moments is bounded by $(CMs)^{CMs}$. Taking the $s$th root proves~\eqref{eq:patternuniform}. For real orders use the next integer.

Each influence-path sum in Appendix~\ref{app:moments} contains simple paths of lengths $0,\ldots,H_d$ in the enlarged graph. The following ledger bounds the number of occurrences before label identifications; the constants in the last column are absolute. Root anchors are not counted as integrated variables unless the corresponding root is subsequently integrated or summed.
\begin{center}\small
\begin{tabular}{p{.29\linewidth}p{.37\linewidth}p{.21\linewidth}}
\toprule
Envelope & Connected pattern structure & Occurrences \\
\midrule
$B_z$ in~\eqref{eq:envelope} & one influence path, possible endpoint appetite & $H_d+O(1)$ \\
$A_z(x)$ & one path and endpoint ball to $x$ & $H_d+O(1)$ \\
$B_z A_z(x)$, integrated or summed in $z$ & two paths at $z$, extra ball to fixed $x$, insertion or deletion root & $2H_d+O(1)$ \\
Atomic old-cell weight at a Palm root & preceding pattern and one extra integrated cell-probe variable & $2H_d+O(1)$ \\
Atomic new-label weight & two paths sharing $z$, one ending at label anchor, possible appetites & $2H_d+O(1)$ \\
Add/remove total variation & at most two one-sided envelopes, each bounded by $B_z$ & $H_d+O(1)$ per summand \\
\bottomrule
\end{tabular}
\end{center}
The mark degree is bounded by an absolute constant per pattern (and in any event by the occurrence bound). The path-length choices give at most $C(H_d+1)^C$ types; coefficients involve only fixed powers of $L$. In particular no unspecified constant depending on the complexity of the rule is used. Put $Q_d=\exp[C(H_d+1)\log d]=e^{o(d)}$, with $C$ enlarged finitely often. Formula~\eqref{eq:patternuniform} bounds the norms of all listed envelopes by $Q_d$ at every order $h\le C_0d$, for fixed $C_0$ (increase $C_0$ by a fixed factor for auxiliary orders). The old-cell Jensen contraction introduces no depth factor. The Mecke change for the removal square must precede taking the powers, as in Appendix~\ref{app:moments}, so both square functions use the current fixed cell partition. The Palm count moment is at most $C(1+b_d v_B+h)$; for $v_B\ge1$ its normalized factor is polynomial. The stationary total-variation bound for the $j$th variation is $v_B b_d\E B_0^j$ or its deletion-Palm version. Taking its $j$th root leaves the same envelope. Hence~\eqref{eq:squares} holds with $\|T_{2,+}\|_s+\|T_{2,-}\|_s\le Q_d v_B$ and $\E(T_{j,+}+T_{j,-})\le v_B Q_d^j$, allowing further fixed enlargements of $C$. The dyadic recursion~\eqref{eq:dyadic} uses a maximum, not a product of the $Q_d$ factors, and $\prod 3^{1/(2s)}$ over dyadic orders is bounded. It follows that
\begin{equation}\label{eq:momentuniform}
 \left\|\frac{\xi(B)-\E\xi(B)}{v_B}\right\|_h\le Q_d v_B^{-1/2},\qquad \xi\in\{\mu,\nu,\zeta\},\quad 2\le h\le C_0 d,
\end{equation}
with extra $Q_d/v_B$ in the base-Palm version. At any fixed dimension the same estimates at arbitrary fixed moment order are finite, as needed for exceptional finite-volume events.

\subsection{Exchange and lift over bounded ratio intervals}
Set $h=\max(2,p)$ and choose $v=L e^{c_0d}$ with fixed $c_0>0$ so small that $\bar rc_0<\kappa/4$. Equations~\eqref{eq:exchange}--\eqref{eq:rhoid} hold unchanged. The centered convolutions have $L^h$ norm at most $Q_d/\sqrt v$, and the clipped sum term is at most $(b_dL)^{1/h}(m+Q_d/\sqrt v+Q_d/v)$. Thus $\|\rho-1\|_h\le Ce^{-c_1d}$. In the cost term use $V^{-1}\E\int f_{\rm res}(K*\nu)\dd x\le m^{1-1/h}\|K*\nu\|_h\le C\sqrt m$ (as $0\le f_{\rm res}\le1$ and $h\ge2$). Multiplication by $v^r\le L^{\bar r} e^{c_0\bar rd}$ preserves exponential decay, so the reference cost is at most $C_*(r)+Ce^{-c_2d}$. Its deterministic locality radius is at most $C(S+R+H_dR_0)$, where $S,R,R_0$ are averaging, price and rule radii. After multiplication by $\omega_d^{1/d}$ this is polynomial in $d$. The heat-current theorem~\eqref{eq:current} at order $h$ and the one-sided dynamic interpolation of Section~\ref{sec:lift} give an $h$-cost coupling on $\{\theta\ge1/2\}$, whose expected normalized cost is at most $\Delta_d^h$ with $\Delta_d\le Ce^{-c_3d}$ after the inner limit.

The joint coupling measure, including probability and divided by volume, has mass at most $\E\theta=1$. H\"older therefore bounds its $p$-cost by $\Delta_d^p$ when $p<h$. For $p\ge1$ gluing and Minkowski give $[(C_*+Ce^{-c_2d})^{1/p}+\Delta_d]^p$, at most $C_*+Ce^{-cd}$ since $p\le \bar rd$ and $C_*$ is uniformly bounded above and below. For $p_0\le p<1$, use $(x+y)^p\le x^p+y^p$ instead of Minkowski; $\Delta_d^p$ remains exponentially small because $p_0>0$. The bad event $\theta<1/2$ has negligible volume-limit cost by the fixed-dimensional high-moment bound and diameter exactly as in Section~\ref{sec:lift}. Undoing the intensity dilation gives the factor $t_d^{1-r}$. This proves Theorem~\ref{thm:uniformthin}. The constants in the exponential comparison are independent of the thinning functions and of $p$ in the stated interval, but the starting dimension depends on the specified depth sequence through its little-oh bound.

\section{Two coarse transport estimates for quantitative connectivity}\label{app:tourtransport}
These are the two weaker assignment estimates used in Section~\ref{sec:quadtour}. They dispense with cavity calibration. The rare-thinning estimate only needs a deterministic metric dependence radius; although it is less precise than Theorem~\ref{thm:uniformthin}, the exponentially small target intensity compensates for that loss. For the paired-cloud estimate, we replace locality altogether by conditional independence of orientation coins and a moment inequality for deterministic test functions. In each case a simple target-exact reference plan is followed by a current correction.

\subsection{Rare finite-range targets: proof of Lemma~\ref{lem:rarecoarse}}
Write $s=\max(2,p)$ for the moment order. Mark the retained points by independent mean-one exponentials, independently of the thinning. Write $\xi=\sum_i E_i\delta_{Y_i}$, $\theta=\xi(\Omega_V)/V$, so that $\E\theta=t$. Set $\bar a=40(1+\ell)t^{-4/d}$. At sufficiently large $T=V^{1/d}$ partition the torus into congruent cubes of side $a\in[\bar a,2\bar a]$ (take $\lfloor T/\bar a\rfloor$ cubes per coordinate). Use a deterministic grid. Spread each appetite uniformly over its own cube. The resulting target-exact allocation has source density $\rho(x)=\xi(Q)/|Q|$ on a coarse cube $Q$, spatial average $\theta$, and pointwise expectation $t$. Its expected cost per full volume for $U^{p/d}$ is at most
\begin{equation}\label{eq:rareref}
 t(2\omega_d^{1/d}\sqrt d \bar a)^p\le t(C \bar a)^p,
\end{equation}
where $\omega_d^{1/d}\sqrt d$ is numerically bounded.

Subdivide each coarse cube into $n^d$ small cubes of side $a/n\in[1+\ell,2(1+\ell)]$, with $n=\lfloor a/(1+\ell)\rfloor\ge20t^{-4/d}$. For a small cube $Q'$, the sum of retained appetites is dominated by that of the entire independently marked base on $Q'$. For $s\ge2$ the Poisson bound $\|P_\mu\|_s\le C(\mu+s)$ follows by taking $u=s/(\mu+s)\le1$ in $x^s\le (s/(eu))^s e^{ux}$ and using $\E e^{uP_\mu}=\exp(\mu(e^u-1))$. Conditioning on the full base count and applying Minkowski in the exponential marks gives $\|\sum_{i=1}^{P_\mu} E_i\|_s\le Cs\|P_\mu\|_s\le C s^2|Q'|$, since $\mu\le|Q'|$ and $|Q'|\ge1$. Centering costs at most a factor two. Product coloring with at most $5^d$ colors gives independent variables within one color by the disjoint dependence regions. There are no torus-wrap interactions within an individual coarse cube for sufficiently large $T$. The quantitative Rosenthal bound of Appendix~\ref{app:flux} bounds the sum within a color of $n_c$ centered variables by $Cs^3\sqrt{n_c}|Q'|$. Cauchy--Schwarz over colors and division by coarse volume then give, uniformly in $x$,
\begin{equation}\label{eq:raremoment}
 \|\rho(x)-t\|_s\le Cs^3(5/n)^{d/2}\le Cs^3 2^{-d}t^2.
\end{equation}

Although the deterministic grid breaks stationarity, the density has pointwise mean $t$ and deterministic dependence radius at most $\ell'=\ell+2\sqrt d \bar a$. The current argument of Appendix~\ref{app:flux} works verbatim with $A_0=\sup_x\|\rho(x)-t\|_s$: every integral of the centered field against a deterministic kernel on a cube is centered, has both $L^2$ and $L^s$ norms bounded by $A_0$ times the integral of the absolute kernel, and is independent of such integrals on cubes of the same product color. Thus~\eqref{eq:kernel} holds pointwise and for the annealed norm, and the same three heat-time intervals prove~\eqref{eq:current} without any stationarity requirement beyond the constant pointwise mean and the given independent base. In particular for the current with $\operatorname{div}J=\rho-\theta$,
\begin{equation}\label{eq:rarecurrent}
 \limsup_{V\to\infty}\omega_d^{1/d}\|J\|_s\le Cs^4\ell'2^{-d}t^2,
\end{equation}
using the normalization of the annealed field norm in Appendix~\ref{app:flux}. The late-time term vanishes for fixed $d,s,\ell'$.

On $\{\theta\ge t/2\}$, apply~\eqref{eq:dynamic} at order $s$ starting from $\theta\dd x$. Its expected normalized $s$-cost is bounded by $s^s(t/2)^{1-s}\|J\|_s^s$ in ordinary distance units. The joint probability/spatial coupling on this event has expected mass per unit volume at most $\E\theta=t$, so H\"older lowers the order to $p\le s$. In volume-normalized units its expected cost is at most
\[
 t^{1-p/s}\big[s^s(t/2)^{1-s}(\omega_d^{1/d}\|J\|_s)^s\big]^{p/s}
 \le (Cs^5\ell'2^{-d})^p t^{1+p}
\]
in the inner limsup. Glue to the reference plan by density ratios. The inequality $(x+y)^p\le2^{(p-1)_+}(x^p+y^p)$, valid for $p>0$, suffices here. As $\ell'\le C\sqrt d \bar a$ and $t\le1$, substitution of $\bar a$ in~\eqref{eq:rareref} yields~\eqref{eq:rarecoarse}, enlarging the numerical $C$.

For $\theta<t/2$, use the product plan (zero mass if $\theta=0$). At fixed $d,t,\ell$, the same finite-range cube coloring and Rosenthal at any fixed even order $2j$ give $\|\theta-t\|_{2j}=O_{d,\ell,j}(V^{-1/2})$: a fixed-size cube sum has bounded moment, the number of cubes is $O_d(V)$, and each color is independent. Hence $\PP(\theta<t/2)=O_{d,\ell,t,j}(V^{-j})$. The product cost per unit volume is at most $C_{d,p}(t/2)V^r$ on that event, which vanishes in expectation with $j>r$. Xu's identity~\eqref{eq:Xu} and the independent Gamma total appetite give the required conditional same-count assignment expectation, including the zero-count convention. If the retained intensity is zero the thinning is empty almost surely in the nonwrapping regime. This proves Lemma~\ref{lem:rarecoarse}.

\subsection{Paired sampling: proof of Lemma~\ref{lem:pairorient}}
Use $s=\sigma d\ge4$ and let $A_1,\ldots,A_{2m}$ denote the full iid cloud. Condition on its positions, the pairing and its external data. Independently of these data assign fresh fair coins to the pairs and independent mean-one exponential appetites to the selected points. Write $\xi$ for the resulting marked counting measure. For any deterministic scalar test $f$, the exact conditional mean is
\begin{equation}\label{eq:pairmean}
 \E[\xi(f)\mid\text{full paired cloud and its data}]=\frac12\sum_{i=1}^{2m} f(A_i).
\end{equation}
This identity does not depend on the pairing. Conditional on the entire paired cloud, the pair contributions are independent. For a pair $(i,j)$, the centered second moment is at most $C(|f(A_i)|^2+|f(A_j)|^2)$, and the centered $s$th moment at most $(Cs)^s(|f(A_i)|^s+|f(A_j)|^s)$ by the exponential moments. Conditional Rosenthal, followed by the annealed norm, bounds the fluctuation around~\eqref{eq:pairmean} by
\[
 Cs\left\|\left(\sum_{i=1}^{2m}|f(A_i)|^2\right)^{1/2}\right\|_s
 + Cs^2\left(2\int|f|^s\dd x\right)^{1/s}.
\]
For $q=s/2\ge2$, apply ordinary Rosenthal to the centered iid variables $|f(A_i)|^2$. The full cloud has intensity two, so
\[
 \Big\|\sum_{i=1}^{2m}|f(A_i)|^2\Big\|_q
 \le 2\|f\|_{L^2}^2+Cq\big(\sqrt2\|f\|_{L^4}^2+2^{1/q}\|f\|_{L^s}^2\big).
\]
Here $\|f\|_{L^4}^2\le\|f\|_{L^2}^2+\|f\|_{L^s}^2$ by interpolation between $L^2$ and $L^s$ (with equality of the orders when $s=4$). Taking a square root bounds the first conditional fluctuation term by $Cs^{3/2}(\|f\|_{L^2}+\|f\|_{L^s})$. Finally center the right side of~\eqref{eq:pairmean} around $\int f\dd x$, using iid Rosenthal. We obtain the uniform deterministic-test estimate
\begin{equation}\label{eq:pairmoment}
 \left\|\xi(f)-\int f\dd x\right\|_s\le Cs^3(\|f\|_{L^2(\dd x)}+\|f\|_{L^s(\dd x)}).
\end{equation}
All bounds after averaging over the full iid cloud hold uniformly over pairing rules; the iid expectation is not taken conditional on the realized positions. The same calculation holds conditional on external parameters under which the full cloud remains iid.

Let $v=d^{20}$ and $K_v$ be the uniform probability density on a Euclidean ball of volume $v$. At fixed $d$, take the torus side $T=m^{1/d}$ large enough that $m\ge v$, $T>2R_v$ (where $|B_{R_v}|=v$), and $T^2\ge1024$. In particular the ball is nonwrapping. Spread each appetite uniformly over its ball. The target-exact plan has density $\rho=K_v*\xi$, spatial average $\theta=\xi(\Omega_m)/m$, and expected normalized reference cost at $U^\sigma$ at most $v^\sigma$. Apply~\eqref{eq:pairmoment} to $f(y)=K_v(x-y)-1/m$. The norms of this kernel are at most $C v^{-1/2}$ at exponents $2,s$, so $\|\rho(x)-\theta\|_s\le Cs^3v^{-1/2}$ uniformly. The same bound holds after heat convolution. For heat time $0<u\le T^2$, alternatively apply~\eqref{eq:pairmoment} to $P_uK_v(x-\cdot)-1/m$ and the centered heat-kernel estimates of Appendix~\ref{app:flux}, obtaining
\[
 \|P_u(\rho-\theta)(x)\|_s\le Cs^3\left[(8/\sqrt u)^{d/2}+(8/\sqrt u)^{d(1-1/s)}\right].
\]
Set $u_0=1024$. Integrate $J=-\int_0^\infty\nabla P_u(\rho-\theta)\dd u$. Up to $2u_0$ the uniform $v^{-1/2}$ bound with the gradient $L^1$ estimate $\sqrt{d/(2u)}$ gives $Cs^3\sqrt d v^{-1/2}$. From $2u_0$ to $2T^2$ apply the displayed heat estimate at $u/2$ and the gradient at $u/2$. Integrating gives $Cs^3\sqrt d e^{-cd}$, since $8/\sqrt{u_0}=1/4$ and $d\ge3$. At $T^2$ the centered heat estimate is $O_{d,s}(m^{-1/2})$; the spectral-gap smoothing argument of Appendix~\ref{app:flux} then gives the integrated late remainder $C_{d,s}T m^{-1/2}=o_m(1)$. This is uniform in the pairing. Distributional divergence is exactly $\rho-\theta$; the random spatial mean has been removed. In volume-normalized units,
\[
 \limsup_{m\to\infty}\omega_d^{1/d}\|J\|_s\le Cs^3(v^{-1/2}+e^{-cd}).
\]

The mass ratio $\theta$ has the Gamma$(m,1)/m$ law since the appetites are assigned after selection. On $\theta\ge1/2$, use~\eqref{eq:dynamic} and glue the continuous correction to the ball allocation using annealed Minkowski. The inner upper bound for the normalized cost root is
\[
 v^{1/d}+Cs^4(v^{-1/2}+e^{-cd}).
\]
On the complement use the product plan, whose cost is $O_{d,s}(m^\sigma)$ per volume with exponentially small Gamma lower-tail probability. This contribution vanishes at fixed $d$. Raising the root bound to $s=\sigma d$ gives at most $C_\sigma v^\sigma$, since $v^{1/d}\ge1$ and $s^5v^{-1/2}=O_\sigma(d^{-5})$. Conditional Xu supplies the assignment bound~\eqref{eq:pairorient}. The finite-volume errors above are uniform over all pairings; for the finitely many smaller integer $m$ at fixed $d$, the diameter bound controls the entire remaining sequence. The complementary selection has the same bounds by fair-coin symmetry. For groups of size $m$ in full volume $N$, dilation gives per-full-vertex bound $C_\sigma d^{20\sigma}(m/N)^{1-\sigma}$ in the inner limit. If $m$ is random and base-measurable, the same uniform bounds hold at each conditioned size and external base. This proves Lemma~\ref{lem:pairorient}.

\section{Sharp two-copy asymptotics}\label{app:sharphinge}
This optional refinement of Lemma~\ref{lem:hingedecay} concerns individual stationary depths rather than the averaged field. In the proof below the symbols $A,B$ refer to the overlapping Poisson counts in the proof of that lemma, and $m=\sqrt{k}$.

\begin{remark}[Sharp shared-depth scale]\label{rem:sharphinge}
The bounds also give an explicit leading scale for general $k$. Conditional on $A=k-1$, its private count has law $\operatorname{Bin}(k-1,(x-1+\epsilon)/x)$, and the independent private $B$ count has law $\Pois(\epsilon\tau)$. The event $A=B$ is equality of these two private counts. Substituting their finite sum into~\eqref{eq:overlapderivative} and integrating the Gamma terms gives a smooth rational function near $(x,\epsilon)=(1,0)$. At $\epsilon=0$ the derivative is $x^{-k}$. At $x=1$ the first-order conditional mismatch is $\epsilon(k-1+\tau)$, and the normalized integration weight $\tau\PP(\Pois(\tau)=k-1)/k$ has mean $k+1$. Therefore
\[
 \mathcal A_k(x,\epsilon)=x^{-k}\epsilon-b_k(x)\epsilon^2+O_k(\epsilon^3),\qquad b_k(1)=k,
\]
locally uniformly. For fixed $t\ge0$, let $x_n=1+t/n$ and $z_j=m/e_j(x_n)$. For sufficiently large fixed starting $j$, the reciprocal recurrence is $z_{j+1}=x_n^kz_j+x_n^{2k}b_k(x_n)+O_k(e_j(x_n)/m)$. Its starting value stays bounded as $n\to\infty$, by continuity and positivity at $x=1$ at every finite depth. Iteration has bounded geometric weights for fixed $t$ and total remainder $O_k(\log n)$ by~\eqref{eq:hingedecay}. A Riemann sum yields $z_n/n\to(e^{kt}-1)/t$, interpreted as $k$ at zero. Thus
\[
 n e_n(1+t/n)\longrightarrow\sqrt k\,\frac{t}{e^{kt}-1},\qquad n^2 R_n\longrightarrow\frac{\pi^2}{3k^{3/2}}.
\]
For the second limit substitute $x=1+t/n$ in~\eqref{eq:hingedecay}; the integrable majorant for $n\ge8$ is $C_k(1+t/8)^{-8/3}$, since $\lfloor n/2\rfloor\ge n/3$. In particular the individual-message $L^1$ error between distinct stationary depths is asymptotic to $2/(\sqrt{k}n)$, rather than order $n^{-2}$.
\end{remark}

\section*{Declaration on the use of artificial intelligence}
\addcontentsline{toc}{section}{Declaration on the use of artificial intelligence}
This manuscript was developed through an iterative AI-assisted research process, principally using OpenAI's ChatGPT and, to a lesser extent, Anthropic's Claude. AI tools were used extensively to explore research directions, develop and refine mathematical arguments, derive estimates, check calculations, identify potential gaps, and assist with literature research, exposition, figures and \LaTeX{} preparation. The manuscript also underwent multiple rounds of AI-assisted adversarial mathematical review, which prompted substantive corrections and simplifications. Computational checks were used to test selected identities and finite combinatorial constructions. Neither these checks nor the AI-assisted reviews constitute formal verification or independent human certification of the results. The proofs and references remain subject to independent human scrutiny.

\end{document}